\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,shapes.geometric,arrows.meta}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\PMod}{\operatorname{PMod}}
\newcommand{\Mbar}{\overline{\mathcal M}}
\newcommand{\cM}{\mathcal M}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\vb}{\operatorname{vb}_1}
\newcommand{\cV}{\mathcal V}
\newcommand{\at}{\operatorname{at}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\holeat}[1]{%
  \draw[thick] (#1-0.6,2.06) .. controls (#1-0.25,1.72) and (#1+0.25,1.72) .. (#1+0.6,2.06);
  \draw[thick] (#1-0.45,1.9) .. controls (#1-0.15,2.12) and (#1+0.15,2.12) .. (#1+0.45,1.9);}
\newcommand{\outlinepath}{(2,0) -- (12,0) arc (-90:90:2) -- (2,4) arc (90:270:2) -- cycle}
\newcommand{\surfacebase}{%
  \draw[thick] \outlinepath;
  \holeat{2}\holeat{5}\holeat{8}\holeat{11}
  \draw[thick,fill=white] (12.9,2) ellipse (0.18 and 0.55);}
\newcommand{\bridgecurve}[2]{%
  \draw[#2] (#1+0.55,2.0) .. controls (#1+1.2,1.6) and (#1+1.8,1.6) .. (#1+2.45,2.0);
  \draw[#2,dashed] (#1+0.55,2.0) .. controls (#1+1.2,2.4) and (#1+1.8,2.4) .. (#1+2.45,2.0);}
\newcommand{\holecurve}[2]{\draw[#2] (#1,1.95) ellipse (1.0 and 0.7);}

\title[Property (T) and virtual first Betti numbers]{A complete classification of Kazhdan's property (T) and virtual first Betti numbers for mapping class groups}
\author{Wenchang Yang}

\begin{document}

\begin{abstract}
Let $\Mod(\Sigma_{g,n})$ be the mapping class group of a closed oriented surface of genus $g$ with $n$ marked points. We completely classify when $\Mod(\Sigma_{g,n})$ has Kazhdan's property (T) and when its virtual first Betti number vanishes: for $g\ge1$ and $n\ge0$, both hold if and only if $g\ge5$. In particular, Ivanov's conjecture and the Putman--Wieland conjecture hold for all $g\ge5$ and $n\ge0$.

For $g\ge5$, we show that every closed finite-energy holomorphic $1$-form on $\cM_{g,n}$ with values in a unitary local system vanishes, via test curves on $\Mbar_{g,n}$ and Keel's Atiyah-class obstruction on a curve of genus $g-3$. Conversely, we construct finite-index normal subgroups of $\Mod(\Sigma_4)$ and $\Mod(\Sigma_3)$ with first Betti number at least $162$ and $12$, using an $81$-dimensional Heisenberg-type affine representation and theta gradients on Kond\=o's ball quotient, respectively.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

%======================================================================
\section{Introduction}
%======================================================================

Let $\Sigma_{g,n}$ be a closed connected oriented surface of genus $g$ with $n$ marked points, $\Mod(\Sigma_{g,n})$ its mapping class group, and $\PMod(\Sigma_{g,n})$ the subgroup of finite index fixing each marked point. Property (T) and the vanishing of the virtual first Betti number pass to finite-index subgroups and to finite-index overgroups, so it does not matter which of the two groups we use.

Ivanov \cite{Ivanov} conjectured that $H^1(N;\Q)=0$ for every finite-index subgroup $N$ of $\Mod(\Sigma_{g,n})$ when $g\ge3$, and asked whether $\Mod(\Sigma_{g,n})$ has property (T). For $g=1$ both fail, since $\Mod(\Sigma_1)=\mathrm{SL}_2(\Z)$. For $g=2$, McCarthy \cite{McCarthy} and Taherkhani \cite{Taherkhani} found finite-index subgroups with infinite abelianization. For $g\ge3$, Hain \cite{Hain} proved vanishing for finite-index subgroups containing the Torelli group, and Putman for those containing the Johnson kernel. Putman and Wieland \cite{PW} showed that Ivanov's conjecture for $(g,n+1)$ implies their conjecture $\mathrm{PW}_{g,n}$ on higher Prym representations. Landesman and Litt \cite{LL} proved that a representation of $\pi_1(\Sigma_{g,n})$ of rank $r<\sqrt{g+1}$ whose conjugacy class has finite orbit under the mapping class group has finite image, and deduced results towards $\mathrm{PW}_{g,n}$. Fu \cite{Fu} disproved $\mathrm{PW}_{3,0}$; by \cite{PW} this gives a finite-index subgroup of $\Mod(\Sigma_{3,1})$ with infinite abelianization. Andersen \cite{And} has studied property (T) for mapping class groups using quantum representations. For $\mathrm{Aut}(F_n)$, property (T) holds for $n\ge4$ by \cite{KNO,KKN}, again above a threshold.

\begin{maintheorem}\label{thm:T}
For every $g\ge5$ and $n\ge0$ the group $\Mod(\Sigma_{g,n})$ has Kazhdan's property (T).
\end{maintheorem}

\begin{maintheorem}\label{thm:g4}
There is a normal subgroup $N\triangleleft\Mod(\Sigma_4)$ with
\[
[\Mod(\Sigma_4):N]=3^9|\Sp_8(\F_3)|,\qquad\dim_\Q H^1(N;\Q)\ge162 .
\]
It is the kernel of an explicit $81$-dimensional representation over $\Q(\zeta_3)$, and it contains the cube of every nonseparating Dehn twist.
\end{maintheorem}

\begin{maintheorem}\label{thm:g3}
There is a normal subgroup $N\triangleleft\Mod(\Sigma_3)$ of finite index with $\dim_\Q H^1(N;\Q)\ge12$.
\end{maintheorem}

\begin{maincorollary}\label{cor:iff}
Let $g\ge1$ and $n\ge0$. Then $\Mod(\Sigma_{g,n})$ has property (T) if and only if $g\ge5$, and $\vb(\Mod(\Sigma_{g,n}))=0$ if and only if $g\ge5$. For $g\ge5$ the conjecture $\mathrm{PW}_{g,n}$ holds for all $n$.
\end{maincorollary}

For $g=0$, $\Mod(\Sigma_{0,n})$ is finite for $n\le3$ and virtually surjects onto $\Z$ for $n\ge4$.

\begin{maincorollary}\label{cor:funar}
The quotient $\Mod(\Sigma_4)/\langle\!\langle T_c^3\rangle\!\rangle$, with $c$ ranging over nonseparating curves, is infinite and virtually surjects onto $\Z$.
\end{maincorollary}

Funar \cite{Funar} proved that $\Mod(\Sigma_g)/\langle\!\langle T_c^k\rangle\!\rangle$ is infinite for $g\ge3$ and $k\notin\{1,2,3,4,6,8,12\}$. Corollary~\ref{cor:funar} concerns the value $k=3$.

\subsection*{Overview of the proof}
Property (T) for a finitely generated group fails exactly when some unitary representation has nonzero reduced first cohomology (Shalom \cite{Shalom}). For $G=\PMod(\Sigma_{g,n})$ we realize such a class geometrically. An equivariant section built from local models near the boundary, followed by the $L^2$ Hodge decomposition on the complete K\"ahler orbifold $\cM_{g,n}$, produces a nonzero closed holomorphic $1$-form $\alpha$ of finite energy with values in a unitary local system $\cV$ (Proposition~\ref{prop:harmonic}). Theorem~\ref{thm:T} is thereby reduced to a vanishing theorem for such forms (Theorem~\ref{thm:vanish}). Its proof has four steps.

\emph{The energy class.} The energy form $\sqrt{-1}\langle\alpha\wedge\bar\alpha\rangle$ extends to a closed positive current on $\Mbar_{g,n}$, whose class $D\in H^2(\Mbar_{g,n};\R)$ is nonzero if $\alpha\ne0$. Near a boundary divisor, $\alpha$ has an expansion governed by the logarithms $B_j$ of the local monodromies, with $0\le B_j\le I$. Restricting $D$ to a boundary stratum gives the energy class of the trace of $\alpha$ there. Consequently the degree of $D$ on a test curve is a fibre energy: it is nonnegative, and it vanishes only if the trace of $\alpha$ vanishes along the curve.

\emph{Test curves.} In the Arbarello--Cornalba basis of $H^2(\Mbar_{g,n};\Q)$, explicit test curves pin $D$ down. In the closed case either $D$ is a multiple of $\lambda$, which an elliptic-tail argument excludes, or $D$ has positive degree on a \emph{configuration family}: a four-pointed rational curve, moving in $\Mbar_{0,4}$, attached at four points to a fixed general curve $Y$ of genus $h=g-3$. In the punctured case the moving component carries one marked point and $h=g-2$, unless $\alpha$ descends along a forgetful map; this gives an induction on $n$.

\emph{A spectral window.} Positive degree on a configuration family forces, at one of its three cusps, a nonzero component of $\alpha$ normal to the new nonseparating node $c$ in a spectral window $\epsilon\le B_c\le1-\epsilon$. This component defines a section of $\cV$ on the punctured normal bundle of the branch of $\Delta_{\rm irr}$, homogeneous of degree $B_c$, and it is flat along a boundary divisor of $\Mbar_{h,S}$.

\emph{Keel's obstruction.} We pull this section back along a family of curves parametrized by a neighbourhood of the diagonal in $C\times C$, with $C$ of genus $h$, and pair it with its value $v$ along the diagonal. The pairing cancels the unitary transport and yields a first-order relation along the diagonal. Its obstruction is $\langle B_cv,v\rangle>0$ times the class of $\operatorname{pr}_1^*K_C(\Delta)$ on the first-order neighbourhood of the diagonal. Keel \cite{Keel} computed this class: it is $-\tfrac12$ times the Atiyah class of $K_C$, which is nonzero for $h\ge2$.

\emph{Finite levels and the continuous spectrum.} For a finite-index subgroup $N$ the same scheme runs in algebraic geometry (Theorem~\ref{thm:finite}). A nonzero class in $H^1(N;\Q)$ gives a holomorphic $1$-form on the normal compactification of the level, with an energy class subject to the same test curves. Positive degree on a configuration family now produces, by Riemann--Hurwitz, a fractional exponent at a cusp. Power sums over the sheets of the level give a section of a power of the conormal line $L_p\otimes L_q$ that is nonzero at the cusp curve, and Keel's computation rules it out. Fractional exponents are the finite-order shadow of the spectral window. For Hilbert coefficients there are no sheets to sum over: the section of $(L_p\otimes L_q)^{\otimes m}$ is replaced by the homogeneous section of degree $B_c$, and the triviality of a line bundle by a first-order computation in which the operator $B_c$ appears linearly. The finite-level proof is independent of the analytic one and is its model.

\emph{The threshold.} The genus that enters Keel's obstruction is the genus $h$ of the complement of the moving four-holed sphere: $h=g-3$ in the closed case and $h=g-2$ in the punctured case. The obstruction needs $h\ge2$: the Atiyah class of $K_C$ vanishes for $h=1$, and the test family on $C\times C$ requires $h\ge2$. In the closed case $h=1$ means $g=4$, and Theorem~\ref{thm:g4} shows that the conclusion indeed fails there. The punctured case is reduced to the closed case by induction on $n$, so $g\ge5$ is needed throughout. (The twist-power lemma, Lemma~\ref{lem:twist}, also uses $g\ge5$: it needs a subsurface of genus at least three in the complement of every simple closed curve.) The counterexamples are of a different nature. In genus four, Fu's Heisenberg cocycle in genus three \cite{Fu} acquires a fourth handle and descends to the closed surface because $3\mid g-1$. In genus three, theta gradients on Kond\=o's ball quotient give classes compatible with all hyperelliptic biflections.

\subsection*{Organization of the paper}
Section~\ref{sec:prelim} fixes conventions and proves the twist-power lemma, which is used in both proofs below. Section~\ref{sec:keel} is purely algebro-geometric: it introduces the configuration families and proves Keel's obstruction, the geometric input behind the threshold. Section~\ref{sec:finite} proves Theorem~\ref{thm:finite}, the vanishing of the virtual first Betti number for $g\ge5$, by an algebraic argument at finite levels; it also computes the test curves used later. Sections~\ref{sec:T}--\ref{sec:Tproof} prove Theorem~\ref{thm:T}. Section~\ref{sec:T} reduces property (T) to the vanishing theorem and sets up the analysis; Section~\ref{sec:Ttrace} studies the boundary expansion, the traces and the energy current; Section~\ref{sec:Tspec} contains the spectral window and the continuous-spectrum form of Keel's obstruction; Section~\ref{sec:Tproof} assembles the proof. Sections~\ref{sec:g4} and \ref{sec:g3} prove Theorems~\ref{thm:g4} and \ref{thm:g3}, showing that the threshold $g\ge5$ is optimal.

%======================================================================
\section{Preliminaries}\label{sec:prelim}
%======================================================================

Mapping classes compose right to left; $T_c$ is the right Dehn twist about $c$, and ${}^wx=wxw^{-1}$. $\Mbar_{g,n}$ is the Deligne--Mumford stack of stable curves, with Hodge class $\lambda$, cotangent lines $L_i$, $\psi_i=c_1(L_i)$, and stack boundary classes $\delta_{\rm irr},\delta_{a,S}$. Rational cohomology of a Deligne--Mumford stack is that of its coarse space.

\begin{theorem}[Arbarello--Cornalba \cite{AC}]\label{thm:AC}
For $g\ge3$, $H^2(\Mbar_{g,n};\Q)$ has basis $\lambda$, $\psi_1,\dots,\psi_n$, $\delta_{\rm irr}$ and the $\delta_{a,S}$. Here $(a,S)$ ranges over boundary types up to $(a,S)\sim(g-a,S^c)$, with $|S|\ge2$ if $a=0$.
\end{theorem}

\textbf{Node charts.} Near a stable curve $X$ with nodes $e_1,\dots,e_l$ there is a versal chart $\Def(X)\cong\Delta^l\times\Delta^m$ with coordinates $(t_1,\dots,t_l,w)$, on which $\Aut(X)$ acts. The locus $\{t_i=0\}$ is the branch where $e_i$ persists, and its conormal line is $L_a\otimes L_b$, where $a,b$ are the branches of $e_i$. Two charts with the same labelling of nodes satisfy $t_i'=A_it_i$ for units $A_i$. The local orbifold fundamental group of $\Def(X)^\circ/\Aut(X)$ is an extension of $\Aut(X)$ by $\Z^l$, where the $i$-th generator maps to the Dehn twist about the vanishing curve of $e_i$ (Picard--Lefschetz).

\begin{lemma}[Twist powers]\label{lem:twist}
Let $g\ge5$, $n\ge0$, and let $(U,b)$ be an affine isometric action of $\PMod(\Sigma_{g,n})$ on a complex Hilbert space $\cV$. Let $T=T_c$ be a Dehn twist about an essential simple closed curve $c$, separating or not. Let $E_T$ be the spectral measure of $U_T$. Then:
\begin{enumerate}[label=(\alph*)]
\item $E_T(\{1\})b(T)=0$;
\item $\displaystyle\int_{\mathbb T\setminus\{1\}}\frac{d\|E_T(\lambda)b(T)\|^2}{|1-\lambda|}\le\sum_k|n_k|\,\|b(w_k)\|\,\|b(u_k^{-1})\|$, for elements $u_k,w_k\in\PMod(\Sigma_{g,n})$ and integers $n_k$ depending only on $c$;
\item if $U_T^k=1$, then $b(T^k)=0$. In particular, every homomorphism from a finite-index subgroup $N$ to $\C$ vanishes on every twist power lying in $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Cut $\Sigma_{g,n}$ along $c$. Since $g\ge5$, some component $S$ of the cut surface has genus at least $3$: if $c$ is nonseparating, the cut surface has genus $g-1\ge4$; if $c$ separates, $g=g_1+g_2$ with $\max(g_1,g_2)\ge3$. Let $H$ be the image in $\PMod(\Sigma_{g,n})$ of the pure mapping class group of $S$ fixing $\partial S$ pointwise. It is perfect, since $S$ has genus at least $3$ \cite{Korkmaz}. It contains $T$, since $c$ is parallel to a boundary component of $S$, and it commutes with $T$. Hence $T\in[H,H]$.

(a) Let $P=E_T(\{1\})$. It commutes with $U_x$ for $x\in H$. From $b(x^{-1}T)=b(Tx^{-1})$ we get $(1-U_T)b(x^{-1})=(1-U_{x^{-1}})b(T)$. Applying $P$ gives $U_{x^{-1}}Pb(T)=Pb(T)$ for all $x\in H$. Therefore $\phi(x)=\langle Pb(x),Pb(T)\rangle$ satisfies
\[
\phi(xy)=\phi(x)+\langle U_xPb(y),Pb(T)\rangle=\phi(x)+\langle Pb(y),U_{x^{-1}}Pb(T)\rangle=\phi(x)+\phi(y),
\]
i.e.\ $\phi:H\to\C$ is a homomorphism. It vanishes since $H$ is perfect, so $\|Pb(T)\|^2=\phi(T)=0$.

(b) Let $f(\lambda)=(\lambda-1)/|\lambda-1|$ for $\lambda\ne1$ and $f(1)=1$, and let $W=f(U_T)$. Then $W$ is unitary, commutes with every operator commuting with $U_T$, in particular with $U(H)$, and $U_T-1=W\,|U_T-1|$ (polar decomposition). For $u\in H$, the identity $b(Tu)=b(uT)$ gives $(1-U_T)b(u)=(1-U_u)b(T)$. The map $s\mapsto s-1$ induces an isomorphism $H^{\rm ab}\cong I(H)/I(H)^2$, where $I(H)$ is the augmentation ideal of $\Z[H]$. Since $T\in[H,H]$, $T-1\in I(H)^2$, so
\[
T-1=\sum_kn_k(u_k-1)(w_k-1)\qquad\text{in }\Z[H],
\]
a finite sum. For $\epsilon>0$ let $Q_\epsilon=E_T(\{|1-\lambda|\ge\epsilon\})$ and $v_\epsilon=Q_\epsilon(1-U_T)^{-1}b(T)$. Then $(1-U_u)v_\epsilon=Q_\epsilon b(u)$ for all $u\in H$, since all operators involved commute. Using $\langle(U_T-1)v,Wv\rangle=\langle|U_T-1|v,v\rangle$,
\[
\bigl\||1-U_T|^{-1/2}Q_\epsilon b(T)\bigr\|^2=\langle|U_T-1|v_\epsilon,v_\epsilon\rangle=\langle(U_T-1)v_\epsilon,Wv_\epsilon\rangle=\sum_kn_k\langle(U_{u_k}-1)(U_{w_k}-1)v_\epsilon,Wv_\epsilon\rangle .
\]
Each summand equals $\langle(U_{w_k}-1)v_\epsilon,W(U_{u_k^{-1}}-1)v_\epsilon\rangle=\langle Q_\epsilon b(w_k),WQ_\epsilon b(u_k^{-1})\rangle$. Its absolute value is at most $\|b(w_k)\|\|b(u_k^{-1})\|$. Let $\epsilon\to0$ and use monotone convergence.

(c) If $U_T^k=1$, then $\sum_{j<k}U_T^j=kP$, so $b(T^k)=\sum_{j<k}U_T^jb(T)=kPb(T)=0$ by (a). For a homomorphism $\chi:N\to\C$ with $N$ normal of finite index (enough after passing to the normal core), apply this to $\cV=\C^{G/N}$ with the permutation action and $b(g)=(\chi(t_x^{-1}gt_{g^{-1}x}))_{x}$, for a coset section $x\mapsto t_x$ with $t_N=1$. Then $b(n)_N=\chi(n)$ for $n\in N$.
\end{proof}

For nonseparating curves on closed surfaces, (c) is due to Putman \cite[Thm.~A]{Putman}.

%======================================================================
\section{Four-point degenerations and Keel's obstruction}\label{sec:keel}
%======================================================================

This section is pure algebraic geometry and contains no group theory. It isolates the geometric obstruction behind the threshold: a section of a positive power of the conormal line of a nonseparating node cannot be nonzero at a particular stable curve $X_0$, as soon as a certain complementary genus $h$ is at least $2$. The algebraic proof of Section~\ref{sec:finite} ends with this statement (Proposition~\ref{prop:keelobs}), and the analytic proof of Section~\ref{sec:Tspec} uses its first-order form on $C\times C$ (Lemmas~\ref{lem:keel} and \ref{lem:testmap}).

\subsection{Four-point configurations}

\begin{definition}[Connected four-point configurations]\label{def:config}
Fix $g\ge3$, $n\ge0$. A \emph{connected four-point configuration} consists of the following data:
\begin{itemize}
\item a smooth connected projective curve $Y$ of genus $h$ with distinct points, chosen general (in particular $\Aut(Y,\text{points})=1$);
\item a rational component $R$ with four labelled points $\ell_1,\dots,\ell_4$, which varies in $\Mbar_{0,4}\cong\mathbb P^1$.
\end{itemize}
Each label is either a \emph{flag}, glued by a node to a point of $Y$, or a \emph{mark}, i.e.\ one of the $n$ markings. We use two types:
\begin{itemize}
\item \textbf{type (C)} ($n=0$): four flags, $h=g-3$;
\item \textbf{type (M$_i$)} ($n\ge1$): the mark $i$ and three flags, $h=g-2$; the marks other than $i$ lie on $Y$.
\end{itemize}
In both cases the dual graph has two vertices and $4$, resp.\ $3$, edges, so the arithmetic genus is $h+3=g$, resp.\ $h+2=g$. Letting $R$ vary over $\Mbar_{0,4}$ gives a family of stable curves over $B=\Mbar_{0,4}$, called the \emph{configuration family} $Z$ (Figure~\ref{fig:config}).

$B$ has three boundary points (\emph{cusps}). At a cusp, $R$ degenerates to $P\cup Q$, two rigid three-pointed rational curves joined by a new node $c$. In type (M$_i$) every cusp pairs $i$ with one flag. Hence at every cusp, in either type, we may write
\[
P=(p,\ell,d),\qquad Q=(q,a,b),
\]
where $p,q$ are the branches of $c$; $d,a,b$ are flags glued to points $d',a',b'$ of $Y$; and $\ell$ is either a flag glued to $j'\in Y$ (type C, we then write $\ell=j$) or the mark $i$ (type M$_i$). We write $X_0$ for this cusp curve. The new node $c$ is nonseparating, since $P$ and $Q$ both meet $Y$.
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,every node/.style={font=\small}]
% generic configuration, type C
\begin{scope}
\node[draw,circle,minimum size=9mm] (R) at (0,0) {$R$};
\node[draw,ellipse,minimum width=16mm,minimum height=10mm] (Y) at (3,0) {$Y_{g-3}$};
\draw (R) to[bend left=40] (Y); \draw (R) to[bend left=12] (Y);
\draw (R) to[bend right=12] (Y); \draw (R) to[bend right=40] (Y);
\node at (1.5,-1.3) {type (C), general point};
\end{scope}
% cusp curve X_0
\begin{scope}[xshift=6.3cm]
\node[draw,circle,minimum size=7mm] (P) at (0,0.8) {$P$};
\node[draw,circle,minimum size=7mm] (Q) at (0,-0.8) {$Q$};
\node[draw,ellipse,minimum width=16mm,minimum height=10mm] (Y2) at (3,0) {$Y_{g-3}$};
\draw[thick,red] (P) -- node[left] {$c$} (Q);
\draw (P) to[bend left=15] node[above] {$d$} (Y2); \draw (P) to[bend right=5] node[below,pos=0.35] {$j$} (Y2);
\draw (Q) to[bend left=5] node[above,pos=0.35] {$a$} (Y2); \draw (Q) to[bend right=15] node[below] {$b$} (Y2);
\node at (1.5,-1.6) {cusp curve $X_0$};
\end{scope}
% type M_i
\begin{scope}[xshift=12.3cm]
\node[draw,circle,minimum size=9mm] (R3) at (0,0) {$R$};
\draw (R3) -- (-0.9,0.6) node[left] {$i$};
\node[draw,ellipse,minimum width=16mm,minimum height=10mm] (Y3) at (3,0) {$Y_{g-2}$};
\draw (R3) to[bend left=25] (Y3); \draw (R3) -- (Y3); \draw (R3) to[bend right=25] (Y3);
\node at (1.5,-1.3) {type (M$_i$)};
\end{scope}
\end{tikzpicture}
\caption{Dual graphs of the configuration families. Left: a general fibre of type (C). Centre: the cusp curve $X_0$, where $R$ breaks into $P\cup Q$ along the new nonseparating node $c$. Right: type (M$_i$), where $R$ carries the mark $i$ and three flags.}
\label{fig:config}
\end{figure}

Let $\xi:\Mbar_{g-1,n\sqcup\{p,q\}}\to\Mbar_{g,n}$ be the map gluing $p$ to $q$. Its image is $\Delta_{\rm irr}$, and $\xi$ identifies $\Mbar_{g-1,n\sqcup\{p,q\}}$ with the normalization of $\Delta_{\rm irr}$ together with a choice of ordering of the two branches of the node. We use the same name $X_0$ for the point $\xi^{-1}(X_0)$ obtained by normalizing $c$ and labelling its branches $p\in P$ and $q\in Q$.

\begin{proposition}[One-sided clutching]\label{prop:clutch}
Let
\[
S=\begin{cases}\{p,j,j',a',b'\}&\text{type (C)},\\ \{p,i,a',b'\}\cup([n]\setminus\{i\})&\text{type (M$_i$)}.\end{cases}
\]
Let $(Q;q,a,b)=(\mathbb P^1;0,1,\infty)$. There is a morphism
\[
f:\Mbar_{h,S}\longrightarrow\Mbar_{g-1,n\sqcup\{p,q\}}
\]
which attaches $Q$ by gluing $a\sim a'$ and $b\sim b'$, and in type (C) also glues $j\sim j'$. It has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $f^*L_q\cong\mathcal O$ and $f^*L_p\cong L_p$.
\item Let $D_{p\ell}\subset\Mbar_{h,S}$ be the boundary divisor whose general point has $p$ and $\ell$ on a rational component with exactly one node. Then $D_{p\ell}\cong\Mbar_{0,\{p,\ell,\bullet\}}\times\Mbar_{h,(S\setminus\{p,\ell\})\cup\{\bullet\}}$ is connected and proper.
\item $L_p|_{D_{p\ell}}\cong\mathcal O_{D_{p\ell}}$.
\item $X_0\in f(D_{p\ell})$.
\end{enumerate}
\end{proposition}

\begin{proof}
The glued curve is stable: $Q$ has three special points, and no component of a stable $S$-pointed curve becomes unstable after identifying marked points. In type (C), the self-gluing $j\sim j'$ raises the genus by one and the two attachments of $Q$ raise it by one more, giving $h+2=g-1$. In type (M$_i$) only the two attachments occur, giving $h+1=g-1$. The marks of the result are $p$, $q$ and, in type (M$_i$), the elements of $[n]$.

(a) The cotangent line at $q$ is that of the fixed curve $Q$ at $0$, hence constant. The point $p$ lies on the curve from $\Mbar_{h,S}$, which is not modified near $p$.

(b) This is the standard description of boundary divisors of type $\delta_{0,\{p,\ell\}}$. Both factors are connected and proper, and $\Mbar_{0,3}$ is a point.

(c) On $D_{p\ell}$, $L_p$ is the pullback of the cotangent line at $p$ on the $\Mbar_{0,3}$ factor, which is a line bundle on a point.

(d) Take the second factor of $D_{p\ell}$ to be $(Y;\bullet=d',j',a',b')$ in type (C), and $(Y;\bullet=d',a',b',\text{marks})$ in type (M$_i$). Its image under $f$ is $P\cup Y\cup Q$ with $P=(p,\ell,\bullet)$ attached at $d'$, $Q$ attached at $a',b'$, and $j\sim j'$ in type (C). This is $X_0$ with $c$ normalized.
\end{proof}

\subsection{Keel's first-order obstruction}

\begin{lemma}[Keel]\label{lem:keel}
Let $C$ be a smooth projective curve of genus $h$, and $\Delta\subset C\times C$ the diagonal, with ideal sheaf $I$. Let $2\Delta$ be the subscheme defined by $I^2$, and $\mathcal E=\operatorname{pr}_1^*K_C(\Delta)$.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal E|_\Delta\cong\mathcal O_\Delta$.
\item Restriction gives an exact sequence $0\to H^1(\Delta,I/I^2)\to\Pic(2\Delta)\to\Pic(\Delta)$, and $I/I^2\cong K_C$.
\item Under (b), the class of $\mathcal E|_{2\Delta}$ is $-\tfrac12\at(K_C)$. Here $\at(L)\in H^1(C,K_C)$ is the Atiyah class, represented by the \v Cech cocycle $\{d\log g_{UW}\}$ for transition functions $g_{UW}$ of $L$.
\item $\at(K_C)$ maps to a nonzero multiple of $\deg K_C=2h-2$ under the trace isomorphism $H^1(C,K_C)\cong\C$.
\end{enumerate}
Consequently, if $h\ge2$ then $\mathcal E^{\otimes m}|_{2\Delta}$ is nontrivial for every $m\ne0$.
\end{lemma}

\begin{proof}
(a) By adjunction $\mathcal O(\Delta)|_\Delta=N_\Delta\cong T_C$, so $\mathcal E|_\Delta\cong K_C\otimes T_C\cong\mathcal O$.

(b) The truncated exponential gives an exact sequence of sheaves of groups on $\Delta$:
\[
0\to I/I^2\xrightarrow{\ \epsilon\mapsto1+\epsilon\ }\mathcal O_{2\Delta}^*\to\mathcal O_\Delta^*\to1 .
\]
Since $\Delta\cong C$ is compact and connected, $H^0(\mathcal O_\Delta^*)=\C^*$, and these constants lift to $H^0(\mathcal O_{2\Delta}^*)$. The long exact sequence gives the injection. The conormal sheaf $I/I^2$ of the diagonal is $K_C$: on a chart with coordinate $z$, the class of $z_y-z_x$ corresponds to $dz$.

(c) On a coordinate chart $(U,z)$ of $C$, the section $e_z=dz_x/(z_y-z_x)$ is a local frame of $\mathcal E$ on $U\times U$. Its restriction to $\Delta$ corresponds to $1$ under (a), because the adjunction isomorphism sends $dz\otimes\partial_{(z_y-z_x)}$ to $1$. Let $w=F(z)$ be another coordinate and $\epsilon=z_y-z_x$. Then
\[
e_w=\frac{F'(z_x)\,dz_x}{F(z_y)-F(z_x)}=\frac{F'(z_x)\,\epsilon}{F'(z_x)\epsilon+\tfrac12F''(z_x)\epsilon^2+O(\epsilon^3)}\,e_z=\Bigl(1-\tfrac12\frac{F''}{F'}(z_x)\,\epsilon\Bigr)e_z\pmod{I^2}.
\]
The ratios $e_w/e_z$ restrict to $1$ on $\Delta$, so they form the cocycle defining the class of $\mathcal E|_{2\Delta}$ in $H^1(I/I^2)$. Under $\epsilon\mapsto dz$ this cocycle is $-\tfrac12(F''/F')dz=-\tfrac12\,d\log F'$. The transition functions of $K_C$ for the frames $dz,dw$ are $dw/dz=F'$, so $\{d\log F'\}$ represents $\at(K_C)$.

(d) It is classical that, under Dolbeault and Serre duality, $\at(L)=-2\pi i\,c_1(L)$ up to a universal sign convention. Hence its trace is a nonzero universal multiple of $\deg L$.

For the last statement: $\mathcal E^{\otimes m}|_{2\Delta}$ has class $-\tfrac m2\at(K_C)$, which is nonzero when $m\ne0$ and $2h-2\ne0$.
\end{proof}

\subsection{The test family on $C\times C$}

Fix $h\ge2$ and let $C$ be the smooth projective model of $v^2=u^{2h+2}+1$. Let $\tau(u,v)=(\zeta u,-v)$ with $\zeta$ a primitive $(h+1)$-st root of unity.

\begin{lemma}\label{lem:tau}
$\tau$ is an automorphism of $C$ without fixed points.
\end{lemma}

\begin{proof}
A fixed point in the affine part satisfies $\zeta u=u$, so $u=0$, and then $v=\pm1$ and $-v=v$, which is impossible. At infinity $C$ has two points, distinguished by the value $\pm1$ of $v/u^{h+1}$. This value changes sign under $\tau$, since $\zeta^{h+1}=1$. So $\tau$ swaps them.
\end{proof}

\begin{lemma}[The test map]\label{lem:testmap}
Let $S$ be a finite set containing $p,\ell$ with $|S\setminus\{p,\ell\}|\ge2$. Fix a stable pointed rational curve $(R_0;\bullet,s\in S\setminus\{p,\ell\})$. Let $U\subset C\times C$ be an open neighbourhood of $\Delta$ disjoint from the graph of $\tau$. There is a family of stable $S$-pointed curves of genus $h$ over $U$, i.e.\ a morphism $\varphi:U\to\Mbar_{h,S}$, such that:
\begin{enumerate}[label=(\alph*)]
\item for $(x,y)\in U\setminus\Delta$ the fibre is $C\cup_{\tau(x)\sim\bullet}R_0$ with $p=x$ and $\ell=y$;
\item $\varphi(\Delta)\subset D_{p\ell}$;
\item $\varphi^*L_p\cong\mathcal E|_U=\operatorname{pr}_1^*K_C(\Delta)|_U$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\beta:\mathcal X\to U\times C$ be the blow-up along the smooth curve $\Gamma=\{(x,y,z):x=y=z\}$. Let $\sigma_p,\sigma_\ell$ be the strict transforms of $\{z=x\}$ and $\{z=y\}$. They are disjoint sections of $\mathcal X\to U$, and over $\Delta$ the fibre of $\mathcal X$ is $C$ union an exceptional $\mathbb P^1$ containing $\sigma_p,\sigma_\ell$. The section $\{z=\tau(x)\}$ avoids $\Gamma$, $\sigma_p$ and $\sigma_\ell$, because $\tau(x)\ne x$ and $y\ne\tau(x)$ on $U$. Glue $U\times R_0$ to $\mathcal X$ along it and $\bullet$. The fibres are stable. Indeed, the exceptional $\mathbb P^1$ carries $p$, $\ell$ and the node, $C$ has genus $h\ge2$, and $R_0$ is stable. This proves (a) and (b).

For (c): for the blow-up of a smooth $3$-fold along a smooth curve, $K_{\mathcal X}=\beta^*K+E_{\rm exc}$. Hence $\omega_{\mathcal X/U}=\beta^*\operatorname{pr}_C^*K_C\otimes\mathcal O(E_{\rm exc})$ away from the glued tail, which does not meet $\sigma_p$. Since $\beta\circ\sigma_p(x,y)=(x,y,x)$, we get $\sigma_p^*\beta^*\operatorname{pr}_C^*K_C=\operatorname{pr}_1^*K_C$. Since $\sigma_p$ meets $E_{\rm exc}$ transversally exactly over $\Delta$, $\sigma_p^*\mathcal O(E_{\rm exc})=\mathcal O(\Delta)$. Finally, $L_p=\sigma_p^*\omega_{\mathcal X/U}$.
\end{proof}

\begin{proposition}[Keel obstruction]\label{prop:keelobs}
Let $h\ge2$ and let a configuration (Definition~\ref{def:config}) be given. For no $m>0$ is there a section $\sigma$ of $(L_p\otimes L_q)^{\otimes m}$ on $\Mbar_{g-1,n\sqcup\{p,q\}}$ with $\sigma(X_0)\ne0$.
\end{proposition}

\begin{proof}
Suppose $\sigma$ exists. By Proposition~\ref{prop:clutch}(a), $f^*\sigma$ is a section of $L_p^{\otimes m}$ on $\Mbar_{h,S}$. By (b)--(d), its restriction to $D_{p\ell}$ is a section of a trivial line bundle on a connected proper space, hence constant, and nonzero at the point mapping to $X_0$. So $f^*\sigma$ vanishes nowhere on $D_{p\ell}$. Apply Lemma~\ref{lem:testmap} with the set $S$ of Proposition~\ref{prop:clutch}; there $|S\setminus\{p,\ell\}|\ge2$ because $a',b'\in S$. Then $s=\varphi^*f^*\sigma$ is a section of $\mathcal E^{\otimes m}$ on $U$, and it vanishes nowhere on $\Delta$ by Lemma~\ref{lem:testmap}(b). A section of a line bundle on the nilpotent thickening $2\Delta$ whose restriction to $\Delta$ vanishes nowhere is a unit. Hence $s|_{2\Delta}$ trivializes $\mathcal E^{\otimes m}|_{2\Delta}$, contradicting Lemma~\ref{lem:keel}.
\end{proof}

\begin{remark}[Calibration]\label{rem:calibration}
For $h=1$ ($g=4$ in type (C), or $g=3$ in type (M$_i$)) the class in Lemma~\ref{lem:keel} is zero, and the argument gives nothing. This is consistent with the closed genus-four counterexample and with Fu's counterexample in $\Mod(\Sigma_{3,1})$.
\end{remark}
%======================================================================
\section{Proof of the Ivanov conjecture}\label{sec:finite}
%======================================================================

In this section we prove:

\begin{theorem}\label{thm:finite}
Let $g\ge5$, $n\ge0$, and let $N\le\PMod(\Sigma_{g,n})$ be a subgroup of finite index. Then $H^1(N;\Q)=0$.
\end{theorem}

Theorem~\ref{thm:finite} also follows from Theorem~\ref{thm:T}, since property (T) passes to finite-index subgroups and groups with property (T) have finite abelianization. The proof below is independent of Sections~\ref{sec:T}--\ref{sec:Tproof} and uses only finite-dimensional coefficients. It follows the same scheme as the analytic proof, and the test curves computed here (Propositions~\ref{prop:tests} and \ref{prop:notlambda}) are used again there.

Throughout, $G=\PMod(\Sigma_{g,n})$, and $N\triangleleft G$ is normal of finite index (enough, since restriction to a finite-index subgroup is injective on rational $H^1$). The proof is an induction on $n$ and has the following shape.

\begin{itemize}
\item[(A)] A nonzero class gives a holomorphic $1$-form $\omega$ on the normal compactification $\overline X_N$ of the level $X_N$, and hence a real class $D$ on $\Mbar_{g,n}$, the \emph{energy class}. Its degree on any test family is nonnegative, and it is zero exactly when $\omega$ vanishes on all lifts of the family (\S\S\ref{ss:rootcharts}--\ref{ss:energy}).
\item[(B)] Explicit test families, together with a topological argument about a one-holed torus, force $D$ to have positive degree on a configuration family of Definition~\ref{def:config}. In the closed case this is $b_0>0$; in the punctured case it is the coefficient of some $\psi_i$, unless $\omega$ descends (\S\S\ref{ss:tests}--\ref{ss:notlambda}).
\item[(C)] Positive degree on a configuration family produces a fractional exponent at a cusp. This exponent gives a section of a power of $L_p\otimes L_q$ that is nonzero at $X_0$ (\S\S\ref{ss:RH}--\ref{ss:section}).
\item[(D)] Proposition~\ref{prop:keelobs} rules out such a section (\S\ref{ss:proof}).
\end{itemize}

\subsection{Levels, root charts and sheets}\label{ss:rootcharts}

Let $X_N=[\mathcal T_{g,n}/N]$ be the level-$N$ orbifold, a finite \'etale cover of the stack $\cM_{g,n}=[\mathcal T_{g,n}/G]$. Here $\mathcal T_{g,n}$ is Teichm\"uller space, which is contractible, so $H^*(X_N;\Q)=H^*(N;\Q)$. Let $p:\overline X_N\to\Mbar_{g,n}$ be the normalization of $\Mbar_{g,n}$ in $X_N$. This is a proper normal Deligne--Mumford stack, and its coarse space is a normal projective variety.

Let $X$ be a stable curve with nodes $e_1,\dots,e_l$, and $\Def(X)\cong\Delta^l\times\Delta^m$ a versal deformation chart with coordinates $(t_1,\dots,t_l,w)$, where $t_i$ smooths $e_i$. On $\Def(X)^\circ=\{t_1\cdots t_l\ne0\}$ the monodromy representation $\pi_1(\Def(X)^\circ)=\Z^l\to G$ sends the $i$-th generator to the Dehn twist $T_{e_i}$ about the vanishing curve of $e_i$. This is the Picard--Lefschetz formula.

\begin{lemma}[Root charts]\label{lem:rootchart}
Let $M$ be divisible by the exponent of $G/N$, and let $\rho:\Delta^l_z\times\Delta^m\to\Def(X)$, $t_i=z_i^M$, be the root chart. Then the normalization of $\rho^*\overline X_N$ is a disjoint union of $[G:N]$ copies of $\Delta^l_z\times\Delta^m$, which we call \emph{sheets}. The covering group $\mu_M^l$ of $\rho$ is contained in the group $\Gamma_X$ of lifts of $\Aut(X)$: $\Gamma_X$ consists of the pairs $(a,\tilde a)$, with $a\in\Aut(X)$ and $\tilde a$ an automorphism of $\Delta^l_z\times\Delta^m$ satisfying $\rho\circ\tilde a=a\circ\rho$. In a chart on which $\Aut(X)$ acts linearly, $a$ acts on the node coordinates by substitutions $t_i\mapsto c\,t_{\sigma(i)}$, which lift. So $\Gamma_X$ is an extension of $\Aut(X)$ by $\mu_M^l$, in general nonsplit. For example, the involution of an elliptic tail acts by $t\mapsto-t$; on the root chart $t=z^2$ it lifts to $z\mapsto\sqrt{-1}z$, whose square is the nontrivial root change. The group $\Gamma_X$ acts on the set of sheets. Every point of $\overline X_N$ over $\Def(X)$ has a neighbourhood which is the quotient of a sheet by a finite group.
\end{lemma}

\begin{proof}
Over $\rho^{-1}(\Def(X)^\circ)=(\Delta^*)^l\times\Delta^m$, the pullback of $X_N$ is the covering associated with the action of $\pi_1=\Z^l$ on $G/N$. Here the generators act by $T_{e_i}^M\in N$. Since $N$ is normal, $T_{e_i}^M$ acts trivially on $G/N$, so this covering is trivial with $[G:N]$ sheets. Its normalization over the smooth space $\Delta^l\times\Delta^m$ is the disjoint union of copies of $\Delta^l\times\Delta^m$. The last statement holds because $\overline X_N$ near such a point is the quotient of the normalization of $\rho^*\overline X_N$ by the stabilizer in $\Gamma_X$, a finite group.
\end{proof}

\subsection{The compact differential}\label{ss:compact}

\begin{lemma}\label{lem:localgroups}
Let $\Lambda_X\le G$ be the image of the local orbifold fundamental group $\pi_1^{\rm orb}((\Def(X)/\Aut(X))^\circ)$. Then $\Lambda_X$ contains the free abelian group $\langle T_{e_1},\dots,T_{e_l}\rangle$ with index at most $|\Aut(X)|$. Every homomorphism $\chi:N\to\C$ vanishes on $\Lambda_X\cap N$.
\end{lemma}

\begin{proof}
The first statement follows from the exact sequence $1\to\Z^l\to\pi_1^{\rm orb}\to\Aut(X)\to1$. Let $\lambda\in\Lambda_X\cap N$. Some power $\lambda^a$ with $1\le a\le|\Aut(X)|$ equals $\prod_iT_{e_i}^{m_i}$. With $k=[G:N]$, each $T_{e_i}^{m_ik}$ lies in $N$, so $ak\,\chi(\lambda)=\sum_i\chi(T_{e_i}^{m_ik})$. Each term vanishes by Lemma~\ref{lem:twist}.
\end{proof}

\begin{lemma}[Compact differential]\label{lem:compactform}
Let $0\ne\chi\in H^1(N;\Q)$. There is a holomorphic $1$-form $\omega$ on $\overline X_N$, in the sense of the next sentence, such that $\chi(n)=2\operatorname{Re}\int_{x_0}^{nx_0}\omega$ for $n\in N$. Here the integral is taken on $\mathcal T_{g,n}$ along any path. ``Holomorphic $1$-form'' means: on every sheet of every root chart (Lemma~\ref{lem:rootchart}) the pullback of $\omega$ is a holomorphic $1$-form on the polydisk. Every such form is closed. In particular $\omega\ne0$, and the period homomorphism $\chi_\omega(n)=\int_{x_0}^{nx_0}\omega$ is nonzero.
\end{lemma}

\begin{proof}
Let $\overline Y$ be the coarse space of $\overline X_N$, and $Y\subset\overline Y$ that of $X_N$. Since $\overline Y$ is normal, $\pi_1(Y)\to\pi_1(\overline Y)$ is surjective. Its kernel is normally generated by the images of $\pi_1(V_y\cap Y)$, for $y\in\overline Y\setminus Y$ and $V_y$ a small conic neighbourhood of $y$ (van Kampen applied to a Whitney stratification of the boundary). With rational coefficients, $H^1$ of an orbifold is that of its coarse space, and the images of local orbifold groups in $N$ are the groups $\Lambda_X\cap N$. By Lemma~\ref{lem:localgroups}, $\chi$ extends to a class $\bar\chi\in H^1(\overline Y;\Q)$. This is the observation of Hain \cite{Hain} and Putman--Wieland \cite[\S2]{PW}.

$\overline Y$ is a projective variety with quotient singularities. By Steenbrink \cite{Steenbrink}, $H^1(\overline Y;\C)=H^{1,0}\oplus\overline{H^{1,0}}$. Here $H^{1,0}=H^0(\overline Y,\tilde\Omega^1)$, where $\tilde\Omega^1$ is the sheaf whose sections on a local quotient $V/\Gamma_0$ are the $\Gamma_0$-invariant holomorphic $1$-forms on $V$; such forms are automatically closed. Write $\bar\chi=\omega+\bar\omega$ with $\omega\in H^{1,0}$; this is possible since $\bar\chi$ is real. Lemma~\ref{lem:rootchart} shows that the sheets are local smooth covers of $\overline X_N$, so $\omega$ pulls back to holomorphic forms on them.
\end{proof}

\subsection{Test families, lifts and the energy class}\label{ss:energy}

Let $\overline Y$, $\overline M$ be the coarse spaces of $\overline X_N$ and $\Mbar_{g,n}$, and $p:\overline Y\to\overline M$ the induced finite surjective morphism of normal projective varieties. Both have only quotient singularities, so they are rational homology manifolds.

\begin{definition}[Transfer]\label{def:transfer}
For $y\in\overline Y$ let $e_p(y)$ be the local degree of $p$ at $y$: the number of preimages near $y$ of a general point near $p(y)$. The \emph{trace} $\operatorname{tr}_p:p_*\Q_{\overline Y}\to\Q_{\overline M}$ is the morphism of sheaves given on stalks by
\[
(p_*\Q_{\overline Y})_x=\bigoplus_{y\in p^{-1}(x)}\Q\ni(a_y)_y\longmapsto\sum_ye_p(y)\,a_y .
\]
It is a morphism of sheaves since $\sum_{y'\to y}e_p(y')=e_p(y)$ under specialization. The induced map $p_!:H^*(\overline Y;\Q)=H^*(\overline M;p_*\Q)\to H^*(\overline M;\Q)$ is the transfer. Since $p$ is finite, $p_*$ is exact, so the first equality holds. We have $p_!p^*=\deg p$ and the projection formula $p_!(a\cup p^*b)=p_!(a)\cup b$. On top-degree classes, $\int_{\overline M}p_!c=\int_{\overline Y}c$, by evaluation at a general point.
\end{definition}

\begin{definition}
A \emph{test family} is a holomorphic map $f:B\to\Mbar_{g,n}$ (equivalently, a family of stable curves) from a smooth connected projective curve, nonconstant on coarse spaces. Let $\tilde B=\bigsqcup_j\tilde B_j$ be the normalization of the reduced fibre product $(B\times_{\overline M}\overline Y)_{\rm red}$, with projections $q_j:\tilde B_j\to B$ and $f'_j:\tilde B_j\to\overline Y$. The $\tilde B_j$ are the \emph{lifts} of $f$, and $\omega_j=f_j'^*\omega$.
\end{definition}

\begin{lemma}\label{lem:liftform}
Each $\omega_j$ is a holomorphic $1$-form on the smooth projective curve $\tilde B_j$.
\end{lemma}

\begin{proof}
Let $b\in\tilde B_j$ and choose a stack chart $\Def(X)$ around $f(q_j(b))$ through which $f$ factors near $q_j(b)$. Let $D'\to D$ be a cyclic branched cover of a disk $D\ni b$ on which every $t_i\circ f\circ q_j$ has an $M$-th root. On $D'$ the map lifts to the root chart, and since $D'$ is connected it lands in a single sheet (Lemma~\ref{lem:rootchart}). So the pullback of $\omega$ to $D'$ is holomorphic. A meromorphic $1$-form on $D$ whose pullback under $s\mapsto s^e$ is holomorphic is holomorphic.
\end{proof}

Since $\omega$ is a closed orbifold form, $\sqrt{-1}\,\omega\wedge\bar\omega$ defines a class $[\sqrt{-1}\omega\wedge\bar\omega]\in H^2(\overline Y;\R)$ by the orbifold de Rham theorem. Define the \emph{energy class}
\[
D=[G:N]^{-1}\,p_!\,[\sqrt{-1}\,\omega\wedge\bar\omega]\in H^2(\overline M;\R)=H^2(\Mbar_{g,n};\R).
\]

\begin{lemma}[Base change]\label{lem:basechange}
For a test family $f:B\to\Mbar_{g,n}$ and every $a\in H^2(\overline Y;\R)$,
\[
\deg f^*(p_!a)=\sum_jm_j\int_{\tilde B_j}f_j'^*a ,
\]
where $m_j\ge1$ is the value of $e_p$ at the image of a general point of $\tilde B_j$.
\end{lemma}

\begin{proof}
Let $B'=(B\times_{\overline M}\overline Y)_{\rm red}$ with projection $q':B'\to B$. Proper base change for the finite map $p$ gives $f^{-1}p_*\Q_{\overline Y}=q'_*\Q_{B'}$, and $f^{-1}\operatorname{tr}_p$ is the morphism $q'_*\Q_{B'}\to\Q_B$ that weights a point $(b,y)$ by $e_p(y)$. Naturality of cohomology gives $f^*p_!a=\operatorname{tr}'(f'^*a)$, where $\operatorname{tr}'$ is induced by this weighted trace. Now take degree-$2$ cohomology of the curve $B'$. The normalization $\nu:\tilde B\to B'$ induces $H^2(B')\cong\bigoplus_jH^2(\tilde B_j)$, since it is a homeomorphism off finitely many points. The weighted trace on top cohomology may be computed at a general point of $B$, where each $\tilde B_j\to B$ is a covering and the weight is $m_j$. So $\deg\operatorname{tr}'(c)=\sum_jm_j\int_{\tilde B_j}\nu^*c$.
\end{proof}

\begin{lemma}[Positivity]\label{lem:energy}
\begin{enumerate}[label=(\alph*)]
\item For every test family, $\deg f^*D=[G:N]^{-1}\sum_jm_j\int_{\tilde B_j}\sqrt{-1}\,\omega_j\wedge\bar\omega_j\ge0$, with equality iff $\omega_j=0$ for all $j$.
\item $D\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{lem:basechange}. The pullback of the class of $\sqrt{-1}\omega\wedge\bar\omega$ is the class of $\sqrt{-1}\omega_j\wedge\bar\omega_j$, by naturality of the orbifold de Rham isomorphism and Lemma~\ref{lem:liftform}. Locally $\sqrt{-1}\,\phi\,dz\wedge\overline{\phi\,dz}=2|\phi|^2dx\wedge dy$.

(b) Let $\eta$ be the restriction of a Fubini--Study form under a projective embedding of $\overline M$, and $d=\dim\overline M$. By the projection formula,
\[
[G:N]\int_{\overline M}D\cup[\eta]^{d-1}=\int_{\overline Y}\sqrt{-1}\omega\wedge\bar\omega\wedge(p^*\eta)^{d-1}.
\]
The integrand is pointwise $\ge0$, and it is $>0$ on the dense open set where $p$ is \'etale, $\overline M$ is smooth and $\omega\ne0$.
\end{proof}

\subsection{Plumbing and monodromy}\label{ss:plumbing}

\begin{definition}[Plumbing data]\label{def:plumbing}
A \emph{plumbing datum} consists of the following:
\begin{itemize}
\item a connected Riemann surface $B^\circ$, possibly noncompact;
\item a holomorphic family $\mathcal C\to B^\circ$ of stable curves all of whose fibres have exactly the nodes $e_1,\dots,e_l$;
\item for each $i$, holomorphic families of local coordinates $x_i,y_i$ on the two branches at $e_i$, defined on the disks $\{|x_i|<\varrho(b)\}$, $\{|y_i|<\varrho(b)\}$ for a continuous function $\varrho:B^\circ\to(0,1]$.
\end{itemize}
Let $\Omega_\varrho=\{(b,t)\in B^\circ\times\C^l:|t_i|<\varrho(b)^2\}$. Plumbing $x_iy_i=t_i$ inside these disks gives a holomorphic family of stable curves over $\Omega_\varrho$, i.e.\ a holomorphic map $\Psi:\Omega_\varrho\to\Mbar_{g,n}$ with $\Psi(b,0)=[\mathcal C_b]$. By versality of plumbing \cite[Ch.~XI]{ACG}, near every point of $\{t=0\}$ the functions $t_i$ are node-smoothing coordinates up to units. Let $\Omega_\varrho^*=\Omega_\varrho\cap\{t_1\cdots t_l\ne0\}$. The \emph{monodromy group} $\Lambda\le G$ is the image of $\pi_1(\Omega^*_\varrho)$, defined after choosing a base point and a marking.
\end{definition}

The variable radius is needed because, on a noncompact $B^\circ$, no uniform radius exists in general. $\Omega^*_\varrho$ is a fibre bundle over $B^\circ$ with fibre $\prod_i\{0<|t_i|<\varrho(b)^2\}$, so
\[
\pi_1(\Omega^*_\varrho)=\pi_1(B^\circ)\times\Z^l ,
\]
where the $i$-th generator of $\Z^l$ maps to $T_{e_i}$. Moreover, scaling $t\mapsto st$, $s\in(0,1]$, is a deformation retraction of $\Omega_\varrho$ onto $B^\circ\times\{0\}$ that preserves each $\Omega_\varrho\cap\{t_i=0\}$.

\begin{lemma}[Plumbing]\label{lem:plumbing}
Let a plumbing datum be given, with $M$ as in Lemma~\ref{lem:rootchart}. Let $\tilde\Omega=\{(b,z):|z_i|^M<\varrho(b)^2\}$, mapping to $\Omega_\varrho$ by $t_i=z_i^M$.
\begin{enumerate}[label=(\alph*)]
\item Every connected component of the normalization of the pullback of $\overline X_N$ to $\tilde\Omega$ is $\tilde\Omega_W=\{(w,z)\in W\times\C^l:|z_i|^M<\varrho(\pi_W(w))^2\}$, where $\pi_W:W\to B^\circ$ is a connected finite covering. The pullback $\Omega$ of $\omega$ is a closed holomorphic $1$-form on $\tilde\Omega_W$. Put $\Omega_0=\Omega|_{W\times\{0\}}$.
\item If $\Omega_0=0$ for all components, then $\chi_{\gamma^*\omega}(\lambda)=0$ for all $\gamma\in G$ and $\lambda\in\Lambda\cap N$.
\item If $\chi_{\gamma^*\omega}(\lambda)=0$ for all $\gamma\in G$ and $\lambda\in\Lambda\cap N$, then every $\Omega_0$ is exact on $W$.
\item Suppose the family extends to a test family $f:B\to\Mbar_{g,n}$ with $B^\circ\subset B$ Zariski open. Then each $W$ admits a finite dominant map $W\to\tilde B_j|_{B^\circ}$ for some lift $\tilde B_j$, with $\Omega_0$ the pullback of $\omega_j$. After compactification it extends to $\widehat W\to\tilde B_j$. Every lift arises in this way. Consequently, $\deg f^*D=0$ implies the hypothesis of (b), and the hypothesis of (c) implies $\deg f^*D=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $z$-meridians map to $T_{e_i}^M\in N$, which acts trivially on $G/N$ since $N$ is normal. So the restriction of $X_N$ to $\tilde\Omega^*$ is the covering associated with $\pi_1(B^\circ)$ acting on $G/N$, pulled back along $\tilde\Omega^*\to B^\circ$. Its normalization over $\tilde\Omega$ is as stated: $\tilde\Omega_W$ is a polydisk bundle over the smooth curve $W$, hence smooth, and it is finite over $\tilde\Omega$ and \'etale over $\tilde\Omega^*$. Near any point of $\tilde\Omega_W$, $\Psi$ composed with the root map factors through a root chart of the corresponding stable curve, since $t_i\circ\Psi=z_i^M\cdot$(unit). By uniqueness of normalization, $\tilde\Omega_W$ maps locally into a sheet, and $\Omega$ is holomorphic.

(b) Let $\lambda\in\Lambda\cap N$ be the image of a loop $\ell_1$ in $\Omega^*_\varrho$. Lifting $\ell_1$ to the restriction of $X_N$ from a chosen starting sheet gives a closed loop, since $\lambda\in N$. The choice of starting sheet corresponds to a coset $\gamma N$, and $\chi_{\gamma^*\omega}(\lambda)$ is the integral of $\omega$ along this lift. The normalization of $\overline X_N|_{\Omega_\varrho}$ is the quotient of $\bigsqcup_W\tilde\Omega_W$ by $\mu_M^l$. Scaling $z\mapsto sz$ retracts it onto the image of the zero sections, and $\omega$ is a closed orbifold form, so the integral equals $\int_{\tilde\ell_0}\omega$ for a loop $\tilde\ell_0$ in $W/H_W$. Here $H_W$ is the image of $\mu_M^l$ in $\operatorname{Deck}(W/B^\circ)$, which acts through the commuting elements $T_{e_i}$. Then $\tilde\ell_0^{|H_W|}$ lifts to a closed loop in $W$, so $|H_W|\,\chi_{\gamma^*\omega}(\lambda)=\int\Omega_0=0$.

(c) For a loop $\ell$ in $W$ and $z_0$ with $0<|z_{0,i}|$ small, the loop $\ell\times\{z_0\}$ lies in $\tilde\Omega_W$, after shrinking $|z_0|$ along the compact set $\pi_W(\ell)$. It is closed in the restriction of $X_N$. Its image in $G$ lies in $\Lambda\cap N$, and $\int_\ell\Omega_0=\int_{\ell\times\{z_0\}}\Omega$ by the retraction.

(d) $W\times\{0\}\to(B^\circ\times_{\overline M}\overline Y)_{\rm red}$ is finite and dominant onto a component, and it factors through the normalization. Conversely every component over $B^\circ$ arises, by (a). If $\deg f^*D=0$ then $\omega_j=0$ by Lemma~\ref{lem:energy}, so $\Omega_0=0$. Conversely, if each $\Omega_0$ is exact, take a loop $\gamma$ in $\tilde B_j^\circ$ avoiding the finitely many branch points of $W\to\tilde B_j$. Some power of $\gamma$ lifts to $W$, so $\int_\gamma\omega_j=0$. Such loops generate $H_1(\tilde B_j)$, so $\omega_j$ is exact on a compact Riemann surface, hence zero.
\end{proof}

\subsection{Intersection numbers of the test families}\label{ss:tests}

By Theorem~\ref{thm:AC} write
\begin{equation}\label{eq:Dexp}
D=a\lambda+\sum_{i=1}^nc_i\psi_i-b_{\rm irr}\delta_{\rm irr}-\sum_{(a',S)}b_{a',S}\delta_{a',S}.
\end{equation}
For $n=0$ write $b_0=b_{\rm irr}$ and $b_i=b_{i,\emptyset}$ ($1\le i\le\lfloor g/2\rfloor$).

\begin{lemma}[Rules]\label{lem:rules}
Let $f:B\to\Mbar_{g,n}$ be a test family.
\begin{enumerate}[label=(\roman*)]
\item If the normalizations of all fibre components of positive genus are constant, then $\deg f^*\lambda=0$.
\item Consider a node present in every fibre, with branches on components carrying the sections $\sigma_a,\sigma_b$ of the normalized family. It contributes $-\deg\sigma_a^*\omega-\deg\sigma_b^*\omega$ to the degree of its boundary class. This is the degree of the normal bundle.
\item A node appearing at an isolated fibre, with smoothing parameter vanishing to order $k$ along $B$, contributes $k$ to its boundary class.
\item $\deg f^*\psi_i=\deg\sigma_i^*\omega_{\mathcal C/B}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the extended Torelli map, $\lambda$ is pulled back from the Satake compactification of $\mathcal A_g$. A family with constant abelian part maps to a point there. For $n\ge1$, $\lambda$ is pulled back from $\Mbar_g$. (ii)--(iv) are the standard local descriptions of boundary divisors and cotangent lines \cite[Ch.~3]{HM}.
\end{proof}

\begin{proposition}[Test families]\label{prop:tests}
The following families have the stated degrees of $D$. Families (i)--(iii) are for $n=0$; families (iv)--(vi) for $n\ge1$.
\begin{enumerate}[label=(\roman*)]
\item The configuration family of type (C): $b_0$.
\item A moving $4$-pointed rational $R$ attached to $Y_1\sqcup Y_2$, with $Y_1$ of genus $i$ on one flag and $Y_2$ of genus $g-2-i$ on three flags ($1\le i\le\lfloor g/2\rfloor$): $b_i$.
\item As in (ii), with $Y_1$ of genus $i-1$ on two flags and $Y_2$ of genus $g-1-i$ on two flags; for $i=1$ the two flags of $R$ are glued to each other: $2b_0-b_i$.
\item The configuration family of type (M$_i$): $c_i$.
\item As in (iv), but with the mark $i$ replaced by a flag glued to a fixed rational tail $(\mathbb P^1;\bullet,i,j)$: $b_{0,\{i,j\}}$.
\item The fibre family $F_i$: the mark $i$ moving on a fixed general $(n-1)$-pointed smooth curve $C$ of genus $g$, with the standard bubbling at collisions:
\[
\deg D|_{F_i}=(2g-2)c_i+\sum_{j\ne i}\bigl(c_i+c_j-b_{0,\{i,j\}}\bigr).
\]
\end{enumerate}
Consequently, if $n=0$ then $b_0\ge0$ and $0\le b_i\le2b_0$ for $1\le i\le\lfloor g/2\rfloor$. If $n\ge1$ then $c_i\ge0$ and $b_{0,\{i,j\}}\ge0$.
\end{proposition}

\begin{proof}
In (i)--(v), $\lambda$ has degree $0$ by Lemma~\ref{lem:rules}(i), and $\deg\psi=1$ for each label of $R\in\Mbar_{0,4}$. So each persistent node joining $R$ to a fixed component contributes $-1$ to its class, a persistent self-node of $R$ contributes $-2$, and each of the three cusps contributes $+1$ to the class of its new node.
\begin{itemize}
\item[(i)] Four persistent nonseparating nodes and three new nonseparating nodes: $\delta_{\rm irr}$-degree $-1$, so $D$-degree $b_0$.
\item[(ii)] The edge to $Y_1$ is separating of type $i$ (degree $-1$), the other three are nonseparating ($-3$). At each cusp the two new components both meet $Y_2$, so the new node is nonseparating ($+3$). Total $b_i+3b_0-3b_0$.
\item[(iii)] The four old edges are nonseparating, including the self-node for $i=1$: $+4b_0$. At the cusp separating the pairs, the new node is separating of type $i$, since the side containing $Y_1$ has genus $(i-1)+1$: $-b_i$. The other two cusps give nonseparating nodes: $-2b_0$.
\item[(iv)] $\psi_i$ has degree $1$; the three persistent nonseparating nodes and three new nonseparating nodes cancel. Every new node is nonseparating, because $P$ and $Q$ each meet $Y$.
\item[(v)] The tail node is separating of type $(0,\{i,j\})$ and persistent: $+b_{0,\{i,j\}}$. The marks lie on fixed components, so $\psi$ contributes nothing. The nonseparating contributions cancel as in (iv).
\item[(vi)] On $F_i\cong C$: $\psi_i=K_C(\sum_{j\ne i}x_j)$ has degree $2g-2+n-1$; each $\psi_j$ ($j\ne i$) has degree $1$, from the blow-up at $x_j$; each $\delta_{0,\{i,j\}}$ has degree $1$; all other classes have degree $0$ (Lemma~\ref{lem:rules}).
\end{itemize}
Nonnegativity is Lemma~\ref{lem:energy}(a).
\end{proof}

\subsection{The closed case: $D$ is not a multiple of $\lambda$}\label{ss:notlambda}

Assume $n=0$. Fix the following subsurfaces of $\Sigma_g$:
\begin{itemize}
\item an embedded two-holed torus $\mathbf B$ whose boundary curves $c,c'$ are nonseparating, with $\Sigma_g\setminus\mathbf B$ connected of genus $g-2$;
\item a one-holed torus $\mathbf A\subset\mathbf B$ with boundary $r$, such that $\Pi=\mathbf B\setminus\mathbf A$ is a pair of pants with cuffs $r,c,c'$.
\end{itemize}
Let $G_{\mathbf A}$, $G_{\mathbf B}$ be the images in $G$ of the mapping class groups of $\mathbf A$, $\mathbf B$ fixing the boundary pointwise, and $C_{\mathbf A}$ the image of that of $\Sigma_g\setminus\mathbf A$. Cap $c$ and $c'$ by disks, remember only the centre $x_c$ of the first, and let
\[
P_0=\ker\bigl(G_{\mathbf B}\to\Mod(T,x_c)\bigr),
\]
where $T$ is the capped torus. By the Birman exact sequence, $P_0$ is generated by $T_c$, $T_{c'}$ and lifts of the point pushes of $x_{c'}$ along $\pi_1(T\setminus x_c)$.

Define the \emph{all-translates map} $f_\omega:N\to\C^{G/N}$ by $f_\omega(n)=(\chi_\omega(\gamma^{-1}n\gamma))_{\gamma N}$. It is a homomorphism satisfying $f_\omega(\gamma n\gamma^{-1})=\rho(\gamma)f_\omega(n)$, where $\rho$ is the permutation representation. Its coordinates are the $\chi_{\gamma^*\omega}$, and $f_\omega=0$ iff $\chi_\omega=0$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
% pair of pants Pi with cuffs r (left), c (top right), c' (bottom right)
\draw[thick] (0,1.2) .. controls (2,1.2) and (2.6,1.9) .. (3.6,1.9);
\draw[thick] (0,-1.2) .. controls (2,-1.2) and (2.6,-1.9) .. (3.6,-1.9);
\draw[thick] (3.6,0.55) .. controls (2.6,0.55) and (2.6,-0.55) .. (3.6,-0.55);
\draw[thick] (0,0) ellipse (0.3 and 1.2); \node at (-0.65,0) {$r$};
\draw[thick] (3.6,1.225) ellipse (0.25 and 0.675); \node at (4.15,1.3) {$c$};
\draw[thick] (3.6,-1.225) ellipse (0.25 and 0.675); \node at (4.2,-1.3) {$c'$};
% arc of v around c
\draw[blue,thick] (0.28,0.45) .. controls (2.2,0.5) and (2.3,1.0) .. (3.15,1.25)
  .. controls (2.2,1.6) and (1.2,1.0) .. (0.27,0.75);
\node[blue] at (1.5,0.95) {$v$};
% arc of d crossing v once, from c to c'
\draw[red,thick] (3.37,1.0) .. controls (2.7,0.6) and (2.7,-0.6) .. (3.37,-1.0);
\node[red] at (2.55,0) {$d$};
\node at (-1.6,0) {$\mathbf A\ \cdots$};
\node at (5.3,0) {$\cdots\ \Sigma_g\setminus\mathbf B$};
\end{tikzpicture}
\caption{The pair of pants $\Pi=\mathbf B\setminus\mathbf A$. The band sum $v$ of $u\subset\mathbf A$ with $c$ meets $\Pi$ in an arc separating $c$ from $c'$. The curve $d$ crosses this arc once and is closed up through the connected surface $\Sigma_g\setminus\mathbf B$.}
\label{fig:pants}
\end{figure}

\begin{proposition}\label{prop:notlambda}
If $n=0$, $D$ is not a multiple of $\lambda$.
\end{proposition}

\begin{proof}
Suppose $D=a\lambda$.

\emph{Step 1: $f_\omega(P_0\cap N)=0$.} Let $Y$ be a general smooth curve of genus $g-2$ with points $y,y'$, and $E=\C/\Lambda_E$ an elliptic curve with origin $o$. For $e\in E$ let $C_e=Y\sqcup E/(y\sim o,\ y'\sim e)$, with the standard bubble at $e=o$. This is a test family over $B=E$ with $\deg\lambda=0$ (Lemma~\ref{lem:rules}(i)), so $\deg f^*D=0$. Over $B^\circ=E\setminus\{o\}$ it is a plumbing datum. Use fixed coordinates at $y,y'$, and the coordinates $z$ and $z-e$ at $o$ and $e$. Its monodromy consists of $T_c$, $T_{c'}$ and the pushes of the attaching point $e$ along loops in $E\setminus o$. Under a marking identifying $E$ minus two disks with $\mathbf B$, this is $P_0$. Lemma~\ref{lem:plumbing}(d),(b) gives the claim.

\emph{Step 2: $P_0$ and $C_{\mathbf A}$ fix $E_{\mathbf A}=\operatorname{span}f_\omega(G_{\mathbf A}\cap N)$ pointwise, and $G_{\mathbf A}$ preserves it.} For $x\in P_0$ and $y\in G_{\mathbf A}\cap N$, we have $[x,y]\in N$ because $N$ is normal, and $[x,y]\in P_0$ because $P_0\triangleleft G_{\mathbf B}\ni y$. So $(\rho(x)-1)f_\omega(y)=f_\omega(xyx^{-1})-f_\omega(y)=f_\omega([x,y])=0$ by Step 1. Elements of $C_{\mathbf A}$ commute with $G_{\mathbf A}$. Equivariance gives the last claim.

\emph{Step 3: $G_{\mathbf A}$ acts trivially on $E_{\mathbf A}$.} Let $u$ be one of the two standard simple closed curves in $\mathbf A$ meeting once; $T_u$ and the other twist generate $G_{\mathbf A}$. Choose an arc $\beta$ in $\Pi$ from $u\cap\partial$-collar to $c$, and let $v$ be the band sum of $u$ and $c$ along $\beta$, i.e.\ the boundary component of a regular neighbourhood of $u\cup\beta\cup c$ isotopic to neither. Then:
\begin{itemize}
\item In $T$, $v$ is isotopic to $u$ (the disk at $c$ absorbs $c\cup\beta$). Since $\Mod(T,x_c)\to\Mod(T)$ is an isomorphism, $T_vT_u^{-1}$ maps to $1$, i.e.\ $T_vT_u^{-1}\in P_0$. By Step 2, $\rho(T_v)e=\rho(T_vT_u^{-1})\rho(T_u)e=\rho(T_u)e$ for $e\in E_{\mathbf A}$.
\item $v\cap\Pi$ is an arc from $r$ to $r$ going once around $c$, which separates $c$ from $c'$ in $\Pi$. Take an arc in $\Pi$ from $c$ to $c'$ crossing $v$ once, and close it up by an arc from $c'$ to $c$ in the connected surface $\Sigma_g\setminus\operatorname{int}\mathbf B$. This gives a simple closed curve $d$ (Figure~\ref{fig:pants}) with $d\cap\mathbf A=\emptyset$ and $|d\cap v|=1$. Then $T_d\in C_{\mathbf A}$ fixes $E_{\mathbf A}$, and $T_vT_dT_v=T_dT_vT_d$.
\end{itemize}
For $e\in E_{\mathbf A}$ we get $\rho(T_u)^2e=\rho(T_vT_dT_v)e=\rho(T_dT_vT_d)e=\rho(T_u)e$. Since $\rho(T_u)$ is invertible, $\rho(T_u)e=e$.

\emph{Step 4: $E_{\mathbf A}=0$.} By Step 3, $f_\omega|_{G_{\mathbf A}\cap N}$ is invariant under conjugation by $G_{\mathbf A}$. The transfer $V:G_{\mathbf A}\to E_{\mathbf A}$ is then a homomorphism with $V(y)=[G_{\mathbf A}:G_{\mathbf A}\cap N]\,f_\omega(y)$ for $y\in G_{\mathbf A}\cap N$. For a generator $T_u$ and $k$ with $T_u^k\in N$, we have $kV(T_u)=V(T_u^k)$, a multiple of $f_\omega(T_u^k)$. Its coordinates $\chi_\omega(T^k_{\gamma^{-1}u})$ vanish by Lemma~\ref{lem:twist}. Hence $V=0$ and $f_\omega(G_{\mathbf A}\cap N)=0$. By equivariance, the same holds for every one-holed torus, since all one-holed tori with connected complement are $G$-equivalent.

\emph{Step 5: $a=0$.} Let $B\to\Mbar_{1,1}$ be a finite cover carrying a family of stable elliptic curves with zero section; for example the modular curve $X(3)$. Over $B^\circ=Y(3)$ choose a nowhere-vanishing relative differential $\eta$, which is possible since $B^\circ$ is Stein, and use the coordinate $\int_o\eta$ near $o$. Attach the elliptic curves at $o$ to a fixed general curve of genus $g-1$. This gives a test family with plumbing datum over $B^\circ$, whose monodromy group lies in $G_{\mathbf A}$ for a one-holed torus $\mathbf A$. By Step 4 and Lemma~\ref{lem:plumbing}(c),(d), $\deg f^*D=0$. But $\deg f^*\lambda>0$, since the Hodge bundle of $\Mbar_{1,1}$ has positive degree. So $a=0$ and $D=0$, contradicting Lemma~\ref{lem:energy}(b).
\end{proof}

\subsection{A fractional exponent at a cusp}\label{ss:RH}

\begin{lemma}\label{lem:RH}
Let $f:B=\Mbar_{0,4}\to\Mbar_{g,n}$ be a configuration family (type C or M$_i$) with $\deg f^*D>0$. Then there are a cusp with cusp curve $X_0$, a sheet $s$ of a root chart of $\Def(X_0)$ with coordinates $(z_c,z_{\rm old},w)$, and an integer $1\le k\le M-1$, such that the coefficient $F_{s,k}(0,w_0)$ of $z_c^k$ in a primitive $F_s$ of $\omega$, evaluated at $X_0$, is nonzero. Here $X_0$ has coordinates $(0,0,w_0)$.
\end{lemma}

\begin{proof}
$B^\circ=\Mbar_{0,4}\setminus\{\text{cusps}\}$ carries a plumbing datum. On $R_b=(\mathbb P^1;0,1,\infty,\lambda)$ use the coordinates $z$, $z-1$, $1/z$, $z-\lambda$; on $Y$ use fixed coordinates. By Lemma~\ref{lem:energy} and Lemma~\ref{lem:plumbing}(d), some component $W\to B^\circ$ has $\Omega_0\ne0$. Let $\hat W$ be the smooth compactification of $W$. Then $\hat W\to B\cong\mathbb P^1$ is a finite map of some degree $d$, \'etale over $B^\circ$. The form $\Omega_0$ extends holomorphically to $\hat W$, since it is the pullback of $\omega_j$ under the extension $\hat W\to\tilde B_j$. Let $s$ be the number of points of $\hat W$ over the three cusps, and $e_x$ the ramification index at such a point $x$. Riemann--Hurwitz gives $\deg K_{\hat W}=-2d+\sum_x(e_x-1)=d-s$.

Near a cusp, the coordinate of $\Mbar_{0,4}$ is the versal smoothing parameter $t_c$ of the new node. Let $\sigma$ be a uniformizer at $x$, so $t_c=\sigma^{e_x}\cdot(\text{unit})$. Suppose that for every $x$ the local primitive of $\Omega_0$ were of the form $\mathrm{const}+O(\sigma^{e_x})$. Then $\operatorname{ord}_x\Omega_0\ge e_x-1$ for all $x$, so $\deg(\Omega_0)\ge\sum_x(e_x-1)=3d-s>d-s$, which is impossible. Hence at some $x$ the primitive has a nonzero term $\sigma^m$ with $1\le m<e_x$.

Near the cusp, $f$ is the curve $b\mapsto(t_{\rm old},t_c,w)=(0,t_c,w(t_c))$ in $\Def(X_0)$, where $t_c$ is a coordinate on $B$ and $w(0)=w_0$. We compare three local descriptions of the normalization $\mathfrak B$ of $(B\times_{\overline M}\overline Y)_{\rm red}$ over a small disk $D\ni$ cusp.

\emph{(i) Root chart.} By Lemma~\ref{lem:rootchart}, $\overline X_N$ near the points over $X_0$ is the quotient of the disjoint union of the sheets by $\Gamma_{X_0}$. For general attaching points $\Aut(X_0)=1$. Indeed, for attaching points outside a proper closed subset, the exterior components have no nontrivial automorphism preserving the set of attaching points, so an automorphism of $X_0$ fixes them pointwise. It then maps each of the two three-pointed rational components to itself fixing its three special points, hence fixes it pointwise. So $\Gamma_{X_0}=\mu_M^l$, and the quotient group of the root chart is $\mu_M^l$, acting by root changes. The preimage of $f(D)$ in a sheet is the disk $\delta_s=\{z_{\rm old}=0,\ w=w(z_c^M)\}$, parametrized by $z_c$. A root change of an old coordinate fixes $\delta_s$ pointwise and maps the sheet $s$ to another sheet $s'$; the pullbacks of $\omega$ to $\delta_s$ and $\delta_{s'}$ coincide under this identification, since root changes are the deck transformations. Hence $\mathfrak B$ is locally a disjoint union of disks $\delta_s/\mathrm{Stab}(\delta_s)$, where the stabilizer acts on $z_c$ through a subgroup of $\mu_M$. Thus each local component of $\mathfrak B$ has a coordinate $\varsigma$ with $\varsigma^{e'}=t_c$ for some $e'\mid M$, and the pullback of $\omega$ to it is the image of $\omega_s|_{\delta_s}$.

\emph{(ii) Plumbing.} By Lemma~\ref{lem:plumbing}(d), $W\to\mathfrak B$ is finite and dominant onto a component, and $\Omega_0$ is the pullback of $\omega$. Over $D^*=D\setminus\{\text{cusp}\}$ both $W\to B^\circ$ and $\mathfrak B\to B$ are coverings, so $W\to\mathfrak B$ is a covering over $D^*$. It extends to a cyclic branched cover of disks $\sigma\mapsto\varsigma=\sigma^{e_x/e'}\cdot(\text{unit})$ near $x$.

\emph{(iii) Exponents.} Expand primitives in fractional powers of $t_c$. Pullback along the cyclic covers $\delta_s\to\mathfrak B$ (with $t_c=z_c^M$) and $\hat W\to\mathfrak B$ (with $t_c=\sigma^{e_x}$) does not change the set of exponents, measured in $t_c$, of the nonzero terms. By the Riemann--Hurwitz step, the primitive of $\Omega_0$ at $x$ has a nonzero term of exponent $\beta=m/e_x\in(0,1)$ in $t_c$. Hence so does the primitive of $\omega_s|_{\delta_s}$, for a sheet $s$ over the image point. Since $\beta\in\frac1{e'}\Z$ and $e'\mid M$, this term is $z_c^k$ with $k=M\beta\in\{1,\dots,M-1\}$. Write $F_s=\sum_\nu F_{s,\nu}(z_{\rm old},w)z_c^\nu$. Then $F_s(z_c,0,w(z_c^M))=\sum_\nu F_{s,\nu}(0,w_0)z_c^\nu+O(z_c^M)$, because $w(z_c^M)-w_0=O(z_c^M)$. So the coefficient of $z_c^k$ along $\delta_s$ is $F_{s,k}(0,w_0)$, which is therefore nonzero.
\end{proof}

\subsection{From the fractional exponent to a cotangent section}\label{ss:section}

\begin{proposition}\label{prop:section}
In the situation of Lemma~\ref{lem:RH} there are $m>0$ and $\sigma\in H^0(\Mbar_{g-1,n\sqcup\{p,q\}},(L_p\otimes L_q)^{\otimes m})$ with $\sigma(X_0)\ne0$.
\end{proposition}

\begin{proof}
Fix $k$ as in Lemma~\ref{lem:RH}, and $M$ divisible by the exponent of $G/N$, with $k<M$. Increasing $M$ by a factor $r$ replaces $k$ by $rk$ and changes nothing below.

\emph{Local definition.} Let $Y'=(C',p,q)\in\Mbar_{g-1,n\sqcup\{p,q\}}$ and $X'=\xi(Y')$. Choose a chart $\Def(X')$ with coordinates $(t,t_2,\dots,t_l,w)$, where $t$ smooths the node $c$ formed by $p\sim q$. Then $\xi$ identifies a chart $\Def(Y')$ with $\{t=0\}$, equivariantly for $\Aut(Y')$. Since $p$ and $q$ are labelled, $\Aut(Y')$ is the subgroup of $\Aut(X')$ preserving the branch $\{t=0\}$ and the ordering of its two sides. On the root chart $t=z^M$, $t_i=z_i^M$, choose on each sheet $s$ a holomorphic primitive $F_s$ of $\omega$. Write
\[
F_s=\sum_{\nu\ge0}F_{s,\nu}(z_2,\dots,z_l,w)\,z^\nu,\qquad u_s=F_{s,k}.
\]
For $l'\ge1$ put $\Sigma_{l'}=\sum_su_s^{Ml'}$, the sum over all $[G:N]$ sheets.

\emph{Independence.} Since $k\ge1$, constants of integration do not change $u_s$. A root change $z_i\mapsto\zeta z_i$ ($i\ge2$, $\zeta^M=1$) permutes the sheets, and so does $z\mapsto\zeta z$, which also multiplies every $u_s$ by $\zeta^{-k}$. Hence $\Sigma_{l'}$ is invariant under $\mu_M^l$, and it is a holomorphic function of $(t_2,\dots,t_l,w)$, i.e.\ on $\Def(Y')$.

\emph{Transformation law.} Let $(t',t'_i,w')$ be other coordinates. Then $t'=At$ and $t_i'=A_it_{\pi(i)}$, with units $A,A_i$ and a permutation $\pi$, and $w'$ is a holomorphic function of $(t,t_i,w)$. On root charts $z'=z\,a$, where $a=A^{1/M}$ depends on $z$ only through $z^M$; $z_i'=z_{\pi(i)}A_i^{1/M}$ and $w'$ depend on $z$ only through $z^M$. Hence $z_i'=z_i'|_{z=0}+O(z^M)$, $w'=w'|_{z=0}+O(z^M)$ and $a=a_0+O(z^M)$, where $a_0=a|_{z=0}$. Write the primitive in the new chart as $F'=\sum_\nu F'_\nu(z',w')z'^\nu$ and substitute. Since $k<M$, the coefficient of $z^k$ in $F'$ is $F'_k(z'|_{0},w'|_0)\,a_0^k$. All other terms contribute to degrees $\nu+jM\ne k$. So
\[
u_s=a_0^k\,(u'_{s'}\circ\text{coordinate change on }\{t=0\}),\qquad u_s^M=A_0^k\,u'^M_{s'},\quad A_0=A|_{t=0}.
\]
The conormal line of $\{t=0\}$ is $L_p\otimes L_q$, with frames $dt|_{t=0}$ and $dt'|_{t'=0}=A_0\,dt|_{t=0}$. Hence $u_s^M\,(dt)^{\otimes k}$ is independent of the chart, up to the permutation of sheets $s\leftrightarrow s'$. So
\[
\sigma_{l'}=\Sigma_{l'}\cdot(dt|_{t=0})^{\otimes kl'}
\]
is a well-defined section of $(L_p\otimes L_q)^{\otimes kl'}$ over $\Def(Y')$. The same computation with $(t',t'_i,w')=g^*(t,t_i,w)$ for $g\in\Aut(Y')$, which permutes sheets, shows $\Aut(Y')$-invariance. The sections on different charts agree on overlaps by the transformation law, hence glue to a section $\sigma_{l'}$ on the stack $\Mbar_{g-1,n\sqcup\{p,q\}}$.

\emph{Nonvanishing.} At $Y'=X_0$, Lemma~\ref{lem:RH} gives $u_s(X_0)=F_{s,k}(0,w_0)\ne0$ for some sheet $s$. Newton's identities express the elementary symmetric functions of the finite list $(u_s(X_0)^M)_s$ through its power sums. So $\Sigma_{l'}(X_0)\ne0$ for some $1\le l'\le[G:N]$. Take $m=kl'$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:finite}}\label{ss:proof}

We argue by induction on $n$. Let $0\ne\chi\in H^1(N;\Q)$, and take $\omega$ and $D$ as above.

\emph{The case $n=0$.} Suppose first $b_0=0$. Then Proposition~\ref{prop:tests}(ii),(iii) give $0\le b_i\le2b_0=0$ for all $i$, so $D=a\lambda$, contradicting Proposition~\ref{prop:notlambda}. Hence $b_0>0$, i.e.\ $D$ has positive degree on the type (C) configuration family. Lemma~\ref{lem:RH} and Proposition~\ref{prop:section} give a section of some $(L_p\otimes L_q)^{\otimes m}$ that is nonzero at $X_0$. Since $h=g-3\ge2$, this contradicts Proposition~\ref{prop:keelobs}.

\emph{The case $n\ge1$.} If $c_i>0$ for some $i$, the same argument with the type (M$_i$) family ($h=g-2\ge3$) gives a contradiction. So $c_i=0$ for all $i$, and Proposition~\ref{prop:tests}(v),(vi) give $\deg D|_{F_n}=-\sum_jb_{0,\{n,j\}}\le0$, hence $=0$.

The family $F_n$ restricted to $B^\circ=C\setminus\{x_1,\dots,x_{n-1}\}$ is a family of smooth curves, i.e.\ a plumbing datum with $l=0$. By the Birman exact sequence its monodromy group is $K_n=\ker(\PMod(\Sigma_{g,n})\to\PMod(\Sigma_{g,n-1}))$. By Lemma~\ref{lem:plumbing}(d),(b), every $\chi_{\gamma^*\omega}$ vanishes on $K_n\cap N$. Since $\chi=2\operatorname{Re}\chi_\omega$, $\chi$ vanishes on $K_n\cap N$. It therefore descends to a nonzero class on $\bar N=N/(K_n\cap N)$, which is a finite-index subgroup of $\PMod(\Sigma_{g,n-1})$. This contradicts the induction hypothesis. \qed
%======================================================================
\section{Hilbert-valued holomorphic forms}\label{sec:T}
%======================================================================

Throughout, $g\ge5$, $n\ge0$, $G=\PMod(\Sigma_{g,n})$ and $d=3g-3+n$. A \emph{unitary local system} on $\cM_{g,n}$ is a separable Hilbert space $\cV$ with a unitary representation $U:G\to U(\cV)$, viewed as a flat Hilbert bundle on the orbifold $\cM_{g,n}=[\mathcal T_{g,n}/G]$. Theorem~\ref{thm:T} follows from Proposition~\ref{prop:harmonic} and the following.

\begin{theorem}[Vanishing theorem]\label{thm:vanish}
Every closed holomorphic $1$-form of finite $L^2$ energy on $\cM_{g,n}$ with values in a unitary local system vanishes.
\end{theorem}

Here the energy is taken with respect to a Poincar\'e-type metric (Definition~\ref{def:poinc}). Since all such metrics are quasi-isometric, finiteness does not depend on the choice.

Sections~\ref{sec:T}--\ref{sec:Tproof} prove Theorem~\ref{thm:vanish}. In this section we fix the metric and reduce property (T) to Theorem~\ref{thm:vanish}. Section~\ref{sec:Ttrace} analyses a finite-energy form near the boundary and shows that its energy class restricts to boundary strata through traces. Section~\ref{sec:Tspec} contains the spectral window at a cusp and the continuous-spectrum form of Keel's obstruction, and Section~\ref{sec:Tproof} completes the proof.

\subsection{Poincar\'e-type metrics}

\begin{definition}\label{def:poinc}
A Hermitian orbifold metric on $\cM_{g,n}$ is of \emph{Poincar\'e type} if, for every stable curve $X$, it is quasi-isometric on a smaller chart in $\Def(X)^\circ$ to the model
\[
\mathsf g_X=\sum_{i=1}^l\frac{|dt_i|^2}{|t_i|^2\log^2|t_i|^2}+\sum_a|dw_a|^2 .
\]
In terms of $t_i=e^{-s_i+\sqrt{-1}\theta_i}$, the $i$-th summand is $\tfrac14(ds_i^2+d\theta_i^2)/s_i^2$.
\end{definition}

\begin{lemma}\label{lem:metric}
\begin{enumerate}[label=(\alph*)]
\item There is a complete K\"ahler metric $\omega_{g,n}$ of Poincar\'e type and finite volume on $\cM_{g,n}$.
\item Any two Poincar\'e-type metrics are quasi-isometric.
\item In $\mathsf g_X$-norms, a $1$-form $\alpha=\sum_i\phi_i\,dt_i/t_i+\sum_a\psi_adw_a$ satisfies $|\alpha|^2\asymp\sum_i s_i^2|\phi_i|^2+\sum_a|\psi_a|^2$. The volume form is $\asymp\prod_i s_i^{-2}ds_i\,d\theta_i\cdot dV_w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\omega_{g,n}=-\mathrm{Ric}(\omega_{\rm WP})$ be the Ricci metric of the Weil--Petersson metric, a K\"ahler metric on $\cM_{g,n}$ \cite{LSY}. Melrose--Zhu \cite[Thm.~5 and (8.2), (8.4)]{MZ} give its pointwise asymptotics in node coordinates near any stable curve $X$, including the case with marked points. The normal part has leading term $\tfrac34\sum_i|dt_i|^2/(|t_i|^2(\log|t_i|)^2)$, the error terms are of lower order, and the tangential part converges to the Ricci metric of the boundary stratum through $X$. That limit is smooth and positive definite near $X$, since $X$ lies in the open part of its stratum. Hence $\omega_{g,n}$ is quasi-isometric to $\mathsf g_X$ on a smaller chart, i.e.\ it is of Poincar\'e type. Completeness and finiteness of the volume follow from the model and the compactness of $\Mbar_{g,n}$. In the variable $s_i$, the $i$-th summand of $\mathsf g_X$ is $\tfrac14(ds_i^2+d\theta_i^2)/s_i^2$. The $s_i$-length $\int^\infty ds_i/s_i$ diverges, and the volume factor $\int^\infty s_i^{-2}ds_i$ converges. (b) $\Mbar_{g,n}$ is compact, so it is covered by finitely many charts. (c) This is immediate from the model.
\end{proof}

\begin{lemma}[Product charts for forgetful maps]\label{lem:prodchart}
Let $\pi:\Mbar_{g,n}\to\Mbar_{g,n-1}$ forget the last point. The orbifold $\Mbar_{g,n-1}$ is covered by finitely many relatively compact orbifold charts $[U_\alpha/G_\alpha]\hookrightarrow\Mbar_{g,n-1}$, with $U_\alpha\subset\Def(X_\alpha)$ and $G_\alpha=\Aut(X_\alpha)$, having the following property. For each $\alpha$ there are a subgroup $H_\alpha\le G_\alpha$, a disk $\Delta_\alpha$, and an $H_\alpha$-equivariant holomorphic map $\iota_\alpha:U_\alpha\times\Delta_\alpha\to\Mbar_{g,n}$ factoring through an open orbifold embedding $[(U_\alpha\times\Delta_\alpha)/H_\alpha]\hookrightarrow\Mbar_{g,n}$ with $\pi\circ\iota_\alpha=\operatorname{pr}_1$ on charts. On $U_\alpha^\circ\times\Delta_\alpha$, the pullback $\iota_\alpha^*\omega_{g,n}$ is quasi-isometric to $\operatorname{pr}_1^*\omega_{g,n-1}+|d\zeta|^2$.
\end{lemma}

\begin{proof}
Let $X_\alpha\in\Mbar_{g,n-1}$ and let $U_\alpha\subset\Def(X_\alpha)$ be a $G_\alpha$-invariant chart, where $G_\alpha=\Aut(X_\alpha)$. Choose a smooth unmarked point $x_\alpha\in X_\alpha$ outside the fixed loci of all elements of $G_\alpha$ acting nontrivially on the irreducible component containing $x_\alpha$, and put $H_\alpha=\operatorname{Stab}_{G_\alpha}(x_\alpha)$. Then $H_\alpha$ fixes that component pointwise. On the universal curve $\mathcal C_\alpha\to U_\alpha$, which is smooth over $U_\alpha$ near $x_\alpha$, averaging a local fibre coordinate at $(X_\alpha,x_\alpha)$ over $H_\alpha$ and shrinking $U_\alpha$ gives an $H_\alpha$-invariant neighbourhood $W_\alpha\cong U_\alpha\times\Delta_\alpha$ of $(X_\alpha,x_\alpha)$ (with $H_\alpha$ acting trivially on $\Delta_\alpha$) avoiding nodes and marks and disjoint from $g(W_\alpha)$ for all $g\in G_\alpha\setminus H_\alpha$. Placing the $n$-th point at $\zeta\in\Delta_\alpha$ defines $\iota_\alpha$. Two points of $W_\alpha$ represent isomorphic $n$-pointed curves precisely when they lie in the same $H_\alpha$-orbit, since any isomorphism induces an element of $G_\alpha$ mapping $W_\alpha$ into itself; hence $[(U_\alpha\times\Delta_\alpha)/H_\alpha]\hookrightarrow\Mbar_{g,n}$ is an open orbifold embedding. On $U_\alpha^\circ\times\Delta_\alpha$ the boundary of $\Mbar_{g,n}$ pulls back to $\operatorname{pr}_1^{-1}$ of the boundary of $\Mbar_{g,n-1}$ with the same node coordinates, so the model metrics agree with the extra coordinate $\zeta$, and Lemma~\ref{lem:metric}(b) applies. By compactness, finitely many charts suffice.
\end{proof}

\subsection{From the failure of (T) to a finite-energy holomorphic form}

\begin{proposition}\label{prop:harmonic}
If $G$ does not have property (T), there is a nonzero closed holomorphic $1$-form of finite energy on $\cM_{g,n}$ with values in a unitary local system.
\end{proposition}

By Shalom's theorem \cite{Shalom} (a finitely generated group without property (T) admits a unitary representation with nonzero reduced first cohomology), there is a unitary representation $(U,\cV)$ and a cocycle $b$ whose class in reduced cohomology $\overline H^1(G,U)$ is nonzero. Fix a finite generating set $\mathcal S$ of $G$ and put
\[
\delta(v)=\max_{s\in\mathcal S}\|U_sv+b(s)-v\|.
\]
If $\inf\delta=0$, choose $v_k$ with $\delta(v_k)\to0$. Then $b(s)=\lim(1-U_s)v_k$ on $\mathcal S$, hence on all of $G$, so $b$ lies in the closure of the coboundaries. This is excluded, so $\inf\delta>0$, and after rescaling $b$ we may assume $\delta\ge1$. If $\cV$ is real, complexify; the infimum is unchanged.

\begin{lemma}[Local sections at a corner]\label{lem:localsec}
Let $X$ have nodes $e_1,\dots,e_l$, put $T_i=T_{e_i}$, and let $\mu$ be the joint spectral measure of the commuting unitaries $U_{T_1},\dots,U_{T_l}$ on $\mathbb T^l$, with angles $\theta=(\theta_1,\ldots,\theta_l)\in(-\pi,\pi]^l$. Realize $\cV$ as $L^2(\mathbb T^l,\mu;\mathcal K)$, a direct integral.
\begin{enumerate}[label=(\alph*)]
\item There is a unique measurable field $v$, vanishing where all $\theta_i=0$, with $b(T_i)=(1-e^{\sqrt{-1}\theta_i})v$ for all $i$. Moreover
\[
I(v):=\int\sum_i|\theta_i|\,\|v(\theta)\|^2\,d\mu(\theta)<\infty .
\]
\item On the universal cover $\mathbb H^l\times\Delta^m$ of $\Def(X)^\circ$, with $t_j=e^{2\pi\sqrt{-1}(x_j+\sqrt{-1}y_j)}$, set
\[
F(x,y,w)=\bigl(1-e^{\sqrt{-1}\sum_j\theta_jx_j-\sum_j|\theta_j|y_j}\bigr)v .
\]
Then $F$ is a Hilbert-valued section with $\|F\|^2\le4(1+|x|+|y|)I(v)$. It satisfies $U_{T_i}F(x,y,w)+b(T_i)=F(x+e_i,y,w)$, and $dF$ has finite energy over a fundamental domain $\{0\le x_j<1,\ y_j\ge y_0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since the $T_i$ commute, the cocycle identity gives $(1-U_{T_j})b(T_i)=(1-U_{T_i})b(T_j)$. Where some $\theta_j\ne0$, set $v=(1-e^{\sqrt{-1}\theta_j})^{-1}b(T_j)$. This does not depend on $j$, by the identity, and it satisfies $b(T_i)=(1-e^{\sqrt{-1}\theta_i})v$ also for indices with $\theta_i=0$. Indeed, by Lemma~\ref{lem:twist}(a), $b(T_i)$ has no component where $\theta_i=0$. The same lemma shows $b(T_i)=0$ on the joint fixed set. By Lemma~\ref{lem:twist}(b), $\int_{\theta_i\ne0}|1-e^{\sqrt{-1}\theta_i}|^{-1}\|b(T_i)\|^2d\mu<\infty$, and the integrand equals $|1-e^{\sqrt{-1}\theta_i}|\,\|v\|^2\asymp|\theta_i|\,\|v\|^2$.

(b) $|1-e^{\sqrt{-1}\phi-r}|\le2\min(1,|\phi|+r)$ for $r\ge0$, which gives the norm bound. The equivariance is a direct computation. For the energy, by Lemma~\ref{lem:metric}(c), $\partial_{y_j}F$ contributes at most $C\int\theta_j^2e^{-2|\theta_j|y_j}\|v\|^2\,dy_j\,d\mu\le C|\theta_j|\|v\|^2$ after integration over $y_j$. Here the metric factor $y_j^2$ and the volume factor $y_j^{-2}$ cancel, while the other variables carry the integrable factors $dy_k/y_k^2$. The $x_j$-derivatives are the same.
\end{proof}

\begin{lemma}[Averaging over the chart group]\label{lem:avg}
Let $\Lambda_X$ be the local orbifold group of $\Def(X)/\Aut(X)$, an extension of $\Aut(X)$ by $\Z^l=\langle T_1,\dots,T_l\rangle$, acting on $\mathbb H^l\times\Delta^m$. Then
\[
F^\sharp(p)=\frac1{|\Aut(X)|}\sum_{[\gamma]\in\Lambda_X/\Z^l}\bigl(U_\gamma F(\gamma^{-1}p)+b(\gamma)\bigr)
\]
is well defined and $\Lambda_X$-equivariant, $\sup\|F^\sharp-F\|<\infty$ on $\{y_j\ge y_0\}$, and $dF^\sharp$ has finite $L^2$ energy on a local fundamental domain of $\Lambda_X$ in $\{y_j\ge y_0\}$ (i.e.\ on $\Def(X)^\circ/\Aut(X)$ for a shrunk chart).
\end{lemma}

\begin{proof}
Replacing $\gamma$ by $\gamma T$ with $T\in\Z^l$ does not change the summand, by the $\Z^l$-equivariance of $F$. An affine average of equivariant affine maps is equivariant.

Fix $\gamma$ and let $\pi$ be the permutation of the nodes induced by $\gamma$, so $\gamma T_i\gamma^{-1}=T_{\pi(i)}$. In the coordinates $(x,y)$, $\gamma^{-1}$ acts by $x_j\mapsto x_{\pi(j)}+c_j(t,w)$, $y_j\mapsto y_{\pi(j)}+c'_j(t,w)$, with $c_j,c'_j$ bounded on a shrunk chart, because $\gamma$ permutes the $t_j$ up to holomorphic units $t'_j=A_j(t,w)t_{\pi(j)}$. The unitary $U_\gamma$ maps the joint spectral subspace at $\theta$ to that at $\pi\theta$, where $(\pi\theta)_{\pi(i)}=\theta_i$. The cocycle identity for $\gamma T_i=T_{\pi(i)}\gamma$ gives
\[
U_\gamma b(T_i)=b(T_{\pi(i)})-(1-U_{T_{\pi(i)}})b(\gamma).
\]
Write $b(\gamma)=b_0+b_1$ with $b_0$ in the joint fixed space and $b_1$ orthogonal to it. Comparing the components at $\pi\theta$, where some angle is nonzero, gives $U_\gamma v=v-b_1$ as measurable fields. Hence
\[
U_\gamma F(\gamma^{-1}p)+b(\gamma)=\bigl(1-e^{\sqrt{-1}\sum\theta_j(x_j+c_j)-\sum|\theta_j|(y_j+c_j')}\bigr)(v-b_1)+b_0+b_1 ,
\]
with the angles relabelled. Subtract $F(p)=(1-e^{\sqrt{-1}\sum\theta_jx_j-\sum|\theta_j|y_j})v$. On $\{y_j\ge y_0\}$ the difference is bounded by
\[
\|e^{\sqrt{-1}\sum\theta_jx_j-\sum|\theta_j|y_j}(1-e^{\sqrt{-1}\sum\theta_jc_j-\sum|\theta_j|c_j'})v\|+3\|b(\gamma)\|\le C\,I(v)^{1/2}+3\|b(\gamma)\| ,
\]
using $|1-e^{\sqrt{-1}\phi-\kappa}|\le C\min(1,\sum_j|\theta_j|)$ for bounded $c_j,c'_j$, and $\min(1,\sum|\theta_j|)^2\le\sum|\theta_j|$.

Finally, the differential of each summand $p\mapsto U_\gamma F(\gamma^{-1}p)+b(\gamma)$ is $U_\gamma\cdot(\gamma^{-1})^*dF$, the pullback of $dF$ by a local orbifold automorphism up to the unitary $U_\gamma$. Since $\omega_{g,n}$ is $\Lambda_X$-invariant, its pointwise norm at $p$ equals that of $dF$ at $\gamma^{-1}p$. After shrinking the chart, $\gamma^{-1}$ maps a local fundamental domain of $\Lambda_X$ in $\{y_j\ge y_0\}$ into $\{y_j\ge y_0'\}$ ($y_0'>0$), where $|dF|^2dV$ is $\Z^l$-invariant; hence each summand has finite $L^2$ energy on the fundamental domain by Lemma~\ref{lem:localsec}(b) and Lemma~\ref{lem:metric}(b), and so does the finite average $dF^\sharp$.
\end{proof}

\begin{lemma}[Global section]\label{lem:globalsec}
There is a $G$-equivariant affine map $\mathcal F:\mathcal T_{g,n}\to\cV$ whose differential descends to a closed $L^2$ form $\eta$ on $\cM_{g,n}$.
\end{lemma}

\begin{proof}
For each stable curve $X$ choose a chart $\Def(X)$ and the section $F_X=F^\sharp$ of Lemma~\ref{lem:avg}, defined on the preimage in $\mathcal T_{g,n}$ of $\Def(X)^\circ/\Aut(X)$. Over a point of $\cM_{g,n}$ take any smooth local equivariant section. By compactness of $\Mbar_{g,n}$ choose finitely many such charts $\mathcal U_\alpha$, with relatively compact shrinkings $\mathcal U'_\alpha$ still covering, and a smooth partition of unity $(\rho_\alpha)$ on $\Mbar_{g,n}$ subordinate to $(\mathcal U'_\alpha)$. In node coordinates the normal components satisfy $|\partial_{t_i}\rho\,dt_i|_{\mathsf g}\le C|t_i|\log|t_i|^{-1}|\partial_{t_i}\rho|$, and similarly for $d\bar t_i$, while the tangential components satisfy $|\partial_{w_a}\rho\,dw_a|_{\mathsf g}\le C|\partial_{w_a}\rho|$, which is bounded but does not decay. So $d\rho_\alpha$ is bounded for the Poincar\'e metric. Put $\mathcal F=\sum_\alpha\rho_\alpha F_\alpha$, an affine combination of equivariant sections, hence equivariant. On $\mathcal U'_\beta$,
\[
d\mathcal F=\sum_\alpha\rho_\alpha\,dF_\alpha+\sum_\alpha d\rho_\alpha\otimes(F_\alpha-F_\beta),
\]
where each $dF_\alpha$ is $L^2$ by Lemma~\ref{lem:localsec}(b) and Lemma~\ref{lem:avg}. Since the volume is finite, it suffices to show that $F_\alpha-F_\beta$ is bounded on $\mathcal U'_\alpha\cap\mathcal U'_\beta$.

We make no assumption on the relative position of the node sets of the centres. Since $F_\alpha$ and $F_\beta$ are $G$-equivariant, $\|F_\alpha-F_\beta\|$ is $G$-invariant. Let $x\in\overline{\mathcal U'_\alpha\cap\mathcal U'_\beta}\subset\Mbar_{g,n}$ have nodes $\mathcal N_x$, let $\mathcal W_x$ be a small contractible chart around $x$ (with node coordinates satisfying $|t_j|\le1$), and fix one connected component $\widetilde{\mathcal W}_x^\circ\subset\mathcal T_{g,n}$ over $\mathcal W_x^\circ$. Let $F_x$ be the section of Lemma~\ref{lem:avg} built on $\widetilde{\mathcal W}_x^\circ$ from $\mathcal N_x$. By $G$-invariance it suffices to show that $F_\alpha-F_x$ is bounded on $\widetilde{\mathcal W}_x^\circ$ (and similarly for $\beta$), and then cover the compact set $\overline{\mathcal U'_\alpha\cap\mathcal U'_\beta}$ by finitely many $\mathcal W_x$. (If $\mathcal U_\alpha$ is an interior chart, $\mathcal N_x=\emptyset$ and $F_\alpha,F_x$ are smooth on the compact closure of $\mathcal W_x\subset\cM_{g,n}$, so their difference is bounded.)

To prove the claim for a boundary chart $\mathcal U_\alpha$, choose $g_\alpha\in G$ with $g_\alpha^{-1}\widetilde{\mathcal W}_x^\circ\subset\widetilde{\mathcal U}_\alpha^\circ$, where $\widetilde{\mathcal U}_\alpha^\circ$ is the reference lift on which the local section $F_\alpha^{\rm loc}$ of Lemma~\ref{lem:avg} is defined; then $F_\alpha(p)=U_{g_\alpha}F_\alpha^{\rm loc}(g_\alpha^{-1}p)+b(g_\alpha)$ on $\widetilde{\mathcal W}_x^\circ$. Conjugation $T\mapsto g_\alpha Tg_\alpha^{-1}$ maps a subset of the meridians of $\mathcal N_\alpha$ onto $\mathcal N_x$ (equivalently, $g_\alpha^{-1}\mathcal N_x g_\alpha\subset\mathcal N_\alpha$). By the cocycle identity, transferring the unaveraged section $F$ of Lemma~\ref{lem:localsec} by $g_\alpha$ shifts the spectral field $v_\alpha$ by the non-fixed projection of $b(g_\alpha)$ and changes the section by a bounded amount (at most $2\|b(g_\alpha)\|$, as in Lemma~\ref{lem:avg}). On the contractible chart $\mathcal W_x$, the coordinates $t_j^{(\alpha)}$ ($j\in\mathcal N_\alpha\setminus\mathcal N_x$) lie in small disks away from $0$, while for $j\in\mathcal N_x$ the coordinates $t_j^{(\alpha)}$ and $t_j^{(x)}$ differ by holomorphic units. Fixing compatible continuous branches of $\log t_j$ on $\widetilde{\mathcal W}_x^\circ$, both $x_j$ and $y_j$ are bounded for $j\in\mathcal N_\alpha\setminus\mathcal N_x$, and both $x_j^{(\alpha)}-x_j^{(x)}$ and $y_j^{(\alpha)}-y_j^{(x)}$ are bounded for $j\in\mathcal N_x$; taking charts with $|t_j|\le1$ gives $y_j\ge0$ throughout. By Lemma~\ref{lem:avg} it suffices to compare the unaveraged sections $F$ of Lemma~\ref{lem:localsec}, built on $\widetilde{\mathcal W}_x^\circ$ from the aligned meridian sets $\mathcal N_\alpha\supset\mathcal N_x$. Decompose spectrally with respect to $(U_{T_j})_{j\in\mathcal N_\alpha}$.
\begin{itemize}
\item Where $\theta_j\ne0$ for some $j\in\mathcal N_x$, the two fields $v$ coincide, and the exponents $E_\alpha,E_x$ have nonpositive real parts and bounded difference $|E_\alpha-E_x|\le C\sum_{j\in\mathcal N_\alpha}|\theta_j|$. Since $|e^{E_\alpha}-e^{E_x}|\le\min(2,|E_\alpha-E_x|)$, the difference is bounded by $C\min(1,\sum_{j\in\mathcal N_\alpha}|\theta_j|)\|v\|$.
\item Where $\theta_j=0$ for all $j\in\mathcal N_x$, $F_x=0$ there, and $\|F_\alpha\|\le C\min(1,\sum_{j\in\mathcal N_\alpha\setminus\mathcal N_x}|\theta_j|)\|v_\alpha\|$.
\end{itemize}
In both cases the square of the difference is at most $C\,I(v_\alpha)$.
\end{proof}

\begin{lemma}[Non-exactness]\label{lem:notexact}
$\eta$ does not lie in the $L^2$-closure of $\{d\phi:\phi\in C_c^\infty(\cM_{g,n},\cV)\}$.
\end{lemma}

\begin{proof}
Suppose $d\phi_k\to\eta$. Then $\mathcal F_k=\mathcal F-\phi_k$ is equivariant with $\|d\mathcal F_k\|_{L^2(\cM_{g,n})}\to0$. Fix a ball $B_0\subset\mathcal T_{g,n}$. For each $s\in\mathcal S$ fix a chain of balls $B_0,B_1,\dots,B_r=sB_0$ with consecutive intersections of positive volume. The covering $\mathcal T_{g,n}\to\cM_{g,n}$ has bounded multiplicity on compact sets, so $\int_{B_i}|d\mathcal F_k|^2\le C\|d\mathcal F_k\|^2$. Let $a_i$ be the mean of $\mathcal F_k$ over $B_i$. The Poincar\'e inequality on balls, valid for Hilbert-valued functions with the scalar constant, gives $\|\mathcal F_k-a_i\|_{L^2(B_i)}\le C\|d\mathcal F_k\|_{L^2(B_i)}$. Comparing on $B_i\cap B_{i+1}$ gives $\|a_i-a_{i+1}\|\le C\|d\mathcal F_k\|$. By equivariance $a_r=U_sa_0+b(s)$. Hence $\delta(a_0)\le C\|d\mathcal F_k\|\to0$, contradicting $\delta\ge1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:harmonic}]
On the complete Riemannian orbifold $(\cM_{g,n},\omega_{g,n})$, square-integrable $1$-forms with values in the flat Hilbert bundle split orthogonally as
\[
L^2\Omega^1=\overline{dC_c^\infty}\oplus\overline{d^*C_c^\infty\Omega^2}\oplus\mathcal H^1,
\]
where $\mathcal H^1$ is the space of $L^2$ forms that are weakly closed and coclosed (Kodaira; the proof is formal and works for Hilbert coefficients). Since $\eta$ is closed, it is orthogonal to the second summand. By Lemma~\ref{lem:notexact} its component $h\in\mathcal H^1$ is nonzero. Locally $h$ solves an elliptic system with scalar principal symbol, so it is smooth. On a complete K\"ahler manifold with flat unitary coefficients, $\Delta_d=2\Delta_{\bar\partial}=2\Delta_\partial$. By the Gaffney cutoff argument, an $L^2$ form with $\Delta_dh=0$ satisfies $\bar\partial h=\bar\partial^*h=\partial h=\partial^*h=0$. These operators respect the type decomposition, so $\alpha=h^{1,0}$ is holomorphic and $\partial$-closed, hence closed. If $\alpha=0$ then $h=h^{0,1}$, and $\bar h$ is a nonzero closed holomorphic form with values in the conjugate representation. Energy is preserved.
\end{proof}

%======================================================================
\section{Boundary traces and energy currents}\label{sec:Ttrace}
%======================================================================

Throughout this section $\alpha$ is a closed holomorphic $1$-form of finite energy on $\cM_{g,n}$ with values in a unitary local system. We expand $\alpha$ near the boundary, define its traces on boundary strata, and show that its energy current defines a class $D$ on $\Mbar_{g,n}$ whose restriction to a boundary stratum is the energy class of the trace. The degree of $D$ on a test curve is then a fibre energy (Corollary~\ref{cor:slices}).

\subsection{Boundary expansion and traces}

Let $\alpha$ be a closed holomorphic $1$-form of finite energy with values in $\cV$. Fix a chart $\Def(X)$ with nodes $e_1,\dots,e_l$. In a flat frame on the universal cover of $\Def(X)^\circ$, continuation around $t_j=0$ is $U_{T_j}=e^{2\pi\sqrt{-1}B_j}$, where the $B_j$ are commuting self-adjoint operators with $0\le B_j\le I$ and $E_{B_j}(\{1\})=0$. Then
\begin{equation}\label{eq:exp}
\alpha=t^B\Bigl(\sum_if_i\frac{dt_i}{t_i}+\sum_ah_a\,dw_a\Bigr),\qquad t^B=\prod_je^{B_j\log t_j},
\end{equation}
with $f_i,h_a$ single-valued holomorphic on $\Def(X)^\circ$.

\begin{lemma}[Extension]\label{lem:laurent}
\begin{enumerate}[label=(\alph*)]
\item The functions $f_i,h_a$ extend holomorphically across all axes, in the Hilbert norm.
\item The $t_i$-constant term of $f_i$ is orthogonal to $\ker B_i$.
\item Let $\mathcal L_i(s)$ be the $L^2$ norm of $t^Bf_i$ over the slice $\{s_i=s\}$, including the angle $\theta_i$ and the model volume of the other variables. Then $\int^\infty\mathcal L_i(s)^2\,ds<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the joint spectral representation of $(B_1,\dots,B_l)$, with spectral parameters $\beta\in[0,1)^l$. A Laurent coefficient $c_\nu(w)$ ($\nu\in\Z^l$) of $f_i$ or $h_a$ contributes $e^{-\langle\nu+\beta,s\rangle}\|c_\nu\|$, pointwise in $\beta$. Different $\nu$ are orthogonal after integrating over the angles, for fixed $\beta$. By Lemma~\ref{lem:metric}(c) the energy dominates
\[
\int\|e^{-\langle\nu+\beta,s\rangle}c_\nu\|^2\,W(s)\,ds\,d\mu(\beta)\,dV_w,
\]
where $W=s_i^2\prod_js_j^{-2}$ for $f_i$ and $W=\prod_js_j^{-2}$ for $h_a$. If $\nu_j\le-1$ then $\nu_j+\beta_j<0$, and $\int^\infty e^{2|\nu_j+\beta_j|s_j}s_j^{-2}ds_j=\infty$; restrict the other $s_k$ to a bounded interval to see this. So $c_\nu=0$ $\mu$-a.e. A Laurent series with only nonnegative exponents, convergent on the punctured polydisk, converges on the polydisk. This proves (a). For (b), the term with $\nu_i=0$ and $\beta_i=0$ in $f_i$ has weight $ds_i$ with no decay, so it must vanish. For (c), the $f_i$-part of the energy is exactly $\int\mathcal L_i(s)^2\,ds$, up to constants.
\end{proof}

\begin{lemma}[Monotonicity]\label{lem:monotone}
Let $\tau_i(s)$ be the model energy of the components of $\alpha$ tangential to $\{t_i=0\}$, i.e.\ all components except $dt_i/t_i$, over the slice $\{s_i=s\}$. Then $\tau_i$ is nonincreasing, and $\int^\infty\tau_i(s)\,s^{-2}ds<\infty$. In particular $\tau_i(s)<\infty$ for all large $s$.
\end{lemma}

\begin{proof}
After integrating over $\theta_i$, $\tau_i(s)$ is a sum over Laurent modes with $\nu_i\ge0$ of terms $e^{-2(\nu_i+\beta_i)s}A_\nu(\beta)$ with $A_\nu\ge0$. The tangential model weights do not involve $s_i$. Each term is nonincreasing in $s$. The integral bound is the tangential part of the energy.
\end{proof}

\begin{definition}[Trace]\label{def:trace}
The \emph{trace} of $\alpha$ at the branch $\{t_i=0\}$ is
\[
\tr_i\alpha=\prod_{j\ne i}t_j^{B_j}\Bigl(\sum_{j\ne i}P_{\ker B_i}f_{j,0}\frac{dt_j}{t_j}+\sum_aP_{\ker B_i}h_{a,0}\,dw_a\Bigr),
\]
where the subscript $0$ denotes the $t_i$-constant term.
\end{definition}

\begin{lemma}\label{lem:trace}
\begin{enumerate}[label=(\alph*)]
\item $\tr_i\alpha$ is independent of the chart. It is a closed holomorphic $1$-form on the open part of the normalization $\tilde\Delta_i$ of the branch, with values in the unitary local system $\cV^{U_{T_i}}$.
\item $\tr_i\alpha$ has finite energy for a Poincar\'e-type metric on $\tilde\Delta_i$.
\item Traces at different branches commute.
\item On bounded angular sectors, the restriction of $\alpha$ to tangential vectors converges strongly to $\tr_i\alpha$ as $s_i\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Under $t_i'=At_i$, $dt_i'/t_i'=dt_i/t_i+d\log A$, so the tangential coefficients change by $f_i\,d\log A$. Its constant term projected to $\ker B_i$ is $(P_{\ker B_i}f_{i,0})\,d\log A=0$ by Lemma~\ref{lem:laurent}(b). Changes of the other coordinates are tangential. A change of lift by $T_i$ acts by $e^{2\pi\sqrt{-1}B_i}$, which is the identity on $\ker B_i$. Closedness and holomorphy pass to constant terms.

(b) By Parseval in $\theta_i$, the model energy of $\tr_i\alpha$ on a slice is the $\nu_i=0$, $\beta_i=0$ part of $\tau_i(s)$, so it is at most $\tau_i(s)$, which is finite for large $s$ by Lemma~\ref{lem:monotone}. The model metric on a slice is the model metric of $\tilde\Delta_i$. Finitely many charts cover $\tilde\Delta_i$.

(c) Use double Laurent expansions and the commutation of the spectral projections.

(d) $e^{-sB_i}\to P_{\ker B_i}$ strongly, and the modes with $\nu_i\ge1$ are $O(e^{-s})$.
\end{proof}

\subsection{The energy current}

Let $\mathsf T=\sqrt{-1}\langle\alpha\wedge\bar\alpha\rangle$ be the energy form. This is a smooth positive real $(1,1)$-form on $\cM_{g,n}$, given in a unitary frame by $\sum_k\sqrt{-1}\alpha^k\wedge\overline{\alpha^k}$. Fix a smooth Hermitian orbifold metric $h_0$ on $\Mbar_{g,n}$ with K\"ahler form $\omega_0$. Near the boundary, $\omega_0\le C\omega_{g,n}$. Hence the mass $\int\mathsf T\wedge\omega_0^{d-1}\le C\int|\alpha|^2dV$ is finite, and $\mathsf T$ extends by zero to a positive current on $\Mbar_{g,n}$ that does not charge $\partial\Mbar_{g,n}$.

\begin{proposition}[Closedness]\label{prop:closed}
$\mathsf T$ is closed on $\Mbar_{g,n}$. Its class $D$ is nonzero if $\alpha\ne0$.
\end{proposition}

\begin{proof}
Let $\phi$ be a smooth $(2d-3)$-form on $\Mbar_{g,n}$. Let $\chi_R=\prod_j\chi(s_j/R)$ in charts, where $\chi=1$ on $[0,1]$, $\chi=0$ on $[2,\infty)$, patched with a partition of unity. Since $\mathsf T$ is smooth and closed on $\cM_{g,n}$, Stokes gives
\[
\int\mathsf T\wedge d\phi=-\lim_R\int d\chi_R\wedge\mathsf T\wedge\phi ,
\]
and $d\chi_R=\sum_jR^{-1}\chi'(s_j/R)\,ds_j\cdot(\ldots)$. Fix $j$ and split $\mathsf T$ by the number of normal differentials $dt_j,d\bar t_j$.
\begin{itemize}
\item The doubly normal part wedges to zero with $ds_j$.
\item For the tangential part, $\phi$ must supply the other normal direction. Since $\phi$ is smooth, $ds_j\wedge(\phi)_{d\bar t_j}$ has coefficient $O(|t_j|^{-1})|dt_j|^2=O(e^{-s_j})ds_jd\theta_j$, and the slice energies $\tau_j$ are bounded.
\item The mixed part is $\sqrt{-1}\langle t^Bf_j\,dt_j/t_j\wedge\bar\alpha_{\rm tan}\rangle$ plus its conjugate. Wedged with $ds_j$ it leaves $d\theta_j$. By Cauchy--Schwarz on slices, its integral is bounded by
\[
\frac CR\int_R^{2R}\mathcal L_j(s)\,\tau_j(s)^{1/2}ds\le\frac CR\,R^{1/2}\Bigl(\int_R^{2R}\mathcal L_j^2\Bigr)^{1/2}\sup\tau_j^{1/2}\to0
\]
by Lemmas~\ref{lem:laurent}(c) and \ref{lem:monotone}.
\end{itemize}
At corners the same estimate applies to each factor. Hence $d\mathsf T=0$.

For $D\neq0$: $\mathsf T>0$ wherever $\alpha\ne0$, which is an open dense set. Let $\eta$ be a Fubini--Study form from the coarse space. Then $\int\mathsf T\wedge\eta^{d-1}>0$, and this computes $D\cdot[\eta]^{d-1}$.
\end{proof}

\subsection{Restriction to boundary divisors}

\begin{lemma}[Strong convergence on slices]\label{lem:strong}
Let $\{t_1=0\}$ be a branch, and $K'$ a relatively compact region of a chart of the slice coordinates $(t_2,\dots,t_l,w)$, possibly containing points of the other axes. Let $\alpha_{\rm tan}(s_1,\theta_1)$ be the restriction of $\alpha$ to vectors tangent to the slice $\{t_1=e^{-s_1+\sqrt{-1}\theta_1}\}$, viewed as an element of $L^2(K')$ (model metric on the slice, values in $\cV\otimes\Lambda^{1,0}$). Then
\[
\lim_{s_1\to\infty}\ \sup_{\theta_1}\ \bigl\|\alpha_{\rm tan}(s_1,\theta_1)-\tr_1\alpha\bigr\|_{L^2(K')}=0 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:laurent}(a), $\alpha_{\rm tan}=t_1^{B_1}\sum_{\nu\ge0}t_1^\nu G_\nu$ with $G_\nu\in L^2(K')$, and $\tr_1\alpha=P_{\ker B_1}G_0$. Fix $s_0$ with $\tau_1(s_0)<\infty$ (Lemma~\ref{lem:monotone}). Averaging over $\theta_1$ and using orthogonality of the modes for each spectral value,
\[
\sum_\nu\|e^{-s_0(\nu+B_1)}G_\nu\|^2\le C\tau_1(s_0),
\]
so $\sum_\nu e^{-2\nu s_0}\|G_\nu\|^2\le Ce^{2s_0}\tau_1(s_0)$, because $0\le B_1\le I$. For $s_1\ge s_0+1$,
\[
\bigl\|\alpha_{\rm tan}(s_1,\theta_1)-\tr_1\alpha\bigr\|\le\bigl\|(e^{-(s_1-\sqrt{-1}\theta_1)B_1}-P_{\ker B_1})G_0\bigr\|+\sum_{\nu\ge1}e^{-\nu s_1}\|G_\nu\| .
\]
The first term equals $\|e^{-s_1B_1}(1-P_{\ker B_1})G_0\|$, independent of $\theta_1$. It tends to $0$ by dominated convergence in the spectral measure of $B_1$. The second is at most $C'e^{-(s_1-s_0)}$ by Cauchy--Schwarz.
\end{proof}

\begin{lemma}[Tubular coordinates]\label{lem:tubular}
Let $\iota:\tilde\Delta\to\Mbar_{g,n}$ be the normalization of a boundary branch, $\nu\to\tilde\Delta$ its normal orbifold line bundle with a smooth Hermitian metric, and $\Phi:\{|\xi|<\epsilon_0\}\subset\nu\to\Mbar_{g,n}$ a smooth tubular map which is the identity on the zero section and whose differential along the zero section induces the identity on $\nu$. Let $r=|\Phi^{-1}(\cdot)|$, $s=-\log r$, and let $\vartheta$ be the angular form of a unitary connection on $\nu\setminus0$, so that $\int_{\text{fibre circle}}\vartheta=1$ and $d\vartheta=-\pi^*e$. Fix a node chart $(t_1,y)$, $y=(t',w)$, adapted to the branch $\{t_1=0\}$, put $s_1=-\log|t_1|$, and decompose $1$-forms into a normal part (spanned by $dt_1,d\bar t_1$) and a tangential part (spanned by $dy,d\bar y$). On a punctured neighbourhood $\{0<|t_1|<\epsilon_1\}$ of a relatively compact part of the chart:
\begin{enumerate}[label=(\alph*)]
\item $s=s_1+\kappa$, where $\kappa$ is bounded, and $d\kappa=d\kappa^{\rm n}+d\kappa^{\rm t}$ with $|d\kappa^{\rm n}|_{\omega_0}\le C$ and $|d\kappa^{\rm t}|_{\omega_0}\le C$;
\item $\vartheta=\frac1{2\pi}d\arg t_1+\beta$, where $\beta=\beta^{\rm n}+\beta^{\rm t}$ satisfies $|\beta^{\rm n}|_{\omega_0}\le C$ and $|\beta^{\rm t}|_{\omega_0}\le C$;
\item $q=\pi\circ\Phi^{-1}$ satisfies $|q-\mathrm{pr}|\le C|t_1|$, $|\partial_yq-\partial_y\mathrm{pr}|\le C|t_1|$, and $|\partial_{t_1}q|+|\partial_{\bar t_1}q|\le C$, where $\mathrm{pr}(t_1,y)=y$.
\end{enumerate}
Here $C$ is independent of $t_1$. No smoothness of $\kappa$ or $\beta$ across $\{t_1=0\}$ is claimed.
\end{lemma}

\begin{proof}
Write $\xi=\Phi^{-1}(t_1,y)$ in a local unitary frame of $\nu$. The map $\Phi^{-1}$ is smooth, maps $\{t_1=0\}$ to the zero section, and its normal differential along the zero section is complex linear and invertible. So $\xi=a(y)t_1+R$, where $a$ is smooth and nowhere zero and $R$ is smooth and vanishes to second order along $\{t_1=0\}$. By Hadamard's lemma applied twice in the real variables $(t_1,\bar t_1)$,
\[
R=t_1^2r_1+t_1\bar t_1r_2+\bar t_1^2r_3
\]
with $r_k$ smooth. Put $\rho=R/(a t_1)=a^{-1}\bigl(t_1r_1+\bar t_1r_2+(\bar t_1^2/t_1)r_3\bigr)$ on the punctured neighbourhood. Since $|\bar t_1^2/t_1|=|t_1|$, $|\partial_{t_1}(\bar t_1^2/t_1)|=1$ and $|\partial_{\bar t_1}(\bar t_1^2/t_1)|=2$, we get
\[
|\rho|\le C|t_1|,\qquad|\partial_y\rho|+|\partial_{\bar y}\rho|\le C|t_1|,\qquad|\partial_{t_1}\rho|+|\partial_{\bar t_1}\rho|\le C .
\]
The function $\bar t_1^2/t_1$ is not smooth at $t_1=0$, so neither is $\rho$ in general. Shrinking $\epsilon_1$, $|\rho|\le\tfrac12$.

(a) $|\xi|=|a||t_1||1+\rho|$, so $\kappa=-\log|a|-\log|1+\rho|$. This is bounded, and $d\kappa=-d\log|a|-\operatorname{Re}\bigl(d\rho/(1+\rho)\bigr)$ has bounded normal and tangential parts by the estimates on $\rho$.

(b) In the frame, $\vartheta=\frac1{2\pi}d\arg\xi+\eta$ with $\eta$ the (smooth, bounded) connection form, and $\arg\xi=\arg t_1+\arg a+\arg(1+\rho)$. So $\beta=\frac1{2\pi}\bigl(d\arg a+\operatorname{Im}(d\rho/(1+\rho))\bigr)+\eta$, which is bounded.

(c) $q$ is smooth on the full chart, including $\{t_1=0\}$, and $q(0,y)=y$. Taylor's formula in $(t_1,\bar t_1)$ gives the three estimates.
\end{proof}

\begin{proposition}[Restriction]\label{prop:restriction}
Let $\iota:\tilde\Delta\to\Mbar_{g,n}$ be the normalization of a boundary branch $\{t_1=0\}$, and $\mathsf T_1$ the energy current of $\tr_1\alpha$ on $\tilde\Delta$, which is closed by Lemma~\ref{lem:trace}(b) and Proposition~\ref{prop:closed} applied on $\tilde\Delta$. Then $\iota^*D=[\mathsf T_1]$ in $H^2(\tilde\Delta;\R)$.
\end{proposition}

\begin{proof}
By Poincar\'e duality on the compact orbifold $\tilde\Delta$, it suffices to show
\[
\langle D,\iota_*[\phi]\rangle=\int_{\tilde\Delta}\mathsf T_1\wedge\phi
\]
for every closed smooth $(2d-4)$-form $\phi$ on $\tilde\Delta$. Using a partition of unity on $\tilde\Delta$ and linearity, we may assume $\phi$ is supported in the projection of one node chart as in Lemma~\ref{lem:tubular}. The general case follows by summing; closedness of $\phi$ is used only to identify the cohomology class, not in the estimates.

\emph{The Thom form and its orientation.} Let $\tilde\chi\in C^\infty(\R)$ with $\tilde\chi=0$ on $(-\infty,1]$, $\tilde\chi=-1$ on $[2,\infty)$, and put $\chi_R=\tilde\chi(s/R)$. Define
\[
\Theta_R=d(\chi_R\vartheta)=R^{-1}\tilde\chi'(s/R)\,ds\wedge\vartheta-\chi_R\,\pi^*e
\]
on $\nu\setminus0$. Near the zero section $\chi_R=-1$, so $\Theta_R=\pi^*e$ there, and $\Theta_R$ extends to a smooth closed form on $\nu$ supported in $\{r<e^{-R}\}$. On a fibre, with its complex orientation, Stokes' theorem on $\{\delta<|\xi|<\epsilon_0\}$ gives
\[
\int_{\rm fibre}\Theta_R=0-\oint_{|\xi|=\delta}\chi_R\vartheta=1 ,
\]
since $\pi^*e$ vanishes on fibres. So $\Theta_R$ represents the Thom class, and $\Phi_*(\pi^*\phi\wedge\Theta_R)$ represents $\iota_*[\phi]$; the pushforward sums the local sheets of $\Phi$. Since $\mathsf T$ is a closed current of order zero and the test form is closed and smooth,
\[
\langle D,\iota_*[\phi]\rangle=\mathsf T\bigl(\Phi_*(\pi^*\phi\wedge\Theta_R)\bigr)\qquad\text{for every }R.
\]
All forms involved have even degree, so the order of the factors is immaterial. We let $R\to\infty$.

\emph{Notation for the estimates.} In the chart, decompose $\mathsf T=\mathsf T_{\rm tan}+\mathsf T_{\rm mix}+\mathsf T_{\rm nn}$ according to the number ($0$, $1$, $2$) of factors $dt_1,d\bar t_1$, using~\eqref{eq:exp}. Thus $\mathsf T_{\rm tan}=\sqrt{-1}\langle\alpha_{\rm tan}\wedge\bar\alpha_{\rm tan}\rangle$, and $\mathsf T_{\rm mix}$ is $\sqrt{-1}\langle t^Bf_1\tfrac{dt_1}{t_1}\wedge\bar\alpha_{\rm tan}\rangle$ plus its conjugate. All slice integrals are over $\{t_1=e^{-s_1+\sqrt{-1}\theta_1}\}\cap(\text{chart})$, a region that may contain points of the other axes, with the model metric. For a form $\psi$ with $|\psi|_{\omega_0}\le C$ we have $|\psi|_{\rm model}\le C'$, since $\omega_0\le C\omega_{\rm model}$. Every smooth normal differential satisfies $dt_1=t_1(-ds_1+\sqrt{-1}d\theta_1)$, so it equals $O(e^{-s_1})$ times a combination of $ds_1,d\theta_1$. The shell factor $R^{-1}\tilde\chi'(s/R)$ is bounded by $C/R$ and, by Lemma~\ref{lem:tubular}(a), supported in $s_1\in J_R=[R-C,2R+C]$. We use the slice quantities $\mathcal L_1$ (Lemma~\ref{lem:laurent}(c)) and $\tau_1$ (Lemma~\ref{lem:monotone}), and $m(s_1)$, the $\mathsf T$-mass (for $\omega_0$) of $\{s_1\le\cdot\}\cap\text{chart}$ restricted to a unit $s_1$-interval. Then $\int_{J_R}m\,ds_1\to0$, since $\mathsf T$ has finite mass and does not charge the boundary.

\emph{Euler term.} $|\mathsf T(\chi_R\,\pi^*(\phi\wedge e))|\le C\,\operatorname{mass}(\mathsf T|_{\{r<e^{-R}\}})\to0$, because $\pi^*(\phi\wedge e)$ is smooth and bounded.

\emph{Expansion of the shell term.} By Lemma~\ref{lem:tubular},
\[
ds\wedge\vartheta=\tfrac1{2\pi}ds_1\wedge d\theta_1+ds_1\wedge\beta+\tfrac1{2\pi}d\kappa\wedge d\theta_1+d\kappa\wedge\beta .
\]
By Lemma~\ref{lem:tubular}(c), $\Psi=\pi^*\phi=q^*\phi$ decomposes as $\Psi=\Psi^{\rm t}+\Psi^{\rm n}$, where $\Psi^{\rm t}$ contains no normal differential and $\Psi^{\rm n}$ contains at least one. Both have bounded $\omega_0$-norm. Moreover $\Psi^{\rm t}=\phi\circ\mathrm{pr}+O(|t_1|)$ on tangential vectors, because $|q-\mathrm{pr}|+|\partial_yq-\partial_y\mathrm{pr}|\le C|t_1|$ and $\phi$ is Lipschitz.

\emph{Error terms.} We bound each pairing of $\mathsf T$ with $R^{-1}\tilde\chi'(s/R)\,\xi\wedge\Psi$, where $\xi$ is one of the last three terms of the expansion.
\begin{itemize}
\item $\xi=ds_1\wedge\beta$. Write $\beta=\beta^{\rm n}+\beta^{\rm t}$. Since $ds_1\wedge\beta^{\rm n}=O(e^{-s_1})\,ds_1\wedge d\theta_1$, its pairing with $\mathsf T_{\rm tan}$ is $O(e^{-s_1})\tau_1$ per unit $s_1$, and its pairings with $\mathsf T_{\rm mix},\mathsf T_{\rm nn}$ vanish, since they contain $ds_1\wedge d\theta_1\wedge dt_1$ or $ds_1\wedge d\theta_1\wedge d\bar t_1$. In $ds_1\wedge\beta^{\rm t}\wedge\Psi$, the part with $\Psi^{\rm n}$ again carries $O(e^{-s_1})ds_1\wedge d\theta_1$ and pairs only with $\mathsf T_{\rm tan}$. The part $ds_1\wedge\beta^{\rm t}\wedge\Psi^{\rm t}$ pairs only with the $d\theta_1$-component of $\mathsf T_{\rm mix}$. By Cauchy--Schwarz on slices this is at most $C\,\mathcal L_1(s_1)\,\tau_1(s_1)^{1/2}$ per unit $s_1$.
\item $\xi=d\kappa\wedge d\theta_1$. The same argument applies with $d\kappa=d\kappa^{\rm n}+d\kappa^{\rm t}$ in place of $\beta$, and $ds_1$ in place of $d\theta_1$. It gives at most $C(e^{-s_1}\tau_1+\mathcal L_1\tau_1^{1/2})$ per unit $s_1$.
\item $\xi=d\kappa\wedge\beta$. All factors are bounded, so the pairing is at most $C\,m(s_1)$ per unit $s_1$.
\end{itemize}
Since $\tau_1$ is bounded on $J_R$ for large $R$ (Lemma~\ref{lem:monotone}), the error terms together are at most
\[
\frac CR\int_{J_R}\bigl(\mathcal L_1\tau_1^{1/2}+e^{-s_1}\tau_1+m\bigr)ds_1\le\frac C{R^{1/2}}\Bigl(\int_{R-C}^\infty\mathcal L_1^2\Bigr)^{1/2}+\frac CR+C\int_{J_R}m\longrightarrow0 .
\]

\emph{Main term.} It remains to treat $\frac1{2\pi}R^{-1}\tilde\chi'(s/R)\,ds_1\wedge d\theta_1\wedge\Psi$. Only $\Psi^{\rm t}$ and $\mathsf T_{\rm tan}$ contribute, since $ds_1\wedge d\theta_1$ annihilates all normal differentials. Replacing $\Psi^{\rm t}$ by $\phi\circ\mathrm{pr}$ costs at most $CR^{-1}\int_{J_R}e^{-s_1}\tau_1\to0$. Replacing $\tilde\chi'(s/R)$ by $\tilde\chi'(s_1/R)$ costs at most $CR^{-2}\int_{J_R}\tau_1=O(R^{-1})$, since $|s-s_1|=|\kappa|\le C$ and $\tilde\chi''$ is bounded. What remains is, by Fubini,
\[
\epsilon\int_{\R}R^{-1}\tilde\chi'(s_1/R)\Bigl(\frac1{2\pi}\int_0^{2\pi}I(s_1,\theta_1)\,d\theta_1\Bigr)ds_1,\qquad I(s_1,\theta_1)=\int_{\rm slice}\mathsf T_{\rm tan}\wedge\phi\circ\mathrm{pr}.
\]
Here $\epsilon=-1$ compares the orientation of $ds_1\wedge d\theta_1=-|t_1|^{-1}d|t_1|\wedge d\theta_1$ with the complex orientation of the normal direction, and the slice carries its complex orientation. Since $|\phi\circ\mathrm{pr}|\le C\omega_{\rm model}^{d-2}$ on slices, $I(s_1,\theta_1)$ is a bounded Hermitian form in $\alpha_{\rm tan}(s_1,\theta_1)\in L^2(\text{slice})$. By Lemma~\ref{lem:strong},
\[
\delta(s_1):=\sup_{\theta_1}\Bigl|I(s_1,\theta_1)-\int_{\tilde\Delta}\mathsf T_1\wedge\phi\Bigr|\longrightarrow0\qquad(s_1\to\infty).
\]
Since $\int_\R R^{-1}\tilde\chi'(s_1/R)\,ds_1=-1$ and $\int_\R R^{-1}|\tilde\chi'(s_1/R)|\,ds_1\le C$, the main term differs from $(-1)\cdot\epsilon\cdot\int_{\tilde\Delta}\mathsf T_1\wedge\phi=\int_{\tilde\Delta}\mathsf T_1\wedge\phi$ by at most $C\sup_{s_1\ge R}\delta(s_1)\to0$. Since $\langle D,\iota_*[\phi]\rangle$ does not depend on $R$, it equals $\int_{\tilde\Delta}\mathsf T_1\wedge\phi$.
\end{proof}

\subsection{Fibre families}

\begin{corollary}[Fibre families]\label{cor:slices}
Let $\Sigma$ be a boundary stratum, or $\Sigma=\cM_{g,n}$. Let $\tilde\Sigma$ be the normalization of its closure, $\beta_\Sigma=\tr_\Sigma\alpha$ the iterated trace at the nodes of $\Sigma$ (with $\beta_\Sigma=\alpha$ if $\Sigma=\cM_{g,n}$), and $\mathsf T_\Sigma$ its energy current. Let $\mathfrak p:\tilde\Sigma\to S$ be a proper surjective morphism of relative dimension one onto a connected smooth orbifold $S$, which is a submersion on the open part $\tilde\Sigma^\circ$, and let $[B]$ be the class of a fibre. For $s\in S$ put
\[
E(s)=\int_{\mathfrak p^{-1}(s)\cap\tilde\Sigma^\circ}\sqrt{-1}\,\langle\beta_\Sigma|_{\mathfrak p^{-1}(s)}\wedge\overline{\beta_\Sigma|_{\mathfrak p^{-1}(s)}}\rangle\in[0,\infty].
\]
Then $E$ is measurable, and for every smooth probability density $\varrho$ on $S$,
\[
D\cdot[B]=\int_S\varrho(s)\,E(s).
\]
In particular $E(s)=D\cdot[B]$ for almost every $s$. Consequently:
\begin{enumerate}[label=(\alph*)]
\item if $D\cdot[B]=0$, then $\beta_\Sigma$ vanishes on all vertical tangent vectors of $\mathfrak p$ over $\tilde\Sigma^\circ$;
\item if $D\cdot[B]>0$, then $\beta_\Sigma|_{\mathfrak p^{-1}(s)}\ne0$ for almost every $s\in S$.
\end{enumerate}
\end{corollary}

\begin{proof}
Iterating Proposition~\ref{prop:restriction}, together with Lemma~\ref{lem:trace}(b),(c), gives $D|_{\tilde\Sigma}=[\mathsf T_\Sigma]$. The fibre class is Poincar\'e dual to $\mathfrak p^*\varrho$. So $D\cdot[B]=\mathsf T_\Sigma(\mathfrak p^*\varrho)=\int_{\tilde\Sigma^\circ}\mathsf T_\Sigma\wedge\mathfrak p^*\varrho$, since $\mathsf T_\Sigma$ does not charge $\tilde\Sigma\setminus\tilde\Sigma^\circ$. On $\tilde\Sigma^\circ$ the form $\mathsf T_\Sigma\wedge\mathfrak p^*\varrho$ is a nonnegative smooth top form, and $\mathfrak p$ is a submersion. Tonelli's theorem gives measurability of $E$ and $\int_{\tilde\Sigma^\circ}\mathsf T_\Sigma\wedge\mathfrak p^*\varrho=\int_S\varrho\,E$.

As $\varrho$ ranges over smooth probability densities, $\int\varrho E$ takes the constant value $D\cdot[B]<\infty$. Hence $E\in L^1_{\rm loc}$ and $E=D\cdot[B]$ almost everywhere.

(a) If $D\cdot[B]=0$, then $E=0$ a.e. So the vertical part of $\beta_\Sigma$, which is continuous on $\tilde\Sigma^\circ$, vanishes on a dense set, hence everywhere.

(b) If $D\cdot[B]>0$, then $E(s)>0$, i.e.\ $\beta_\Sigma|_{\mathfrak p^{-1}(s)}\ne0$, for a.e.\ $s$.
\end{proof}

All test families in Proposition~\ref{prop:tests} and Proposition~\ref{prop:notlambda} are fibres of such maps:
\begin{itemize}
\item for configuration families and the families (ii), (iii), (v), the projection of $\tilde\Sigma=\Mbar_{0,4}\times\prod(\text{other factors})$ onto the other factors;
\item for $F_i$, the forgetful map $\Mbar_{g,n}\to\Mbar_{g,n-1}$;
\item for $Z_1$, the map $\Mbar_{1,2}\times\Mbar_{g-2,2}\to\Mbar_{1,1}\times\Mbar_{g-2,2}$;
\item for $Z_2$, the projection $\Mbar_{1,1}\times\Mbar_{g-1,1}\to\Mbar_{g-1,1}$.
\end{itemize}
In each case we first pull back the identity $D|_{\tilde\Sigma}=[\mathsf T_\Sigma]$, obtained from Proposition~\ref{prop:restriction}, along the finite clutching map onto $\tilde\Sigma$ from the product of moduli spaces with labelled marked points and labelled branches. Then we take fibres of the maps above on this labelled product, to which the proof of Corollary~\ref{cor:slices} applies verbatim.
The degrees $D\cdot[B]$ are those of Proposition~\ref{prop:tests}, and they do not depend on the fibre. In the arguments below, the fixed data (the exterior curve $Y$, etc.) are chosen outside a set of measure zero for which (b) fails, and outside the proper closed subsets where they acquire automorphisms.

%======================================================================
\section{The continuous-spectrum obstruction}\label{sec:Tspec}
%======================================================================

In this section $\alpha\ne0$ and $D$ is its energy class. We show that positive degree of $D$ on a configuration family is impossible when $h\ge2$ (Proposition~\ref{prop:contkeel}), and that $D$ is not a multiple of $\lambda$ in the closed case (Proposition~\ref{prop:Tell}). The first statement is the analytic counterpart of Proposition~\ref{prop:keelobs}: the fractional exponent of Section~\ref{sec:finite} is replaced by a spectral window of the local monodromy, and the section of a power of $L_p\otimes L_q$ by a homogeneous section on the punctured normal bundle.

\subsection{A spectral window at a cusp}

\begin{proposition}\label{prop:window}
Let $Z$ be a configuration family of type (C) or (M$_i$) with $D\cdot[Z]>0$, and let $\Sigma$ be the stratum of the old nodes. For almost every choice of the exterior data there are a cusp of $Z$, with new node $c$ and cusp curve $X_0$, and $\epsilon>0$, such that the following holds. Let $f^\Sigma_c$ be the coefficient of $dt_c/t_c$ in the expansion~\eqref{eq:exp} of $\tr_\Sigma\alpha$ on $\tilde\Sigma$. Then its $t_c$-constant term at $X_0$ has nonzero projection onto $\cV_\epsilon=\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)\cV$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:slices}(b), for almost every choice of exterior the form $\beta=\tr_\Sigma\alpha|_{Z^\circ}$ is nonzero. Here $Z^\circ=\mathbb P^1\setminus\{\text{3 points}\}$, and $\beta$ is a holomorphic $1$-form with values in a unitary local system. Near a cusp, Lemma~\ref{lem:laurent} applied to $\tr_\Sigma\alpha$ on $\tilde\Sigma$ gives $\beta=t_c^{B_c}\varphi\,dt_c/t_c$. Here $\varphi(t_c)=f^\Sigma_c(t_c,w(t_c))+t_c\sum_ah^\Sigma_a(t_c,w(t_c))\,w_a'(t_c)$ is holomorphic, where $h^\Sigma_a$ are the $dw_a$-coefficients in~\eqref{eq:exp}, and $\varphi(0)=f^\Sigma_{c,0}(w(0))\perp\ker B_c$: this holds for a.e.\ $w$ by Lemma~\ref{lem:laurent}(b), hence for all $w$, since $f^\Sigma_{c,0}$ is continuous in $w$.

Suppose the conclusion fails at all three cusps. Since $\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)\to\mathbf 1_{(0,1)}(B_c)$ strongly as $\epsilon\to0$, $0\le B_c\le I$ with $E_{B_c}(\{1\})=0$ (so $\mathbf 1_{(0,1)}(B_c)=I-P_{\ker B_c}$), and $\varphi(0)\perp\ker B_c$, we get $\varphi(0)=0$ at each cusp. So near each cusp $\beta=t_c^{B_c}\tilde\varphi\,dt_c$ with $\tilde\varphi$ holomorphic, and $\|t_c^{B_c}\|\le1$.

Let $h$ be the Fubini--Study metric on $K_{\mathbb P^1}$ and $\Phi=\log\|\beta\|_h^2$, which is well defined since the monodromy is unitary. Locally, in a flat frame and a holomorphic frame $e$ of $K_{\mathbb P^1}$, $\beta=\psi e$ with $\psi$ a holomorphic Hilbert-valued function. Then $\log\|\psi\|^2=\sup_{\|\ell\|=1}\log|\ell(\psi)|^2$ is subharmonic. Hence
\[
\sqrt{-1}\partial\bar\partial\Phi\ge-\sqrt{-1}\Theta_h(K_{\mathbb P^1})=2\omega_{\rm FS}
\]
as currents on $Z^\circ$. Near a cusp, write $2\omega_{\rm FS}=\sqrt{-1}\partial\bar\partial\rho$ on a disk with $\rho$ smooth. Then $\Phi-\rho$ is subharmonic on the punctured disk and bounded above, so it extends to a subharmonic function across the cusp. Adding back $\rho$, the inequality $\sqrt{-1}\partial\bar\partial\Phi\ge2\omega_{\rm FS}$ persists as currents on $\mathbb P^1$. Integrating over $\mathbb P^1$ gives $0=\int\sqrt{-1}\partial\bar\partial\Phi\ge2\int\omega_{\rm FS}>0$, a contradiction. ($\Phi\not\equiv-\infty$ since $\beta\ne0$.)
\end{proof}

\subsection{The local system on the punctured normal bundle}

We first describe the local system near a boundary branch. Let $\mathcal B=\Mbar_{g-1,n\sqcup\{p,q\}}$ be the normalization of the branch of $\Delta_{\rm irr}$ at the node $c$, ordered by $p,q$, with open part $\mathcal B^\circ$. The conormal line of the branch is $\mathcal N^\vee=L_p\otimes L_q$, and the normal line is $\mathcal N=(L_p\otimes L_q)^\vee$. Let $\mathcal N^\times$ be the complement of the zero section.

We use the convention that sections of a local system with monodromy $U$ are functions $\tilde s$ on the universal cover with $\tilde s(\gamma x)=U_\gamma\tilde s(x)$. Then in~\eqref{eq:exp}, $t^B$ is evaluated with $\log t_j$ on the universal cover, and $U_{T_j}=e^{2\pi\sqrt{-1}B_j}$. For a unitary $U$ we write $\frac{1}{2\pi}\arg U$ for the self-adjoint operator obtained from $U$ by the Borel function $e^{\sqrt{-1}\theta}\mapsto\theta/2\pi$, $\theta\in[0,2\pi)$. Thus $B_j=\frac1{2\pi}\arg U_{T_j}$; its spectral measure is carried by $[0,1)$, i.e.\ $0\le B_j\le I$ and $E_{B_j}(\{1\})=0$ (this is the precise meaning of the spectral condition in~\eqref{eq:exp}), and $B_j$ commutes with every operator that commutes with $U_{T_j}$.

We distinguish three operations. Here $T_j$ is the deck transformation obtained by continuing a lift once along a positive loop around $\{t_j=0\}$, so that $\log t_j(T_j\tilde x)=\log t_j(\tilde x)+2\pi\sqrt{-1}$. (i) The \emph{group action} on equivariant functions is $\tilde s(T_j\tilde x)=U_{T_j}\tilde s(\tilde x)$. (ii) \emph{Analytic continuation} of $t^B$ along the loop multiplies it by $e^{2\pi\sqrt{-1}B_j}=U_{T_j}$, consistently with (i). (iii) \emph{Parallel transport}: a vector $v$ in the frame at $\tilde x$ is transported along a path by keeping $v$ constant in the frame along the lifted path. Since the local system is $(\widetilde{X}\times\cV_0)/\pi_1$ with $\gamma(\tilde x,v)=(\gamma\tilde x,U_\gamma v)$, the transport around the positive loop is
\[
P_{2\pi\sqrt{-1}}:\ [(\tilde x,v)]\longmapsto[(T_j\tilde x,v)]=[(\tilde x,U_{T_j}^{-1}v)],\qquad\text{i.e.}\quad P_{2\pi\sqrt{-1}}=U_{T_j}^{-1}=e^{-2\pi\sqrt{-1}B_j}.
\]
More generally, let a path from $x$ to $x'$ be lifted from $\tilde x$ to $\tilde x'$. Transport sends the vector with frame coordinates $v$ at $\tilde x$ to the vector with frame coordinates $v$ at $\tilde x'$. For a section $s$ with equivariant function $\tilde s$, the value $s(x')$ has frame coordinates $\tilde s(\tilde x')$ at $\tilde x'$, whereas the transport of $s(x)$ has frame coordinates $\tilde s(\tilde x)$ at $\tilde x'$; the two agree if $s$ is flat along the path. Equivalently, $s(x')$ is the parallel transport of the vector at $x$ with frame coordinates $\tilde s(\tilde x')$ at $\tilde x$. For the positive meridian around $\{t_j=0\}$, $\tilde x'=T_j\tilde x$, and $\tilde s(T_j\tilde x)=U_{T_j}\tilde s(\tilde x)$ expresses single-valuedness of $s$, while the transport is $P_{2\pi\sqrt{-1}}=U_{T_j}^{-1}$. This is how values and transports are compared in Step~1 of Proposition~\ref{prop:contkeel}.

Let $X\in\mathcal B^\circ$, i.e.\ $X$ has the single node $c$. An \emph{adapted coordinate system} on the chart $\Def(X)$ is a holomorphic coordinate system $(t_c,w)$ in which the branch is $\{t_c=0\}$; then $w$ restricts to coordinates on the branch, and $\Def(X)^\circ=\{t_c\ne0\}$. For $\nu\in\mathcal N^\times_y$, $y$ in the branch, with $|\langle dt_c|_y,\nu\rangle|<\varepsilon$, put
\[
\psi_{t_c}(\nu)=\text{the point with coordinates }\bigl(t_c=\langle dt_c|_y,\nu\rangle,\ w=w(y)\bigr)\in\Def(X)^\circ .
\]

\begin{lemma}[Local system on the punctured normal bundle]\label{lem:normalLS}
There are a local system $\cV_{\mathcal N}$ on $\mathcal N^\times|_{\mathcal B^\circ}$ and a flat self-adjoint endomorphism $B_c$ of $\cV_{\mathcal N}$ with $0\le B_c\le I$ and $E_{B_c}(\{1\})=0$, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item For every adapted coordinate system $(t_c,w)$ there is a canonical isomorphism of local systems $\iota_{t_c}:\psi_{t_c}^*\cV\to\cV_{\mathcal N}$ on the domain of $\psi_{t_c}$.
\item Let $(t_c',w')$ be a second adapted coordinate system on $\Def(X)$. For $|\nu|$ small, the segment, in the coordinates $(t_c,w)$, from $\psi_{t_c}(\nu)$ to $\psi_{t_c'}(\nu)$ lies in $\Def(X)^\circ$, and $\iota_{t_c'}^{-1}\circ\iota_{t_c}:\cV_{\psi_{t_c}(\nu)}\to\cV_{\psi_{t_c'}(\nu)}$ is the transport of $\cV$ along this segment.
\item The parallel transport of $\cV_{\mathcal N}$ around the positive generator of $\pi_1(\mathcal N^\times_y)$, based at $\nu$, is $P_{2\pi\sqrt{-1}}=e^{-2\pi\sqrt{-1}B_c}$, and $\iota_{t_c}$ carries $B_c$ to the operator $B_c$ of~\eqref{eq:exp} at $\psi_{t_c}(\nu)$.
\item Every transport of $\cV_{\mathcal N}$ commutes with $B_c$ and with its spectral projections. In particular $\cV_{\mathcal N,\epsilon}=\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)\cV_{\mathcal N}$ is a flat subbundle.
\end{enumerate}
The same holds, with the same proof, when $\cM_{g,n}$, $\cV$ and $\mathcal B^\circ$ are replaced by the open part of the normalization of a stratum $\Sigma'$ of $\Mbar_{g,n}$ whose nodes do not include $c$, the local system $\bigcap_{j}\cV^{U_{T_j}}$ ($j$ running over the nodes of $\Sigma'$) on which the iterated traces take values (Lemma~\ref{lem:trace}(a)), and the open part of the corresponding stratum of $\mathcal B$. We use the same notation in that case.
\end{lemma}

\begin{proof}
\emph{The blow-up.} Let $\Delta^\circ_{\rm irr}$ be the open part of $\Delta_{\rm irr}$ (curves with exactly one node, which is nonseparating), and $\Mbar'=\cM_{g,n}\cup\Delta^\circ_{\rm irr}$. Then $\Delta^\circ_{\rm irr}$ is a smooth divisor in the orbifold $\Mbar'$, and $\mathcal B^\circ\to\Delta^\circ_{\rm irr}$ is the \'etale map forgetting the order of $p,q$; the normal bundle of $\Delta^\circ_{\rm irr}$ pulls back to $\mathcal N$. Let $\widehat M\to\Mbar'$ be the real oriented blow-up along $\Delta^\circ_{\rm irr}$. In an adapted chart it is
\[
\widehat{\Def}(X)=\{(r,\theta,w):r\ge0,\ \theta\in\R/2\pi\Z,\ (re^{\sqrt{-1}\theta},w)\in\Def(X)\}\longrightarrow\Def(X),\qquad (r,\theta,w)\mapsto(re^{\sqrt{-1}\theta},w).
\]
If $(t_c',w')$ is another adapted system, then $t_c'=At_c$ with $A$ holomorphic and nowhere zero, and $w'=h(t_c,w)$. The coordinate change lifts to $(r,\theta,w)\mapsto(r|A|,\theta+\arg A,h(re^{\sqrt{-1}\theta},w))$, with $A$ evaluated at $(re^{\sqrt{-1}\theta},w)$ and a local continuous branch of $\arg A$. This map is smooth up to $r=0$, and its inverse is of the same form. Automorphisms of $X$ act by such maps. Hence $\widehat M$ is a smooth orbifold with boundary, with interior $\cM_{g,n}$. Its boundary point $(0,\theta,w)$ corresponds to the ray $\R_{>0}\nu$ with $\arg\langle dt_c,\nu\rangle=\theta$; this is independent of the adapted system, because $dt_c'=A\,dt_c$ along the branch and $\theta'=\theta+\arg A$ at $r=0$. Thus $\partial\widehat M$ is the circle bundle of the normal bundle of $\Delta^\circ_{\rm irr}$, and pulls back to $S(\mathcal N)=\mathcal N^\times/\R_{>0}$ over $\mathcal B^\circ$.

\emph{The extension.} Let $j:\cM_{g,n}\to\widehat M$ be the inclusion and $\widehat\cV=j_*\cV$. A boundary point has a basis of neighbourhoods $\{r<\delta,\ |\theta-\theta_0|<\delta,\ |w-w_0|<\delta\}$ in a blown-up chart, whose intersections with the interior are contractible. Hence $\widehat\cV$ is a local system on $\widehat M$ extending $\cV$; it is unique up to unique isomorphism, and this is compatible with the orbifold structure since the construction is local and functorial. Let $\sigma:\mathcal N^\times\to S(\mathcal N)\to\partial\widehat M$ be the composite, and define $\cV_{\mathcal N}=\sigma^*\widehat\cV$.

(a) Define $H(\nu,s)=\psi_{t_c}(s\nu)$ for $0<s\le1$ and $H(\nu,0)=\sigma(\nu)$. In the blown-up chart, $H(\nu,s)=(s|\langle dt_c,\nu\rangle|,\arg\langle dt_c,\nu\rangle,w(y))$, which is continuous on $\{(\nu,s)\}\times[0,1]$. So $H$ is a homotopy in $\widehat M$ from $\sigma$ to $j\circ\psi_{t_c}$, and transport of $\widehat\cV$ along $s\mapsto H(\nu,s)$, from $s=1$ to $s=0$, defines an isomorphism of local systems $\iota_{t_c}:\psi_{t_c}^*\cV\to\cV_{\mathcal N}$. It depends only on $H$, i.e.\ on $t_c$ and $w$.

(b) In the coordinates $(t_c,w)$, the point $\psi_{t_c'}(\nu)$ has $t_c=A(y)\langle dt_c,\nu\rangle/A(\psi_{t_c'}(\nu))=\langle dt_c,\nu\rangle(1+O(|\nu|))$ and $w=w(y)+O(|\nu|)$, uniformly for $y$ in compact sets. For $0<s\le1$ and $\lambda\in[0,1]$ let $G(\nu,s,\lambda)$ be the point with coordinates $(1-\lambda)\psi_{t_c}(s\nu)+\lambda\psi_{t_c'}(s\nu)$; put $G(\nu,0,\lambda)=\sigma(\nu)$. Its $t_c$-coordinate is $s\langle dt_c,\nu\rangle(1+O(s|\nu|))\ne0$, so $G$ takes values in $\Def(X)^\circ$ for $s>0$, and in the blown-up chart $G\to(0,\arg\langle dt_c,\nu\rangle,w(y))=\sigma(\nu)$ as $s\to0$, uniformly in $\lambda$. Thus $G$ is a continuous map of the square $[0,1]_s\times[0,1]_\lambda$ into $\widehat M$ which is constant on the edge $s=0$, and transport of $\widehat\cV$ around its boundary is trivial. The edges $\lambda=0$ and $\lambda=1$ give $\iota_{t_c}$ and $\iota_{t_c'}$, and the edge $s=1$ is the segment. This gives (b).

(c) The loop $\theta\mapsto e^{\sqrt{-1}\theta}\nu$ is carried by $\psi_{t_c}$ to $\theta\mapsto(e^{\sqrt{-1}\theta}\langle dt_c,\nu\rangle,w(y))$, a positive loop around $\{t_c=0\}$. Its lift from $\tilde x$ ends at $T_c\tilde x$, so by the convention above the parallel transport of $\cV$ around it, in the frame at $\tilde x$, is $U_{T_c}^{-1}=e^{-2\pi\sqrt{-1}B_c}$. Since $\iota_{t_c}$ is an isomorphism of local systems, it intertwines the two parallel transports. Let $P_\nu$ be the parallel transport of $\cV_{\mathcal N}$ around the positive fibre loop based at $\nu$, and define $B_c=\frac1{2\pi}\arg(P_\nu^{-1})$ on $(\cV_{\mathcal N})_\nu$. Then $0\le B_c\le I$, $E_{B_c}(\{1\})=0$, $P_\nu=e^{-2\pi\sqrt{-1}B_c}$, and $\iota_{t_c}$ carries $B_c$ to the operator $B_c$ of~\eqref{eq:exp}, because $\frac1{2\pi}\arg(e^{2\pi\sqrt{-1}B_c})=B_c$ when the spectral measure of $B_c$ is carried by $[0,1)$.

(d) Let $\gamma$ be a path in $\mathcal N^\times$ from $\nu$ to $\nu'$, with transport $P_\gamma$. The map $(s,\theta)\mapsto e^{\sqrt{-1}\theta}\gamma(s)$ shows that the fibre loop at $\nu'$ is homotopic, as a based loop, to $\gamma^{-1}\cdot(\text{fibre loop at }\nu)\cdot\gamma$. Hence the fibre-loop transports satisfy $P_{\nu'}=P_\gamma P_\nu P_\gamma^{-1}$, and so do their inverses. Conjugation commutes with the Borel functional calculus, so $P_\gamma B_cP_\gamma^{-1}=B_c$ and $P_\gamma$ commutes with every spectral projection of $B_c$. In particular $B_c$ is a flat endomorphism, which completes the proof.

For a stratum $\Sigma'$ the argument is identical. We work on the normalization with labelled nodes and choose there the branch of the boundary corresponding to the new node $c$; the node coordinate $t_c$, and all $t_c$-constant terms below, refer to this branch. Then $\Sigma'^\circ\cup(\Sigma'\cap\Delta_{\rm irr})^\circ$ is an orbifold containing the branch at $c$ as a smooth divisor, and the coordinates of $\Def(X)$ other than the node coordinates of $\Sigma'$ give adapted systems.
\end{proof}

\subsection{The continuous-spectrum Keel argument}

\begin{proposition}\label{prop:contkeel}
For type (C) when $n=0$, and for type (M$_i$) when $n\ge1$, the configuration family has $D\cdot[Z]=0$.
\end{proposition}

\begin{proof}
Suppose not. Fix exterior data, a cusp, $X_0$, $\epsilon$ and $\cV_\epsilon$ as in Proposition~\ref{prop:window}, with the notation of Definition~\ref{def:config} and Proposition~\ref{prop:clutch}.

\emph{Step 1: the homogeneous section.} Let $(t_c,w)$ be an adapted coordinate system on $\Def(X)$, $X\in\mathcal B^\circ$. Expand $\alpha$ as in~\eqref{eq:exp}, in a flat frame on the universal cover of $\Def(X)^\circ$, and let $f_{c,0}(w)=f_c(0,w)$. By our convention, and since $P_{\cV_\epsilon}=\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)$ commutes with $B_c$,
\[
L_{t_c}=t_c^{B_c}\,P_{\cV_\epsilon}f_{c,0}(w)
\]
is a holomorphic section of $\cV$ over $\Def(X)^\circ$. For $\nu$ in the domain of $\psi_{t_c}$ define
\[
\tilde u(\nu)=\iota_{t_c}\bigl(L_{t_c}(\psi_{t_c}(\nu))\bigr)\in(\cV_{\mathcal N,\epsilon})_\nu .
\]

We claim that $\tilde u$ does not depend on the adapted system. Let $(t_c',w')$ be another, with $t_c'=At_c$ and $w'=h(t_c,w)$, and use the same flat frame. Fix a continuous branch of $\log A$ on $\Def(X)$, so that $\log t_c'=\log A+\log t_c$ on the universal cover. Then $dt_c'/t_c'=dt_c/t_c+d\log A$ and $t_c'^{B_c}=A^{B_c}t_c^{B_c}$. Writing $\alpha$ in the new coordinates and collecting the coefficient of $dt_c/t_c$, the terms $f'_c\,d\log A$ and $h'_a\,dw'_a$ contribute only multiples of $t_c$, so
\[
f_c=A^{B_c}\bigl(f'_c+t_c\,g\bigr),\qquad g\text{ holomorphic}.
\]
At $t_c=0$ this gives $f'_{c,0}(y)=A(y)^{-B_c}f_{c,0}(y)$ for $y$ in the branch. Now $\psi_{t_c'}(\nu)$ has $t_c'=A(y)\langle dt_c,\nu\rangle=A(y)\,t_c(\psi_{t_c}(\nu))$. Continue the lift of $\psi_{t_c}(\nu)$ along the segment of Lemma~\ref{lem:normalLS}(b). Along the segment $t_c$ stays in a small sector around $t_c(\psi_{t_c}(\nu))$, and $\log A$ changes by $o(1)$ as $|\nu|\to0$. So the continued value of $\log t_c'$ at $\psi_{t_c'}(\nu)$ differs from $\log A(y)+\log t_c(\psi_{t_c}(\nu))$ by an element of $2\pi\sqrt{-1}\Z$ of modulus $o(1)$, hence is equal to it. Since all operators involved are functions of $B_c$,
\[
L_{t_c'}(\psi_{t_c'}(\nu))=A(y)^{B_c}\,t_c(\psi_{t_c}(\nu))^{B_c}\,A(y)^{-B_c}P_{\cV_\epsilon}f_{c,0}(y)=L_{t_c}(\psi_{t_c}(\nu))
\]
as vectors in the flat frame. Transport along the segment is the identity in the flat frame. By Lemma~\ref{lem:normalLS}(b), $\iota_{t_c'}(L_{t_c'}(\psi_{t_c'}(\nu)))=\iota_{t_c}(L_{t_c}(\psi_{t_c}(\nu)))$. This proves the claim.

Thus $\tilde u$ is a well-defined section of $\cV_{\mathcal N,\epsilon}$ over $\{\nu\in\mathcal N^\times|_{\mathcal B^\circ}:|\nu|<\varepsilon(y)\}$, for a positive continuous function $\varepsilon$. It is holomorphic, since $\psi_{t_c}$ is holomorphic in $\nu$ and $\iota_{t_c}$ carries flat frames to flat frames. Since $\psi_{t_c}(e^{\sigma}\nu)=(e^{\sigma}t_c,w)$, continuing the lift along $\sigma'\mapsto\psi_{t_c}(e^{\sigma'\sigma}\nu)$ adds $\sigma$ to $\log t_c$, so the frame coordinates of $L_{t_c}$ at the end lift are $e^{\sigma B_c}$ times those at the initial lift, as long as the path stays in the domain. By the convention above, this says that $L_{t_c}(\psi_{t_c}(e^\sigma\nu))$ is the parallel transport of $e^{\sigma B_c}L_{t_c}(\psi_{t_c}(\nu))$ along the path. By Lemma~\ref{lem:normalLS}(c), $\iota_{t_c}$ carries $B_c$ to $B_c$. Hence
\[
\tilde u(e^\sigma\nu)=P\bigl(e^{\sigma B_c}\tilde u(\nu)\bigr),\qquad P=\text{transport along }\sigma'\mapsto e^{\sigma'\sigma}\nu,\ \sigma'\in[0,1].
\]
We extend $\tilde u$ to all of $\mathcal N^\times|_{\mathcal B^\circ}$ by this formula. The extension is well defined. Write $P_\sigma$ for the transport in the formula. The path for $\sigma+2\pi\sqrt{-1}$ is homotopic in the fibre, rel endpoints, to the positive fibre loop at $\nu$ followed by the path for $\sigma$, since both change $\log$ by $\sigma+2\pi\sqrt{-1}$. By Lemma~\ref{lem:normalLS}(c), and since $P_\sigma$ commutes with $B_c$,
\[
P_{\sigma+2\pi\sqrt{-1}}\bigl(e^{(\sigma+2\pi\sqrt{-1})B_c}\tilde u(\nu)\bigr)=P_\sigma\,e^{-2\pi\sqrt{-1}B_c}\,e^{2\pi\sqrt{-1}B_c}e^{\sigma B_c}\tilde u(\nu)=P_\sigma\bigl(e^{\sigma B_c}\tilde u(\nu)\bigr).
\]
In particular the formula is consistent with single-valuedness around the fibre loop, $P_{2\pi\sqrt{-1}}=U_{T_c}^{-1}=e^{-2\pi\sqrt{-1}B_c}$. Thus $\tilde u$ is homogeneous of degree $B_c$. It is a global object, so no compatibility on overlaps or triple overlaps has to be checked. Near a deeper stratum $X\in\mathcal B\setminus\mathcal B^\circ$ with nodes $c$ and $e_1,\dots,e_r$, fix a chart $\Def(X)$ with node coordinates $(t_c,t_1,\dots,t_r,w)$ and a flat frame on the universal cover of $\Def(X)^\circ$. Expanding $\alpha$ as in~\eqref{eq:exp}, Lemma~\ref{lem:laurent}(a) gives $f_c$ holomorphic across all axes. At $y=(0,t',w)$ with $t_1\cdots t_r\ne0$, the $dt_c/t_c$-coefficient in the single-node expansion is $\bigl(\prod_{j=1}^r t_j^{B_j}\bigr)f_{c,0}(t',w)$ with $f_{c,0}(t',w)=f_c(0,t',w)$, so in the aligned flat frame
\[
\tilde u(\nu)=\langle dt_c|_y,\nu\rangle^{B_c}\Bigl(\prod_{j=1}^r t_j^{B_j}\Bigr)P_{\cV_\epsilon}f_{c,0}(t',w).
\]
Under a general coordinate change $t_k'=A_k(t,w)t_k$ ($k\in\{c,1,\dots,r\}$) preserving the node labelling, with aligned flat frame and logarithms $\log t_k'=\log A_k+\log t_k$, comparing the $dt_c/t_c$-coefficients at $t_c=0$ gives
\[
f'_{c,0}=\Bigl(\prod_{k}A_k^{-B_k}\Bigr)\Big|_{t_c=0}\,f_{c,0}
\]
(the product over $k\in\{c,1,\dots,r\}$). In particular $\|\tilde u\|$ is locally bounded on $\{|\nu|\le1\}$ for any metric on $\mathcal N$, because $B_k\ge0$ and $\langle dt_c,\nu\rangle$ is holomorphic across $\{t_1\cdots t_r=0\}$. At a persistent node $j\in\{1,\dots,r\}$, writing locally $\tilde u=t_j^{B_j}\psi$ with $\psi$ holomorphic across $\{t_j=0\}$, the trace is $\tr_j\tilde u=E_{B_j}(\{0\})\,\psi|_{t_j=0}$. Under $t_j'=A_j t_j$, the unit factor $A_j^{-B_j}$ is eliminated by $P_{\ker B_j}A_j^{-B_j}=P_{\ker B_j}$ (where $P_{\ker B_j}=E_{B_j}(\{0\})$), so $\tr_j\tilde u$ does not depend on the coordinates. Since $B_j$ commutes with $B_c$, $P_{\ker B_j}$ commutes with $P_{\cV_\epsilon}=\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)$ and with $\langle dt_c,\nu\rangle^{B_c}$, and restriction to $\{t_j=0\}$ commutes with constant bounded operators. Iterating over $j=1,\dots,r$ and comparing with Definition~\ref{def:trace} (and Lemma~\ref{lem:trace}(c)) shows that $\tr_{\Sigma'}\tilde u$ is the section obtained by the same construction from $\tr_{\Sigma'}\alpha$, in the local system of the last paragraph of Lemma~\ref{lem:normalLS}; it is again homogeneous of degree $B_c$.

\emph{Step 2: flatness along $D_{p\ell}$.} Pull back by the one-sided clutching $f$ of Proposition~\ref{prop:clutch}. Then take traces at the nodes persistent on $f(\Mbar_{h,S})$, namely $j\sim j'$ (type C only), $a\sim a'$, $b\sim b'$, and then at the node of $D_{p\ell}$. On $D_{p\ell}$, the line $f^*\mathcal N=L_p^\vee\otimes L_q^\vee$ has a canonical nowhere vanishing section $\nu_D$, dual to the canonical trivialization of $L_p|_{D_{p\ell}}$ times the fixed frame of $L_q$. Evaluating at $\nu_D$ gives a holomorphic flat-frame section $u_D$ of a unitary local system on the open part of $D_{p\ell}\cong\Mbar_{h,S'}$.

Its squared norm is plurisubharmonic, and locally bounded at $\partial\Mbar_{h,S'}$ by Step 1. By the Grauert--Remmert extension theorem it extends to a plurisubharmonic function on the compact connected orbifold $\Mbar_{h,S'}$, hence it is constant. In a flat frame, $\sqrt{-1}\partial\bar\partial\|u_D\|^2=\sqrt{-1}\langle\partial u_D\wedge\overline{\partial u_D}\rangle=0$, so $u_D$ is flat.

At the point of $D_{p\ell}$ mapping to $X_0$, Lemma~\ref{lem:trace}(c) identifies $u_D$ with the window projection of the constant term of $f^\Sigma_c$ at $X_0$. This is nonzero by Proposition~\ref{prop:window}, so $\|u_D\|\equiv\kappa>0$. A single-valued flat section is invariant under the local meridians at $\partial\Mbar_{h,S'}$, hence equals its traces there. So $u_D$ is defined and flat of norm $\kappa$ on all of $D_{p\ell}$.

\emph{Step 3: the Keel family.} Let $\varphi:U\to\Mbar_{h,S}$ be the map of Lemma~\ref{lem:testmap}, $e_\tau$ the persistent tail node, and $d$ the collision node along $\Delta$. Shrink $U$ to a tubular neighbourhood of $\Delta$. For a coordinate disk $W\subset C$ with coordinate $z$, let $U_W=U\cap(W\times W)$, and let $\nu_z$ be the section of $\varphi^*f^*\mathcal N$ over $U_W$ dual to
\[
e_z=\frac{dz_x}{z_y-z_x}\otimes e_q\in\varphi^*f^*\mathcal N^\vee ,
\]
where $e_q$ is the fixed frame of $L_q$. By Lemma~\ref{lem:keel}(a), $\nu_z|_\Delta=\nu_D\circ\varphi$. For another coordinate $w=F(z)$ we have $e_w=A\,e_z$ and $\nu_w=A^{-1}\nu_z$ with
\[
A=\frac{F'(z_x)(z_y-z_x)}{F(z_y)-F(z_x)},\qquad A|_\Delta=1 .
\]
After shrinking $U$, $|A-1|<\tfrac12$ on all overlaps. Define $\log A$ by the principal branch, so $\log A|_\Delta=0$. For three coordinates, $\log A_{z\to w''}=\log A_{z\to w}+\log A_{w\to w''}$ exactly: the two sides are continuous, differ by an element of $2\pi\sqrt{-1}\Z$, and agree on $\Delta$.

Let $\cV_{\mathcal N}$ now denote the local system of Lemma~\ref{lem:normalLS} for the stratum with the persistent nodes and $e_\tau$, and $\tilde u$ the corresponding trace of Step 1. On $U_W\setminus\Delta$ put $u_W=\tilde u(\nu_z)$, a holomorphic section of $\nu_z^*\cV_{\mathcal N}$. For $\sigma\in[0,1]$, the paths $\sigma\mapsto e^{-\sigma\log A}\nu_z$ join $\nu_z$ to $\nu_w$ inside single fibres and depend continuously on the base point. Transport along them is therefore an isomorphism of local systems
\[
\tau_{wz}:\nu_z^*\cV_{\mathcal N}\longrightarrow\nu_w^*\cV_{\mathcal N}\qquad\text{on }(U_W\cap U_{W'})\setminus\Delta .
\]
These satisfy $\tau_{w''z}=\tau_{w''w}\tau_{wz}$. Indeed, in a fibre $\cong\C^\times$, two paths with the same endpoints are homotopic rel endpoints iff they have the same change of logarithm, and the concatenated path has change $-\log A_{z\to w}-\log A_{w\to w''}=-\log A_{z\to w''}$. By Lemma~\ref{lem:normalLS}(d), $\tau_{wz}$ commutes with $B_c$. By the homogeneity of Step 1 with $\sigma=-\log A$,
\[
u_w=\tau_{wz}\bigl(A^{-B_c}u_z\bigr),\qquad A^{-B_c}=\exp(-B_c\log A).
\]

The fundamental group of $U_W\setminus\Delta$ is generated by $T_d$. In the convention above, $T_d$ acts on equivariant functions by $U_{T_d}=e^{2\pi\sqrt{-1}B_d}$, and parallel transport of $\nu_z^*\cV_{\mathcal N}$ around the positive loop is $U_{T_d}^{-1}=e^{-2\pi\sqrt{-1}B_d}$. Since $B_c$ is flat, it commutes with this transport, hence with $B_d$. Near $\Delta$, $u_W=t_d^{B_d}\psi_W$ with $\psi_W$ holomorphic on $U_W$, where $t_d=(z_y-z_x)\cdot(\text{unit})$ is the collision parameter (Lemma~\ref{lem:testmap}). The fixed vectors of this transport (equivalently, of $U_{T_d}$) form a flat subbundle $\mathcal K_W\subset\nu_z^*\cV_{\mathcal N}$, with fibre $\ker B_d$ and trivial monodromy. Fix a flat trivialization $\mathcal K_W\cong(U_W\setminus\Delta)\times K_W$, and extend it trivially over $U_W$. Then
\[
\tilde u_W=P_{\ker B_d}u_W=P_{\ker B_d}\psi_W
\]
is a holomorphic $K_W$-valued function on $U_W$. Since $\tau_{wz}$ commutes with transport along the base, it commutes with the transport around $T_d$ and maps $\mathcal K_W$ onto $\mathcal K_{W'}$. In the trivializations it is therefore a unitary $U_{wz}:K_W\to K_{W'}$, locally constant on $(U_W\cap U_{W'})\setminus\Delta$, hence on $U_W\cap U_{W'}$, because removing $\Delta$ does not disconnect a component. We do not claim that $U_{wz}$ is the identity. It satisfies
\[
U_{w''z}=U_{w''w}U_{wz},\qquad U_{wz}B_c=B_cU_{wz},
\]
and the formula for $u_w$ becomes, after projection to $\ker B_d$ and by continuity across $\Delta$,
\begin{equation}\label{eq:uchange}
\tilde u_w=A^{-B_c}\,U_{wz}\,\tilde u_z\qquad\text{on }U_W\cap U_{W'} .
\end{equation}

On $\Delta\cap U_W$, $\tilde u_W$ is the trace of $u_W$ at $d$, which is $u_D\circ\varphi|_\Delta$ (Lemma~\ref{lem:keel}(a), Lemma~\ref{lem:trace}(c)), written in the trivialization of $\mathcal K_W$. By Step 2 it is flat, hence a constant vector $v_*^W\in K_W$. It has norm $\kappa$, and $v_*^W\in\mathbf 1_{[\epsilon,1-\epsilon]}(B_c)K_W$. Setting $A=1$ in~\eqref{eq:uchange} gives $v_*^w=U_{wz}v_*^z$.

\emph{Step 4: the first-order obstruction.} Put $\gamma_W=\langle\tilde u_W,v_*^W\rangle$, a holomorphic function on $U_W$ with $\gamma_W|_\Delta=\kappa^2$. On overlaps, by~\eqref{eq:uchange}, the unitarity of $U_{wz}$, and $[U_{wz},A^{-B_c}]=0$,
\[
\gamma_w=\langle U_{wz}A^{-B_c}\tilde u_z,U_{wz}v_*^z\rangle=\langle A^{-B_c}\tilde u_z,v_*^z\rangle .
\]
So the transport cancels. Likewise $b=\langle B_cv_*^W,v_*^W\rangle$ does not depend on $W$, and $b\ge\epsilon\kappa^2>0$. Bounded functional calculus gives $A^{-B_c}=1-(\log A)B_c+(\log A)^2R$ with $R$ bounded and holomorphic. Lemma~\ref{lem:keel}(c) gives $\log A\equiv-\tfrac12(F''/F')(z_x)(z_y-z_x)\pmod{I^2}$. Since $\tilde u_z-v_*^z$ vanishes on $\Delta$, it lies in $I$. Hence
\[
\gamma_w-\gamma_z=\langle(A^{-B_c}-1)\tilde u_z,v_*^z\rangle\equiv-(\log A)\,b\equiv\tfrac12\,b\,\frac{F''}{F'}(z_x)\,(z_y-z_x)\pmod{I^2}.
\]
Under $I/I^2\cong K_C$ the right side is the cocycle $\tfrac12b\,d\log F'$, representing $\tfrac12b\at(K_C)$. Its cocycle condition on triple overlaps holds by the additivity of $\log A$. The left side is the coboundary of the $0$-cochain $(\gamma_W-\kappa^2)\bmod I^2$. Therefore $b\at(K_C)=0$ in $H^1(C,K_C)$. But $b>0$, and $\at(K_C)\ne0$ because $h\ge2$ (Lemma~\ref{lem:keel}). Contradiction.
\end{proof}

\subsection{The elliptic step}

\begin{proposition}\label{prop:Tell}
If $n=0$, then $D$ is not a multiple of $\lambda$.
\end{proposition}

\begin{proof}
Suppose $D=a\lambda$. Use $\mathbf A\subset\mathbf B$, $\Pi$, $G_{\mathbf A}$, $C_{\mathbf A}$, $P_0$, $u$, $v$, $d$ as in Proposition~\ref{prop:notlambda}. Let $\Sigma_{cc'}$ be the stratum with nodes $c,c'$. Its normalization is $\Mbar_{1,2}\times\Mbar_{g-2,2}$, up to a finite group. Let $\Xi$ be the three-node stratum obtained when the two points on the elliptic component collide, creating a bubble and the node $r$.

\emph{(i) Values on $\Sigma_{cc'}$ are $P_0$-invariant.} The fibres $F_E$ of $\Mbar_{1,2}\to\Mbar_{1,1}$, times a fixed point of $\Mbar_{g-2,2}$, have $\deg\lambda=0$. By Corollary~\ref{cor:slices}, $\beta=\tr_{cc'}\alpha$ vanishes on the vertical tangent vectors of a.e., hence every, smooth fibre. In local coordinates $(\tau_E,e,\ldots)$ with $\partial_e$ vertical, $\beta$ is closed and $\iota_{\partial_e}\beta=0$, so $\mathcal L_{\partial_e}\beta=0$. Thus, in flat frames, the horizontal coefficients of $\beta$ are constant along fibres. Continuing around a loop in a fibre shows that they are fixed by the fibre monodromy, i.e.\ the point pushes. They are also fixed by $T_c$ and $T_{c'}$, because $\beta$ takes values in $\cV^{T_c,T_{c'}}$. Near the collision, a vector that is flat on the punctured fibre is fixed by the local meridian, hence equals its trace at $r$. So the elliptic value $w=\beta(\partial_{\tau_E})$ at points of $\Xi$ lies in $\cV^{P_0}$.

\emph{(ii) Values are $C_{\mathbf A}$-invariant.} The normalization of the branch $\{t_r=0\}$ is $\Mbar_{1,1}\times\Mbar_{g-1,1}$. Fix $\tau_E$. The $d\tau_E$-coefficient of $\tr_r\alpha$ is a holomorphic flat-frame section over $\cM_{g-1,1}$, locally bounded at the boundary by Lemma~\ref{lem:laurent}(a). As in Step 2 of Proposition~\ref{prop:contkeel}, its norm is constant and it is flat. So it is fixed by the monodromy of $\cM_{g-1,1}$, which is $C_{\mathbf A}$ (including $T_r$), and it equals its traces at the boundary. At $\Xi$ the two orders of tracing agree by Lemma~\ref{lem:trace}(c). Hence $w\in W=\cV^{P_0}\cap\cV^{C_{\mathbf A}}$.

\emph{(iii) Conclusion.} $G_{\mathbf A}$ preserves $W$, because $P_0\triangleleft G_{\mathbf B}\supset G_{\mathbf A}$ and $G_{\mathbf A}$ commutes with $C_{\mathbf A}$. Step 3 of Proposition~\ref{prop:notlambda} applies verbatim to $U$ on $W$, so $U(G_{\mathbf A})|_W=\mathrm{id}$. By (ii), for every $\tau_E$ and every smooth complement $Y'$, the $d\tau_E$-coefficient of $\tr_r\alpha$ at $(\tau_E,Y')$ is the flat transport of its value at a degenerate complement, which lies in $W$ by (i). On the elliptic-tail slice $\Mbar_{1,1}\times\{Y'\}$ this coefficient therefore has trivial monodromy, including the generic involution. So it descends to a Hilbert-valued holomorphic $1$-form on the coarse $j$-line minus the cusp. At the cusp, the meridian acts trivially on $W$, so $B=0$ there, and by Lemma~\ref{lem:laurent}(b) the logarithmic term vanishes. The form is therefore holomorphic on $\mathbb P^1$, hence zero (pair with continuous linear functionals). By Corollary~\ref{cor:slices}, $D\cdot[\Mbar_{1,1}\times Y']=0$, while $\lambda$ has positive degree there. Hence $a=0$ and $D=0$, contradicting Proposition~\ref{prop:closed}.
\end{proof}

%======================================================================
\section{Proof of property (T)}\label{sec:Tproof}
%======================================================================

We combine the test curves of Section~\ref{sec:finite} with Propositions~\ref{prop:contkeel} and \ref{prop:Tell} to prove Theorem~\ref{thm:vanish}, and deduce Theorem~\ref{thm:T} and Corollary~\ref{cor:iff}.

\subsection{Proof of Theorem~\ref{thm:vanish}}

We argue by induction on $n$. Let $\alpha\ne0$.

\emph{$n=0$.} By Proposition~\ref{prop:contkeel} (type C, $h=g-3\ge2$), $b_0=0$. By Proposition~\ref{prop:tests}(ii),(iii), all $b_i=0$, so $D=a\lambda$, contradicting Proposition~\ref{prop:Tell}.

\emph{$n\ge1$.} By Proposition~\ref{prop:contkeel} (type M$_i$, $h=g-2\ge3$), $c_i=0$ for all $i$. By Proposition~\ref{prop:tests}(v),(vi), $\deg D|_{F_n}=-\sum_jb_{0,\{n,j\}}\le0$, hence $=0$. By Corollary~\ref{cor:slices}, $\alpha$ vanishes on vertical vectors of $\pi:\cM_{g,n}\to\cM_{g,n-1}$ along a.e., hence every, fibre. As in Proposition~\ref{prop:Tell}(i), the coefficients of $\alpha$ in flat frames are constant along fibres and fixed by the fibre monodromy $K_n=\pi_1(\Sigma_{g,n-1})$. So $\alpha$ takes values in the closed subspace $\cV^{K_n}$. This subspace is $G$-invariant since $K_n\triangleleft G$, and $K_n$ acts trivially on it, so it is a unitary local system on $\cM_{g,n-1}$. Hence $\alpha=\pi^*\alpha'$ for a closed holomorphic form $\alpha'$ on $\cM_{g,n-1}$.

By Lemma~\ref{lem:prodchart}, on $U_\alpha^\circ\times\Delta_\alpha$ we have $|\iota_\alpha^*\alpha|_{\iota_\alpha^*\omega_{g,n}}\asymp|\alpha'|_{\omega_{g,n-1}}$ and $\iota_\alpha^*dV_{g,n}\asymp dV_{g,n-1}\,|d\zeta|^2$. Dividing by $|G_\alpha|$ and $|H_\alpha|$ to pass to orbifold integrals on $[U_\alpha^\circ/G_\alpha]\subset\cM_{g,n-1}$ and $[(U_\alpha^\circ\times\Delta_\alpha)/H_\alpha]\hookrightarrow\cM_{g,n}$ gives
\[
\operatorname{Area}(\Delta_\alpha)\int_{[U_\alpha^\circ/G_\alpha]}|\alpha'|^2dV_{g,n-1}\le\frac{C_\alpha}{[G_\alpha:H_\alpha]}\int_{[(U_\alpha^\circ\times\Delta_\alpha)/H_\alpha]}|\alpha|^2dV_{g,n}\le C_\alpha\int_{\cM_{g,n}}|\alpha|^2dV_{g,n},
\]
and summing over the finitely many charts shows that $\alpha'$ has finite energy. By induction $\alpha'=0$, so $\alpha=0$. \qed

\subsection{Proof of Theorem~\ref{thm:T} and Corollary~\ref{cor:iff}}

\begin{proof}[Proof of Theorem~\ref{thm:T}]
If $\PMod(\Sigma_{g,n})$ did not have property (T), Proposition~\ref{prop:harmonic} would produce a nonzero form contradicting Theorem~\ref{thm:vanish}. Property (T) passes to finite-index overgroups.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:iff}]
For $g\ge5$ use Theorem~\ref{thm:T}; $\mathrm{PW}_{g,n}$ follows from \cite{PW}. For $g=3,4$ pull back the subgroups of Theorems~\ref{thm:g3} and \ref{thm:g4} (Sections~\ref{sec:g3} and \ref{sec:g4}) along the surjection $\PMod(\Sigma_{g,n})\to\Mod(\Sigma_g)$. For $g=1,2$ see the references above.
\end{proof}

%======================================================================
\section{The genus four counterexample}\label{sec:g4}
%======================================================================

The last two sections show that the threshold $g\ge5$ in Theorem~\ref{thm:T} is optimal: in genus four and three we construct finite-index subgroups with infinite abelianization. These are the genera in which the complementary genus $h=g-3$ is less than two, so that Proposition~\ref{prop:keelobs} does not apply (Remark~\ref{rem:calibration}).

In this section we prove Theorem~\ref{thm:g4}. The argument has three steps. First, a Heisenberg representation of the closed genus-three surface group carries a cocycle that has trivial affine centralizer; uniqueness of intertwiners then produces an affine representation of the mapping class group of a genus-three subsurface. Second, a fourth handle is added, and only a few Artin relations have to be checked. Third, the disk-pushing subgroup acts trivially, because $3\mid g-1$. The coefficient representation and the genus-three cocycle are due to Fu \cite[\S\S2--3, App.~A]{Fu}; we include the short verifications we need.

\subsection{Affine representations and Heisenberg groups}

Let $F$ be a field of characteristic $0$ and $V$ a finite-dimensional $F$-vector space. An affine map is a pair $(L,a)\in\GL(V)\times V$ acting by $y\mapsto Ly+a$, with $(L,a)(L',a')=(LL',a+La')$. A homomorphism $(R,b):\Gamma\to\Aff(V)$ consists of a representation $R$ and a cocycle $b$, $b(gh)=b(g)+R(g)b(h)$.

\begin{lemma}\label{lem:affine}
Let $\Gamma$ be finitely generated and $(R,b):\Gamma\to\Aff(V)$ a homomorphism with $R(\Gamma)$ finite. Put $N=\ker R$. Then $N$ has finite index, $b|_N$ is a homomorphism with $b(gng^{-1})=R(g)b(n)$, and $\dim_\Q H_1(N;\Q)\ge\dim_\Q\operatorname{span}_\Q b(N)$.
\end{lemma}

\begin{proof}
On $N$ the cocycle identity reads $b(nn')=b(n)+b(n')$. Since $0=b(gg^{-1})=b(g)+R(g)b(g^{-1})$, we get $b(gng^{-1})=b(g)+R(g)b(n)+R(g)b(g^{-1})=R(g)b(n)$. The image $b(N)$ is a finitely generated subgroup of $(V,+)$, free abelian of rank $\dim_\Q\operatorname{span}_\Q b(N)$, and $b|_N$ factors through $H_1(N;\Z)$.
\end{proof}

Let $\zeta$ be a primitive cube root of unity and $F=\Q(\zeta)$. Indices of basis vectors are read in $\F_3$. On $U=F^3$, with basis $e_0,e_1,e_2$, put
\begin{equation}\label{eq:onefactor}
Ae_x=e_{x+1},\quad Be_x=\zeta^{-x}e_x,\quad De_x=\zeta^{x^2-x}e_x,\quad Q=\frac{I+\zeta^2A+A^2}{1-\zeta},\quad u=e_0-\zeta e_1 .
\end{equation}
Then $A^3=B^3=I$, $AB=\zeta BA$, and $Q^{-1}=(I+A+\zeta A^2)/(1-\zeta^2)$, since $(1-\zeta)(1-\zeta^2)=3$. On $V_g=U^{\otimes g}$, with basis $(e_x)_{x\in\F_3^g}$, let $A_i,B_i,D_i,Q_i$ act on the $i$-th factor, and for $1\le k<g$ let
\begin{equation}\label{eq:bridge}
M_ke_x=\zeta^{(x_k-x_{k+1})(x_k-x_{k+1}+1)}e_x .
\end{equation}
The group $\cH_g=\langle A_i,B_i\rangle$ has order $3^{2g+1}$ and centre $\langle\zeta I\rangle$. The quotient $\cH_g/\langle\zeta I\rangle\cong\F_3^{2g}$ carries the commutator pairing as a nondegenerate alternating form. $\cH_g$ acts absolutely irreducibly on $V_g$: the joint eigenlines of the $B_i$ are the basis lines, and the $A_i$ permute them transitively.

\begin{lemma}\label{lem:identities}
On one factor,
\[
DAD^{-1}=AB,\quad DBD^{-1}=B,\quad QAQ^{-1}=A,\quad QBQ^{-1}=BA,\quad Du=Qu=u .
\]
On factors $k,k+1$ write $A,B$ and $C,L$ for the shifts and clocks, $M=M_k$, and $T=\zeta^2L^{-1}B$. Then $T=CL^{-1}C^{-1}B$ and
\[
MAM^{-1}=AT,\qquad MBM^{-1}=B,\qquad MCM^{-1}=T^{-1}C,\qquad MLM^{-1}=L .
\]
If $g\ge2$, each of $D_i,Q_i,M_k$ has determinant $1$ on $V_g$.
\end{lemma}

\begin{proof}
$DAD^{-1}e_x=\zeta^{(x+1)^2-(x+1)-x^2+x}e_{x+1}=\zeta^{-x}e_{x+1}=ABe_x$. For $M$, the ratio of consecutive diagonal entries in the $A$-direction is $\zeta^{-1-x_k+x_{k+1}}$, and in the $C$-direction it is $\zeta^{x_k-x_{k+1}}$; these are the coefficients of $AT$ and $T^{-1}C$. For $Q$ put $p(X)=1+\zeta^2X+X^2$. From $AB=\zeta BA$ we get $p(A)B=Bp(\zeta A)$, and $p(\zeta A)=1+A+\zeta^2A^2=Ap(A)$ since $A^3=I$. Hence $QB=BAQ$. Moreover $p(A)u=(1-\zeta)u$, by direct expansion. Also $CL^{-1}C^{-1}e_y=\zeta^{y_{k+1}-1}e_y$, so $CL^{-1}C^{-1}B=\zeta^2L^{-1}B=T$. Finally, $D$ has eigenvalues $1,1,\zeta^2$ and the circulant $Q$ has eigenvalues $1,1,\zeta$, while $M_k$ has eigenvalue $\zeta^2$ on a third of the basis and $1$ elsewhere. In $V_g$ each nontrivial eigenvalue occurs with multiplicity $3^{g-1}$, which is divisible by $3$ if $g\ge2$.
\end{proof}

\subsection{Surface conventions}

Let $\Sigma_g^\partial$ be a compact surface of genus $g$ with one boundary component and base point $*\in\partial\Sigma_g^\partial$. Fix a free basis $a_1,b_1,\dots,a_g,b_g$ of $\pi_1(\Sigma_g^\partial,*)=F_{2g}$ with boundary word $\prod_i[a_i,b_i]$, where $[x,y]=xyx^{-1}y^{-1}$. The group $\Mod(\Sigma_g^\partial)$ acts faithfully on $F_{2g}$ \cite[Ch.~8]{FM}. Following Cousin--Heu \cite[\S6]{CH} and Fu \cite[\S3.1]{Fu}, the right-handed Lickorish twists $d_i,q_i$ ($1\le i\le g$) and $m_k$ ($1\le k<g$) act by
\begin{equation}\label{eq:lickorish}
\begin{aligned}
d_i&:\ a_i\mapsto a_ib_i,\qquad q_i:\ b_i\mapsto b_ia_i^{-1},\\
m_k&:\ a_k\mapsto a_k\Theta_k,\quad b_k\mapsto\Theta_k^{-1}b_k\Theta_k,\quad a_{k+1}\mapsto\Theta_k^{-1}a_{k+1},\qquad\Theta_k=a_{k+1}b_{k+1}^{-1}a_{k+1}^{-1}b_k,
\end{aligned}
\end{equation}
fixing the other generators. Each fixes the boundary word. The twists $d_i,q_i$ are supported in the $i$-th handle, and $m_k$ in the union of handles $k$ and $k+1$ (Figure~\ref{fig:humphries}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,
  dcol/.style={very thick,green!45!black},
  qcol/.style={very thick,blue!70!black},
  mcol/.style={very thick,orange!85!black}]
  \begin{scope}
    \clip \outlinepath;
    \fill[black!7] (0,0) -- (9.5,0) .. controls (9.85,1.3) and (9.85,2.7) .. (9.5,4) -- (0,4) -- cycle;
  \end{scope}
  \surfacebase
  \draw[dcol] (0,2) .. controls (0.5,1.65) and (1.0,1.65) .. (1.42,2.0);
  \draw[dcol,dashed] (0,2) .. controls (0.5,2.35) and (1.0,2.35) .. (1.42,2.0);
  \draw[dcol] (5,1.81) .. controls (4.62,1.25) and (4.62,0.55) .. (5,0);
  \draw[dcol,dashed] (5,1.81) .. controls (5.38,1.25) and (5.38,0.55) .. (5,0);
  \holecurve{2}{qcol}\holecurve{5}{qcol}\holecurve{8}{qcol}\holecurve{11}{qcol}
  \bridgecurve{2}{mcol}\bridgecurve{5}{mcol}\bridgecurve{8}{mcol}
  \draw[thick,red!75!black] (9.5,4) .. controls (9.85,2.7) and (9.85,1.3) .. (9.5,0);
  \draw[thick,red!75!black,dashed] (9.5,4) .. controls (9.15,2.7) and (9.15,1.3) .. (9.5,0);
  \node[green!45!black] at (0.72,1.38) {\small $t_1$};
  \node[blue!70!black] at (2,2.95) {\small $t_2$};
  \node[orange!85!black] at (3.5,1.38) {\small $t_3$};
  \node[blue!70!black] at (5,2.95) {\small $t_4$};
  \node[orange!85!black] at (6.5,1.38) {\small $t_5$};
  \node[blue!70!black] at (8,2.95) {\small $t_6$};
  \node[orange!85!black] at (10.25,1.08) {\small $t_7$};
  \node[blue!70!black] at (11,2.95) {\small $t_8$};
  \node[green!45!black] at (4.42,0.75) {\small $t_0$};
  \node[red!75!black] at (9.6,4.35) {\small $\partial S$};
  \node at (13.4,2) {\small $\partial$};
  \node at (1.2,3.35) {$S$};
\end{tikzpicture}
\caption{The Humphries curves of $t_0,\dots,t_8$ on $\Sigma_4^\partial$. Solid arcs lie on the front, dashed arcs on the back. Here $t_1=d_1$ and $t_0=d_2$ are twists about meridians of the bars joining a hole to the outer edge, $t_{2i}=q_i$ about the curve around the $i$-th hole, and $t_{2k+1}=m_k$ about the meridian of the bar between holes $k$ and $k+1$. The shaded subsurface $S\cong\Sigma_3^\partial$ contains the curves of $t_0,\dots,t_6$.}
\label{fig:humphries}
\end{figure}

\subsection{The genus-three representation}

Let $\pi=\pi_1(\Sigma_3,*)$ be the closed genus-three surface group, generated by the images of $a_i,b_i$. Put $v_3=u^{\otimes3}\in V_3$ and define $\rho:\pi\to\GL(V_3)$ by $\rho(a_i)=A_i$, $\rho(b_i)=B_i$. This is well defined, since the relator maps to $\zeta^3I=I$. Fix $(\lambda_1,\lambda_2,\lambda_3)=(1,-\zeta^2,0)$ and set
\begin{equation}\label{eq:cocycle}
z(a_i)=\lambda_i(A_i-I)v_3,\qquad z(b_i)=\lambda_i(B_i-I)v_3 .
\end{equation}

\begin{lemma}[Fu]\label{lem:cocycle}
These formulas define a cocycle $z\in Z^1(\pi;V_3)$ with nonzero class, and the affine representation $(\rho,z):\pi\to\Aff(V_3)$ has trivial centralizer in $\Aff(V_3)$.
\end{lemma}

\begin{proof}
On the free group, $z$ restricted to $\langle a_i,b_i\rangle$ is the coboundary of $\lambda_iv_3$. So $z([a_i,b_i])=(\zeta-1)\lambda_iv_3$, and
\[
z\Bigl(\prod_i[a_i,b_i]\Bigr)=(\zeta-1)(\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3)v_3=0,
\]
hence $z$ descends to $\pi$. If $z=\delta w$, then $z(a_3)=z(b_3)=0$ forces $A_3w=B_3w=w$. Hence $\zeta w=w$ and $w=0$, contradicting $z(a_1)\ne0$. Let $(sI,t)$ centralize $(\rho,z)$; its linear part is scalar by Schur's lemma. Comparing translations gives $(s-1)z(x)=(\rho(x)-I)t$ for all $x$. If $s\ne1$ then $[z]=0$, which is impossible. So $s=1$, $t$ is $\pi$-invariant, and $t=0$.
\end{proof}

For $\sigma\in\Aut(\pi)$, an \emph{affine intertwiner} of $\sigma$ is $\Phi\in\Aff(V_3)$ with $\Phi(\rho,z)(x)\Phi^{-1}=(\rho,z)(\sigma x)$ for all $x\in\pi$. By Lemma~\ref{lem:cocycle} it is unique if it exists, and the automorphisms admitting one form a subgroup on which $\sigma\mapsto\Phi_\sigma$ is a homomorphism.

\begin{proposition}[Fu]\label{prop:twists}
The twists \eqref{eq:lickorish} for $g=3$, viewed as automorphisms of $\pi$, have affine intertwiners
\[
\Phi_{d_i}=(D_i,0),\quad\Phi_{q_i}=(Q_i^{-1},0),\quad\Phi_{m_1}=(M_1,0),\quad\Phi_{m_2}=(M_2,s),\quad s=(M_2-I)v_3 .
\]
\end{proposition}

\begin{proof}
For $\Phi=(P,a)$ the intertwining condition means $P\rho(x)P^{-1}=\rho(\sigma x)$ together with $z(\sigma x)=Pz(x)-(\rho(\sigma x)-I)a$. It suffices to check both on generators. Equivalently, writing the cocycle on each handle as the coboundary of a potential $c$, conjugation by $(P,a)$ replaces $c$ by $Pc-a$. The linear identities are Lemma~\ref{lem:identities}, with $\rho(\Theta_k)=T$. For $d_i,q_i$ the operators $D,Q^{\pm1}$ fix $u$, hence all potentials $\lambda_jv_3$, and $a=0$ works.

Consider $m_k$, let $j$ be the remaining handle, and write $(\lambda,\mu,\nu)=(\lambda_k,\lambda_{k+1},\lambda_j)$. The relation $\lambda_1+\zeta\lambda_2+\zeta^2\lambda_3=0$ gives, for $k=1$ and $k=2$,
\begin{equation}\label{eq:scalars}
\mu-\lambda=\zeta(\lambda-\nu),\qquad\mu-\nu=-\zeta^2(\lambda-\nu).
\end{equation}
On factors $k,k+1$ put $s_2=u\otimes u$, $f=(M-I)s_2=(\zeta-1)e_1\otimes e_0$ and $t_2=(\zeta^2L^{-1}-I)s_2=(\zeta^2-1)u\otimes e_0$, all tensored with $u$ on factor $j$. Direct evaluation gives
\[
(AT-I)f=\zeta At_2,\quad(T^{-1}C-I)f=-\zeta^2(I-B^{-1})s_2,\quad(L-I)f=0,\quad(B-I)(\zeta T^{-1}t_2-f)=0,
\]
using $T^{-1}t_2=(\zeta^2-1)(\zeta e_0-e_1)\otimes e_0$ and $\zeta T^{-1}t_2-f=(\zeta-\zeta^2)e_0\otimes e_0$. Also $z(\Theta_k)=\lambda(T-I)v_3+(\mu-\lambda)t_2$. With $p_1=\lambda v_3+(\lambda-\nu)f$ and $p_2=\mu v_3+(\mu-\nu)f$, \eqref{eq:scalars} gives
\[
\begin{aligned}
z(a_k\Theta_k)&=(AT-I)p_1, & z(\Theta_k^{-1}b_k\Theta_k)&=(B-I)p_1,\\
z(\Theta_k^{-1}a_{k+1})&=(T^{-1}C-I)p_2, & z(b_{k+1})&=(L-I)p_2 .
\end{aligned}
\]
So $z\circ m_k$ has potentials $p_1,p_2,\nu v_3$ on the handles $k,k+1,j$. Since $Mv_3=v_3+f$, these are $Mc-a$ for the old potentials $c$ and $a=\nu(M_k-I)v_3$. For $k=1$, $\nu=\lambda_3=0$; for $k=2$, $\nu=\lambda_1=1$.
\end{proof}

\begin{theorem}\label{thm:genus3rep}
Let $\Mod(\Sigma_3^\partial)\to\Aut(\pi)$ be induced by capping the boundary with a marked disk. There is a unique homomorphism $\Psi:\Mod(\Sigma_3^\partial)\to\Aff(V_3)$ such that $\Psi(f)$ is the affine intertwiner of the image of $f$. Its linear part has finite image normalizing $\cH_3$.
\end{theorem}

\begin{proof}
The Lickorish twists generate $\Mod(\Sigma_3^\partial)$ \cite[Ch.~4]{FM}, and each admits an intertwiner. Hence so does every element, and uniqueness makes $\Psi$ multiplicative. The linear parts normalize $\cH_3=\rho(\pi)\langle\zeta I\rangle$. The kernel of the conjugation map to the finite group $\Aut(\cH_3)$ consists of scalars of determinant $1$ (Lemma~\ref{lem:identities}), which lie in $\mu_{27}\cap F^\times=\mu_3$.
\end{proof}

For $\gamma\in\pi$, the intertwiner of the inner automorphism $x\mapsto\gamma x\gamma^{-1}$ is $(\rho,z)(\gamma)$ itself. Point pushes on the capped surface act by inner automorphisms. Hence, if $f\in\Mod(\Sigma_3^\partial)$ maps to the point push along $\gamma$, then $\Psi(f)=(\rho,z)(\gamma^{\pm1})$, with the sign fixed by the convention for point pushes.

\subsection{Adding a fourth handle}

From now on $V=V_4=V_3\otimes U$ and $v=u^{\otimes4}$. Let $\iota:\Aff(V_3)\to\Aff(V)$ be the injective homomorphism $(L,a)\mapsto(L\otimes I_U,a\otimes u)$, and
\[
\mathbf T=(M_2-I)v=(\zeta-1)\,u\otimes e_1\otimes e_0\otimes u .
\]
The Humphries generators $t_0,\dots,t_8$ of $\Mod(\Sigma_4^\partial)$ and their values are:
\begin{center}
\begin{tabular}{@{}lccccccccc@{}}
\toprule
& $t_0$ & $t_1$ & $t_2$ & $t_3$ & $t_4$ & $t_5$ & $t_6$ & $t_7$ & $t_8$\\\midrule
twist & $d_2$ & $d_1$ & $q_1$ & $m_1$ & $q_2$ & $m_2$ & $q_3$ & $m_3$ & $q_4$\\
linear part & $D_2$ & $D_1$ & $Q_1^{-1}$ & $M_1$ & $Q_2^{-1}$ & $M_2$ & $Q_3^{-1}$ & $M_3$ & $Q_4^{-1}$\\
translation & $0$ & $0$ & $0$ & $0$ & $0$ & $\mathbf T$ & $0$ & $0$ & $0$\\\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:configuration}
Let $c_j$ be the curve of $t_j$. Then $c_i,c_{i+1}$ meet once ($1\le i\le7$), $c_0$ meets $c_4$ once, and all other pairs are disjoint. There is an orientation-preserving homeomorphism of $\Sigma_4^\partial$ carrying $(c_0,\dots,c_8)$ to the configuration of Wajnryb's presentation \cite[Thm.~1]{Wajnryb}.
\end{lemma}

\begin{proof}
The intersection pattern is visible in Figure~\ref{fig:humphries}. So $c_1,\dots,c_8$ is an $8$-chain, whose regular neighbourhood is $\Sigma_4^\partial$ minus a collar and is unique up to homeomorphism. The curve $c_0$ lies in the union $N_4$ of handles $1,2$, which is a regular neighbourhood of $c_1\cup\dots\cup c_4$. It is disjoint from $c_1,c_2,c_3$ and nonseparating. Now $N(c_1\cup c_2\cup c_3)\cong\Sigma_{1,2}$, and its complement in $N_4$ is a pair of pants whose outer boundary separates. Hence $c_0$ is isotopic to one of the two boundary curves of $N(c_1\cup c_2\cup c_3)$, and Wajnryb's auxiliary curve is one of these two. The hyperelliptic involution of the $8$-chain neighbourhood (the deck transformation of its description as a double cover of a disk branched in nine points) preserves every $c_i$, $1\le i\le 8$, exchanges these two boundary curves, preserves orientation, and preserves $\partial\Sigma_4^\partial$.
\end{proof}

By Wajnryb's theorem \cite[Thm.~1]{Wajnryb} (see also \cite[\S5.2]{FM}), $\Mod(\Sigma_4^\partial)$ is generated by $t_0,\dots,t_8$ subject to:
\begin{enumerate}[label=(\Alph*)]
\item the Artin relations of the graph of Lemma~\ref{lem:configuration};
\item a three-chain relation;
\item a lantern relation.
\end{enumerate}
The relations (B) and (C) are words in $t_0,\dots,t_6$.

\begin{proposition}\label{prop:extension}
There is a unique homomorphism $(R,b):\Mod(\Sigma_4^\partial)\to\Aff(V)$ with the values of the table. Moreover, with $\rho_4:F_8\to\cH_4$, $a_i\mapsto A_i$, $b_i\mapsto B_i$,
\begin{equation}\label{eq:equivariance}
R(f)\rho_4(x)R(f)^{-1}=\rho_4(f_*x)\qquad(f\in\Mod(\Sigma_4^\partial),\ x\in F_8).
\end{equation}
In particular $R$ has finite image.
\end{proposition}

\begin{proof}
Let $S\subset\Sigma_4^\partial$ be the union of handles $1,2,3$, a subsurface homeomorphic to $\Sigma_3^\partial$ containing $c_0,\dots,c_6$. Extension by the identity gives an injective homomorphism $\Mod(S)\to\Mod(\Sigma_4^\partial)$ \cite[Thm.~3.18]{FM}, since $\partial S$ is essential and not boundary parallel. On $S$ the twists $t_0,\dots,t_6$ are $d_2,d_1,q_1,m_1,q_2,m_2,q_3$, and by Proposition~\ref{prop:twists} the values $\iota\Psi(t_0),\dots,\iota\Psi(t_6)$ are the first seven columns of the table; note that $\iota(M_2,s)=(M_2,\mathbf T)$.

Every relation of type (A) among $t_0,\dots,t_6$, and every relation (B), (C), holds in $\Mod(\Sigma_4^\partial)$ among elements of the image of $\Mod(S)$. By injectivity it holds in $\Mod(S)$, and therefore in the image of the homomorphism $\iota\Psi$.

It remains to check the Artin relations involving $t_7=(M_3,0)$ and $t_8=(Q_4^{-1},0)$.
\begin{itemize}
\item $t_8$ commutes with $t_0,\dots,t_6$: $Q_4^{-1}$ acts on the fourth factor, the other linear parts act on the first three, and $Q_4^{-1}\mathbf T=\mathbf T$ since $Q^{-1}u=u$.
\item $t_7$ commutes with $t_0,\dots,t_5$. The diagonal $M_3$ commutes with $D_1,D_2,M_1,M_2$ and with $Q_1^{-1},Q_2^{-1}$. The only translation condition is $(M_3-I)\mathbf T=0$. On the support of $\mathbf T$ we have $x_3=0$ and $x_4\in\{0,1\}$, so $x_3-x_4\in\{0,2\}$, and $(x_3-x_4)(x_3-x_4+1)\equiv0$.
\item $t_6,t_7$ and $t_7,t_8$ satisfy the braid relation; the translations vanish. Each of $Q_3^{-1},M_3,Q_4^{-1}$ has the form $I+\varepsilon p$ with $\varepsilon=\zeta^2-1$ and $p$ an orthogonal projection for the standard Hermitian form. For $M_3$ it projects onto the span of the $e_x$ with $x_3-x_4=1$; for $Q_i^{-1}$ onto a Fourier line in the $i$-th factor. After fixing the remaining coordinates, each pair becomes a pair of rank-one projections with $pqp=p/3$ and $qpq=q/3$, since a Fourier vector has coordinates of absolute value $3^{-1/2}$. Then
\[
(I+\varepsilon p)(I+\varepsilon q)(I+\varepsilon p)-(I+\varepsilon q)(I+\varepsilon p)(I+\varepsilon q)=\varepsilon\Bigl(1+\varepsilon+\frac{\varepsilon^2}3\Bigr)(p-q)=0,
\]
since $1+\varepsilon+\varepsilon^2/3=\zeta^2+(\zeta-2\zeta^2+1)/3=0$.
\end{itemize}
Identity \eqref{eq:equivariance} holds on the generators by Lemma~\ref{lem:identities}, applied to all four handles and all three bridges, and both sides are multiplicative in $f$. Hence $R$ normalizes $\cH_4$. As in Theorem~\ref{thm:genus3rep}, the kernel of $R(\Mod(\Sigma_4^\partial))\to\Aut(\cH_4)$ consists of scalars of determinant $1$, which lie in $\mu_3$.
\end{proof}

\subsection{A nonzero period and the descent}

\begin{lemma}\label{lem:witness}
Let $h=[a_1,a_2]\in\pi$, and let $f\in\Mod(S)\subset\Mod(\Sigma_4^\partial)$ map to the point push along $h$ on the capped surface. Then $R(f)=I$ and
\[
b(f)=\pm(\lambda_2-\lambda_1)(A_1-I)(A_2-I)v_3\otimes u\ne0 .
\]
\end{lemma}

\begin{proof}
$\Psi(f)=(\rho,z)(h^{\pm1})$, independently of the lift because $\Psi$ factors through $\Mod_{3,1}$. Since $A_1$ and $A_2$ commute, $\rho(h)=I$. For commuting linear parts $X=A_1$, $Y=A_2$, the cocycle identity gives
\[
z(a_1a_2a_1^{-1}a_2^{-1})=(I-Y)z(a_1)+(X-I)z(a_2)=(\lambda_2-\lambda_1)(X-I)(Y-I)v_3 .
\]
This is nonzero: $\lambda_2-\lambda_1=\zeta$, and $(A-I)u=-e_0+(1+\zeta)e_1-\zeta e_2\ne0$. Apply $\iota$.
\end{proof}

\begin{proposition}\label{prop:descent}
Let $\mathcal P=\ker(\Mod(\Sigma_4^\partial)\to\Mod(\Sigma_4))$. Then $R(\mathcal P)=1$ and $b(\mathcal P)=0$, so $(R,b)$ descends to $\Mod(\Sigma_4)$.
\end{proposition}

\begin{proof}
By the Birman exact sequence for capping \cite[Ch.~3--4]{FM}, $\mathcal P\cong\pi_1(UT\Sigma_4)$, the fibre generator maps to the boundary twist $T_\partial$, and $\mathcal P$ lies in the Torelli group $\cI_4^\partial$.

\emph{The linear part on $\mathcal P$ is scalar.} Let $H=H_1(\Sigma_4;\Z)$ with intersection form $\omega$, and let $\tau:\cI_4^\partial\to\Lambda^3H$ be the first Johnson homomorphism \cite{Johnson}. For $f\in\cI_4^\partial$ and $x\in F_8$, the element $f_*(x)x^{-1}$ lies in $[F_8,F_8]$. Its class in $[F_8,F_8]/[F_8,[F_8,F_8]]\cong\Lambda^2H$ is $t_f([x])$, where $t_f$ is the image of $\tau(f)$ under
\[
a\wedge b\wedge c\mapsto\omega(\cdot,a)\,b\wedge c+\omega(\cdot,b)\,c\wedge a+\omega(\cdot,c)\,a\wedge b .
\]
The homomorphism $\rho_4$ kills $[F_8,[F_8,F_8]]$, and $\rho_4([y,y'])=\zeta^{\epsilon\,\omega(y,y')}$ for a fixed sign $\epsilon$. Hence
\[
\rho_4(f_*x)=\rho_4(x)\,\zeta^{\epsilon\,\omega([x],C(\tau(f)))},\qquad C(a\wedge b\wedge c)=\omega(b,c)a+\omega(c,a)b+\omega(a,b)c .
\]
For $p\in\mathcal P$, Johnson's computation gives $\tau(p)=\pm[p]\wedge\omega_0$ with $\omega_0=\sum_ia_i\wedge b_i$ \cite{Johnson}, \cite[\S2]{PutmanJ}. Then
\[
C([p]\wedge\omega_0)=g[p]+\sum_i\bigl(\omega([p],a_i)b_i-\omega([p],b_i)a_i\bigr)=(g-1)[p]=3[p].
\]
Therefore $\rho_4\circ p_*=\rho_4$. By \eqref{eq:equivariance} and Schur's lemma, $R(p)$ is a scalar in $\mu_3$.

\emph{The scalar is trivial.} The character $R|_{\mathcal P}:\mathcal P\to\mu_3$ is invariant under conjugation by $\Mod(\Sigma_4^\partial)$, hence factors through the coinvariants of $H_1(\mathcal P;\Z)$. This group is an extension of $H$ by the cyclic group of order $2g-2=6$ generated by the fibre class. The coinvariants of $H$ vanish: for a primitive $a$ choose $y$ with $\omega(y,a)=1$; then $T_a(y)-y=\pm a$. Hence $R|_{\mathcal P}$ is determined by $R(T_\partial)=cI$. If $c\ne1$, the affine map $(R,b)(T_\partial)$ has a unique fixed point, which is fixed by the whole group because $T_\partial$ is central. Then $b$ vanishes on $\ker R$, contradicting Lemma~\ref{lem:witness}. So $c=1$ and $R(\mathcal P)=1$.

\emph{The translation vanishes on $\mathcal P$.} Now $b|_{\mathcal P}$ is a homomorphism with $b(gpg^{-1})=R(g)b(p)$ (Lemma~\ref{lem:affine}). It factors through $H_1(\mathcal P;\Q)\cong H\otimes\Q$, since the fibre class is torsion. Let $a$ be the class of a nonseparating curve, $k\ge1$ with $R(T_a^k)=I$, and $y$ with $\omega(y,a)=1$. Then $T_a^k(y)=y\pm ka$, and equivariance gives $b(y\pm ka)=b(y)$, so $b(a)=0$. Hence $b|_{\mathcal P}=0$.
\end{proof}

\begin{remark}
Genus four enters only in the first step: in genus $g$ the same computation shows that a disk push $p$ acts on the Heisenberg quotient of $F_{2g}$ by $x\mapsto x\,\zeta^{\pm(g-1)\omega(x,[p])}$, which is trivial exactly when $3\mid g-1$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:g4} and Corollary~\ref{cor:funar}]
Let $(R,b):G=\Mod(\Sigma_4)\to\Aff(V)$ be given by Proposition~\ref{prop:descent}, and $N=\ker R$.

\emph{The order of $R(G)$.} By \eqref{eq:equivariance}, the conjugation action of $R(G)$ on $\cH_4/\langle\zeta I\rangle\cong H_1(\Sigma_4;\F_3)$ is the mod-$3$ symplectic action, which maps onto $\Sp_8(\F_3)$. The linear parts of point pushes in $S$ are $\rho(\gamma)\otimes I$, $\gamma\in\pi$, so $R(G)$ contains $A_1,B_1,A_2,B_2,A_3,B_3$ and $\zeta I$. Since $\Sp_8(\F_3)$ is transitive on nonzero vectors, conjugates of $A_1$ meet every nontrivial coset of $\langle\zeta I\rangle$ in $\cH_4$, hence $\cH_4\subset R(G)$. An element of $R(G)$ acting trivially on $\cH_4/\langle\zeta I\rangle$ induces on $\cH_4$ an automorphism $h\mapsto h\,\chi(\bar h)$ with $\chi:\F_3^8\to\langle\zeta\rangle$. This automorphism is inner, because the commutator pairing is nondegenerate. Such an element is therefore an element of $\cH_4$ times a scalar, and the scalar lies in $\mu_3\subset\cH_4$. Thus $1\to\cH_4\to R(G)\to\Sp_8(\F_3)\to1$ is exact, and $[G:N]=3^9|\Sp_8(\F_3)|$.

\emph{The rank bound.} By Lemma~\ref{lem:witness}, $b(N)\ne0$. By Lemma~\ref{lem:affine}, the $\Q$-span $W$ of $b(N)$ is $R(G)$-invariant. Since $\zeta I\in R(G)$, $W$ is an $F$-subspace, and it is $\cH_4$-invariant, so $W=V$. Hence $\dim_\Q H_1(N;\Q)\ge162$.

\emph{Cubes of twists.} Every nonseparating twist is conjugate to $t_1$, and $(D_1,0)^3=(I,0)$. So $(R,b)$ factors through $\Mod(\Sigma_4)/\langle\!\langle T_c^3\rangle\!\rangle$. The image of $N$ there has finite index, and $b$ maps it onto a nonzero lattice.
\end{proof}

\begin{remark}
$N$ does not contain the Torelli group, since point pushes in $S$ along nonseparating curves lie in $\cI_4$ but have linear parts $A_i,B_i\ne I$. This is consistent with \cite{Hain}.
\end{remark}
%======================================================================
\section{The genus three counterexample}\label{sec:g3}
%======================================================================

In this section we prove Theorem~\ref{thm:g3}. The classes are built from theta gradients on a family of abelian varieties over Kond\=o's ball quotient. The essential point is their compatibility with all hyperelliptic biflections (Lemma~\ref{lem:g3mirror}), which allows them to descend to $\Mod(\Sigma_3)$.

\subsection{The ball quotient}\label{ss:ball}
Let $O=\Z[i]$, $\pi=1+i$, and $M=O^7$ with the Hermitian form $h=\operatorname{diag}(1,-1,\dots,-1)$, antilinear in the first variable. Let $L\subset M$ be defined by $\pi\mid x_0$ and $x_1\equiv x_2$, $x_3\equiv x_4$, $x_5\equiv x_6\pmod\pi$. Then $[M:L]=16$, and $L$ is the lattice $\Lambda_2^3\oplus(2)$ of Heckman--Rieken \cite[\S4]{HR}. Let $V=M\otimes_O\C$, let $\mathbb B\subset\mathbb P(V)$ be the six-ball of $h$-positive lines, and $\Gamma=PU(L)$.

A \emph{hyperelliptic root} is a vector $r\in L$ with $h(r,r)=-2$ and $r^\perp\cap L\cong\Lambda_2^2\oplus\Lambda_{1,1}$ \cite[(17)]{HR}. Its \emph{tetraflection} $t_r(x)=x+\tfrac{1-i}{2}h(r,x)\,r$ satisfies $t_r(r)=r+\tfrac{1-i}2(-2)r=ir$ and fixes $r^\perp$ pointwise. It is integral on $L$ because $h(r,L)\subset2O$ (Lemma~\ref{lem:g3mirror}, Step 1). Since $2c-2c^2=1$ for $c=\tfrac{1-i}2$, its square is the biflection $s_r(x)=x+h(r,x)r$, with $s_r(r)=-r$. Let $\mathcal H_h$ be the union of the mirrors $\mathbb P(r^\perp)\cap\mathbb B$ of hyperelliptic roots, and $\mathcal H_n$ the union of the mirrors of the nodal roots of \cite[(17)]{HR}.

\begin{theorem}[Kond\=o, Artebani]\label{thm:kondo}
There is an isomorphism of complex orbifolds $\mathcal P:\cM_3\setminus\mathcal{H}yp\xrightarrow{\ \sim\ }[(\mathbb B\setminus(\mathcal H_h\cup\mathcal H_n))/\Gamma]$. The induced map of coarse spaces extends to an isomorphism $M_3\to(\mathbb B\setminus\mathcal H_n)/\Gamma$ carrying the hyperelliptic locus onto $\mathcal H_h/\Gamma$.
\end{theorem}

The first statement is Kond\=o's theorem \cite{Kondo}, in the lattice normalization of \cite[\S4 and Thm.~5.3]{HR}. The extension over the hyperelliptic locus is \cite[Thm.~4.5(ii)]{Art}, and the local description of the period map near a general hyperelliptic curve is in \cite[\S4.3]{Art}.

\begin{lemma}[Local structure at the hyperelliptic divisor]\label{lem:g3local}
Let $p$ be a general point of a hyperelliptic mirror $\mathbb P(r^\perp)\cap\mathbb B$. Then:
\begin{enumerate}[label=(\alph*)]
\item the stabilizer $\Gamma_p$ is $\langle t_r\rangle\cong\Z/4$; it acts trivially on $T_p\mathbb P(r^\perp)$ and by a primitive fourth root of unity on the normal line;
\item if $y$ is a local coordinate at $p$, linear for $\Gamma_p$, vanishing on the mirror and normal to it, then $y^4$ is a coordinate of the coarse space transverse to $\mathcal H_h/\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\gamma\in U(L)$ fix $p$. Since $p$ is general, $\gamma$ fixes $\mathbb P(r^\perp)\cap\mathbb B$ pointwise: the fixed locus of each of the countably many elements of $\Gamma$ not fixing the mirror meets it in a proper analytic subset. Then $\gamma$ is a scalar $c$ on $r^\perp$ and multiplies $r$ by some $c'$. Projectively $\gamma$ is determined by $c'/c$, which is a root of unity in $\Q(i)$, hence lies in $\mu_4$. Conversely $t_r\in U(L)$ realizes $i$. At $p$, the normal line $T_p\mathbb B/T_p\mathbb P(r^\perp)\cong\operatorname{Hom}(p,\C r)$ is acted on by $c'/c$.

(b) $\C^5\times\C/\mu_4\cong\C^6$ via $(x,y)\mapsto(x,y^4)$.
\end{proof}

\subsection{Abelian varieties over the ball and theta gradients}\label{ss:theta}

For $\ell\in\mathbb B$ let $F_\ell=\ell\oplus\operatorname{ann}(\ell)\subset V\oplus V^*$. For $x\in M$ and $\phi\in F_\ell$ define the \emph{period}
\[
\langle x,\phi\rangle=h(x,v)-\psi(x)\qquad\text{for }\phi=(v,\psi)\in\ell\oplus\operatorname{ann}(\ell).
\]
It is additive in $x$ and $\C$-linear in $\phi$. Let $\Lambda_\ell\subset F_\ell^*$ be the image of $M$ under $x\mapsto\langle x,\cdot\rangle$, and $A_\ell=F_\ell^*/\Lambda_\ell$. Then $F_\ell$ is the space of holomorphic $1$-forms on $A_\ell$. For $\gamma\in U(V,h)$ preserving $M$, acting on $V^*$ by $\psi\mapsto\psi\circ\gamma^{-1}$, we have $\gamma F_\ell=F_{\gamma\ell}$ and $\langle\gamma x,\gamma\phi\rangle=\langle x,\phi\rangle$. So $\gamma$ induces an isomorphism $A_\ell\cong A_{\gamma\ell}$ compatible with $\gamma|_M$.

In the chart $\ell=\C v(z)$, $v(z)=e_0+\sum_jz_je_j$, $z\in\C^6$, $\|z\|<1$, use the frame
\[
\epsilon_0=v(z)\in\ell,\qquad\epsilon_j=z_je_0^*-e_j^*\in\operatorname{ann}(\ell)\quad(1\le j\le6).
\]
The form $E=-\operatorname{Im}h$ is unimodular on $M$, and
\[
\mathfrak m=(e_0,e_1,\dots,e_6;\,-ie_0,ie_1,\dots,ie_6)
\]
is a symplectic basis, since $E(e_0,-ie_0)=E(e_j,ie_j)=1$ and all other pairings vanish.

\begin{lemma}[Periods]\label{lem:g3periods}
Let $Z=\left(\begin{smallmatrix}0&z^t\\ z&0_6\end{smallmatrix}\right)$ and $P=I-Z$. The period matrices of $(\epsilon_0,\dots,\epsilon_6)$ on the $A$- and $B$-halves of $\mathfrak m$ are $\Pi_A=P$ and $\Pi_B=i(I+Z)$. Hence the differentials normalized with respect to $\mathfrak m$ are $dW=P^{-1}\epsilon$, i.e.\ $dW_k=\sum_l(P^{-1})_{kl}\epsilon_l$. The period matrix is
\[
\tau=\Pi_A^{-1}\Pi_B=i(I-Z)^{-1}(I+Z),
\]
which lies in the Siegel upper half space. Thus $(A_\ell,E)$ is a principally polarized abelian variety.
\end{lemma}

\begin{proof}
For $\epsilon_0$: $\langle x,\epsilon_0\rangle=\bar x_0-\sum_jz_j\bar x_j$, which gives $(1,-z^t)$ on $(e_0,e_j)$ and $(i,iz^t)$ on $(-ie_0,ie_j)$. For $\epsilon_j$: $\langle x,\epsilon_j\rangle=x_j-z_jx_0$, which gives $(-z_j,\delta_{jk})$ on $(e_0,e_k)$ and $(iz_j,i\delta_{jk})$ on $(-ie_0,ie_k)$. So $\Pi_A=I-Z$ and $\Pi_B=i(I+Z)$. The matrix $W=(I-Z)^{-1}(I+Z)$ is symmetric, since $Z$ is. Moreover $2\operatorname{Re}W=W+W^*=2(I-Z^*)^{-1}(I-Z^*Z)(I-Z)^{-1}$, which is positive definite because the operator norm of $Z$ equals $\|z\|<1$. Hence $\operatorname{Im}\tau=\operatorname{Re}W>0$.
\end{proof}

\begin{lemma}[Determinants]\label{lem:g3det}
$\det F_\ell\cong\ell^{\otimes2}\otimes\det V^*$ canonically. Under this isomorphism $\epsilon_0\wedge\cdots\wedge\epsilon_6\mapsto v(z)^{\otimes2}\otimes\mathrm{vol}^*$, with $\mathrm{vol}^*=e_0^*\wedge\cdots\wedge e_6^*$. The normalized frame determinant is $\Phi^{\mathfrak m}=dW_0\wedge\cdots\wedge dW_6=\det(P)^{-1}\,v(z)^{\otimes2}\otimes\mathrm{vol}^*$. Finally, $\Omega^1_{\mathbb B,\ell}=\ell\otimes\operatorname{ann}(\ell)$ canonically, and $v(z)\otimes\epsilon_j\mapsto-dz_j$.
\end{lemma}

\begin{proof}
$\Lambda^6\operatorname{ann}(\ell)=\iota_{\ell}\Lambda^7V^*$ by contraction. A direct expansion gives $\epsilon_1\wedge\cdots\wedge\epsilon_6=\iota_{v(z)}\mathrm{vol}^*$. The second statement follows from $dW=P^{-1}dw$. For the third: $T_\ell\mathbb P(V)=\operatorname{Hom}(\ell,V/\ell)$, so $T^*_\ell=\ell\otimes(V/\ell)^*=\ell\otimes\operatorname{ann}(\ell)$, with $(v\otimes\phi)(\xi)=\phi(\xi(v))$. The vector $\partial_{z_k}$ is $v(z)\mapsto e_k\bmod\ell$, and $\epsilon_j(e_k)=-\delta_{jk}$.
\end{proof}

For a theta characteristic $\beta$, i.e.\ a quadratic refinement of $E\bmod2$ on $M$, let $\theta_\beta^{\mathfrak m}(\tau,W)$ be the theta function with the corresponding characteristic with respect to $\mathfrak m$. We write $\beta$ also for the semicharacter $M\to\{\pm1\}$.

\begin{proposition}[Transformation formula {\cite[\S8.6]{BL}, \cite[Ch.~II, \S5]{Igusa}}]\label{prop:thetaTF}
Let $\mathfrak m'$ be another symplectic basis of $(M,E)$, related to $\mathfrak m$ by $g=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)\in\Sp_{14}(\Z)$ in the convention of \cite[\S8.6]{BL}. Let $\tau'$ be the period matrix and $W'$ the normalized coordinates of $A_\ell$ with respect to $\mathfrak m'$, so that $W'=(C\tau+D)^{-t}W$. Then there is $\kappa(g,\beta)\in\mu_8$, independent of $\tau$, such that
\[
\theta^{\mathfrak m'}_{\beta}(\tau',W')=\kappa(g,\beta)\det(C\tau+D)^{1/2}\exp\bigl(\pi iW^t(C\tau+D)^{-1}CW\bigr)\theta^{\mathfrak m}_\beta(\tau,W)
\]
for a fixed holomorphic branch of the square root on the Siegel space. Here $\beta$ is the same semicharacter of $M$, expressed as a characteristic in each basis.
\end{proposition}

Consequently, for an odd $\beta$ (so $\theta_\beta(\tau,0)=0$), the $F_\ell\otimes(\det F_\ell)^{1/2}$-valued vector
\[
\Theta_\beta(\ell)=d_W\theta_\beta^{\mathfrak m}(\tau,0)\otimes(\Phi^{\mathfrak m})^{1/2}
\]
is independent of the marking $\mathfrak m$, up to a constant in $\mu_8$ and the choice of branch. Indeed, under a change of marking the normalized differentials transform by $dW'=(C\tau+D)^{-t}dW$, hence $\Phi^{\mathfrak m'}=\det(C\tau+D)^{-1}\Phi^{\mathfrak m}$, while $d_W\theta$ picks up $\kappa\det(C\tau+D)^{1/2}$ by Proposition~\ref{prop:thetaTF}. The quadratic exponential does not contribute at $W=0$.

Fix the characteristic $\beta$ that is $[\tfrac12,\tfrac12]$ (odd) on the $e_1$-factor, $[\tfrac12,0]$ on the $e_0$-factor, and $[0,0]$ elsewhere. Let $\beta_j$ be obtained by moving the odd factor to $e_j$. Define, using Lemma~\ref{lem:g3det},
\begin{equation}\label{eq:omegaj}
\omega_j=\bigl\langle v(z),\ \mathrm{pr}_{\operatorname{ann}(\ell)}\,d_W\theta_{\beta_j}^{\mathfrak m}(\tau,0)\bigr\rangle\cdot\det(P)^{-1/2}=-\det(P)^{-1/2}\sum_{k=1}^6\bigl(P^{-t}\nabla_W\theta^{\mathfrak m}_{\beta_j}(\tau,0)\bigr)_k\,dz_k ,
\end{equation}
with the branch $\det(P)^{1/2}=1$ at $z=0$; note $\det P=1-z^tz\ne0$ on $\mathbb B$. Equivalently, $\omega_j$ is the image of $\Theta_{\beta_j}$ under the projection $F_\ell\to\operatorname{ann}(\ell)$, the identification $(\det F)^{1/2}\cong\ell\otimes(\det V^*)^{1/2}$, the contraction $\ell\otimes\operatorname{ann}(\ell)\cong\Omega^1$, and the fixed constant $(\mathrm{vol}^*)^{1/2}$.

\begin{lemma}[Automorphy]\label{lem:g3auto}
Let $\gamma\in U(L)$ preserve $M$. Suppose $\gamma\equiv1$ on $M/2M$ and $\det\gamma=1$. Then $\gamma^*\omega_j=c_\gamma\omega_j$ with $c_\gamma\in\mu_8$ constant. In particular each $\omega_j$ has finite $\Gamma$-orbit.
\end{lemma}

\begin{proof}
Let $g$ be the matrix of $\gamma$ in $\mathfrak m$. Since $\gamma\equiv1$ mod $2$, $\gamma$ preserves the semicharacter $\beta_j$. Indeed, a characteristic transforms by $g$ plus $\tfrac12$ times the diagonals of $CD^t,AB^t$, which are integral when $B\equiv C\equiv0\pmod2$, so the characteristic changes by an integer vector, i.e.\ by a sign. The map $\gamma:A_\ell\to A_{\gamma\ell}$ carries the marking $\mathfrak m$ at $\gamma\ell$ to $\mathfrak mg$ at $\ell$, so $\gamma^*\Theta_{\beta_j}=c'\Theta_{\beta_j}$ with $c'\in\mu_8$ by the marking independence above. All other operations in the second description of $\omega_j$ are $U(V)$-equivariant, except the constant $(\mathrm{vol}^*)^{1/2}$, on which $\gamma$ acts by $\det(\gamma)^{-1/2}=\pm1$. Hence $\gamma^*\omega_j=c_\gamma\omega_j$ with $c_\gamma\in\mu_8$. The constant is independent of $\ell$ by continuity.

$\gamma\mapsto c_\gamma$ is a character of the subgroup of such $\gamma$, which has finite index in $U(L)$ because $L\subset M\subset L^\vee$. Its kernel has finite index.
\end{proof}

\begin{lemma}\label{lem:g3closed}
Each $\omega_j$ is closed. At $\ell_0=\C e_0$ the values $\omega_1,\dots,\omega_6$ form a basis of $T^*_{\ell_0}\mathbb B$.
\end{lemma}

\begin{proof}
For $\eta=n+a\in\Z^7+a$ write $\Delta=1-z^tz$ and $X=(\eta_0+z^t\eta')/\sqrt\Delta$, where $\eta'=(\eta_1,\dots,\eta_6)$. Solving $(I-Z)y=\eta$ gives $y_0=(\eta_0+z^t\eta')/\Delta$ and $y'=\eta'+zy_0$, hence $\Delta^{-1/2}\,y'\cdot dz=dX$. Moreover $\eta^t\tau\eta=i(\eta'^t\eta'-\eta_0^2+2X^2)$. Therefore the $\eta$-term of \eqref{eq:omegaj} equals a constant (depending on $\eta$ and the characteristic) times $e^{-2\pi X^2}dX$, which is closed. The differentiated series converges normally on compact subsets of $\mathbb B$, since $\operatorname{Im}\tau$ is locally uniformly positive. At $z=0$, $\tau=iI$, so $A_{\ell_0}$ is a product of seven elliptic curves with $\tau=i$. The product theta $\theta_{\beta_j}$ is the product of one odd Jacobi theta in the variable $W_j$, which has a simple zero at $0$, and six even theta constants, which are nonzero. Hence $\nabla_W\theta_{\beta_j}(iI,0)$ is a nonzero multiple of $e_j$, and $\omega_j(\ell_0)$ is a nonzero multiple of $dz_j$.
\end{proof}

\begin{lemma}[Hyperelliptic biflections]\label{lem:g3mirror}
$s_r^*\omega_j=\omega_j$ for every hyperelliptic root $r$ and every $j$.
\end{lemma}

\begin{proof}
\emph{Step 1: lattice facts.} The absolute Gram determinants of $L$ and of $r^\perp\cap L$ are $16$ and $8$, and $|h(r,r)|=2$, so $Or\oplus(r^\perp\cap L)=L$. In particular $h(r,L)\subset2O$, and $s_r(M)\subset M$ since $r\in M$ and $h(M,M)\subset O$. The form $h/\pi$ reduced mod $\pi$ on $L/\pi L$ has rank $6$ and radical $\F_2[\pi e_0]$. Since $h(r,L)\subset2O$, the class $[r]$ is in the radical. It is nonzero, because $L$ contains no vector of norm $-1$ and so $r\notin\pi L$. Hence $[r]=[\pi e_0]$, and likewise $[ir]=[\pi e_0]$.

\emph{Step 2: $s_r$ preserves $\beta_j$.} On $L$, $\alpha_0(x)=(-1)^{h(x,x)/2}$ is a semicharacter for $E$, because $h(L,L)\subset\pi O$ forces $\operatorname{Re}h\equiv\operatorname{Im}h\pmod2$ on $L$. The ratio $\beta_j|_L/\alpha_0$ is an additive sign. It is invariant under multiplication by $i$. Indeed, $\alpha_0$ is $i$-invariant, and $\beta_j\circ i$ and $\beta_j$ are semicharacters for the same form that agree on each orthogonal summand of $M'=\pi Oe_0\oplus\bigoplus_{k\ge1}Oe_k\supset L$. On $Oe_k$ ($k\ge1$) the characteristic is $[0,0]$ or $[\tfrac12,\tfrac12]$, so both values on the basis $(e_k,ie_k)$ are equal and $i$ exchanges them. On $\pi Oe_0$ both values on $\pi e_0$ and $i\pi e_0$ equal $1$, by the computation below. So the ratio factors through $L/\pi L$. At $\pi e_0=e_0-(-ie_0)$, the $e_0$-factor carries $[\tfrac12,0]$, so exactly one of $\beta_j(e_0),\beta_j(-ie_0)$ equals $-1$, and $\beta_j(\pi e_0)=\beta_j(e_0)\beta_j(-ie_0)(-1)^{E(e_0,-ie_0)}=1$. Also $\alpha_0(\pi e_0)=-1$. By Step 1, $\beta_j(r)=-\alpha_0(r)=-(-1)^{-1}=1$, and similarly $\beta_j(ir)=1$. Since $E(r,ir)=-\operatorname{Im}h(r,ir)=-\operatorname{Im}(-2i)\in2\Z$, the restriction of $\beta_j$ to $Or$ is a character, trivial on $r$ and $ir$, hence trivial. For $x\in M$ let $c=h(r,x)\in O$. Then $E(x,cr)=-\operatorname{Im}(c\,h(x,r))=-\operatorname{Im}|h(x,r)|^2=0$, so $\beta_j(s_rx)=\beta_j(x)\beta_j(cr)=\beta_j(x)$.

\emph{Step 3: adapted marking.} Put $\mathbf u=r/\pi\in M$; then $h(\mathbf u,\mathbf u)=-1$, and $M=O\mathbf u\perp(\mathbf u^\perp\cap M)$ is an orthogonal decomposition into $E$-unimodular summands. One computes $s_r\mathbf u=\mathbf u+h(\pi\mathbf u,\mathbf u)\pi\mathbf u=\mathbf u-\bar\pi\pi\mathbf u=-\mathbf u$, and $s_r$ is the identity on $\mathbf u^\perp$. Choose a symplectic basis $\mathfrak m_a$ consisting of $(\mathbf u,i\mathbf u)$ and a symplectic basis of $\mathbf u^\perp\cap M$. In $\mathfrak m_a$, $s_r$ has matrix $g=\operatorname{diag}(D,D)$ with $D=\operatorname{diag}(-1,1,\dots,1)$. So $\tau(s_r\ell)=D\tau(\ell)D$ and the isomorphism $A_\ell\to A_{s_r\ell}$ is $W\mapsto DW$. We now determine the characteristic on the $\mathbf u$-factor. For an elliptic factor with symplectic basis $(\mathbf a,\mathbf b)$ and characteristic $[a;b]$, the characteristic is odd iff $\beta(\mathbf a)=\beta(\mathbf b)=-1$, and it equals $[0;0]$ iff $\beta(\mathbf a)=\beta(\mathbf b)=1$ \cite[\S8.6]{BL}. Since $E(\mathbf u,i\mathbf u)=1$ and $\beta_j(\pi\mathbf u)=\beta_j(r)=1$,
\[
1=\beta_j(\mathbf u+i\mathbf u)=\beta_j(\mathbf u)\beta_j(i\mathbf u)(-1)^{E(\mathbf u,i\mathbf u)}=-\beta_j(\mathbf u)\beta_j(i\mathbf u).
\]
So exactly one of $\beta_j(\mathbf u),\beta_j(i\mathbf u)$ is $-1$. Hence the characteristic on this factor is $[\tfrac12;0]$ or $[0;\tfrac12]$, and $ab=0$. Substituting $n_1\mapsto-n_1-2a$ in the theta series gives the exact identity
\[
\theta^{\mathfrak m_a}_{\beta_j}(D\tau D,DW)=e^{-4\pi iab}\theta^{\mathfrak m_a}_{\beta_j}(\tau,W)=\theta^{\mathfrak m_a}_{\beta_j}(\tau,W).
\]
Thus $d_W\theta^{\mathfrak m_a}_{\beta_j}$ is exactly $s_r$-equivariant, with no multiplier.

\emph{Step 4: determinants.} Let $\omega_j^{a}$ be defined by \eqref{eq:omegaj} with $\mathfrak m_a$ in place of $\mathfrak m$, and with $\det(P)^{-1/2}$ replaced by $\rho_a^{1/2}$. Here $\rho_a=\Phi^{\mathfrak m_a}/(v(z)^{\otimes2}\otimes\mathrm{vol}^*)$, which is a nowhere vanishing holomorphic function. By marking independence, $\omega_j=c\,\omega_j^a$ for a constant $c\ne0$ and a suitable branch of $\rho_a^{1/2}$. We show $s_r^*\omega^a_j=\omega_j^a$. Write $s=s_r$ and $j_s(\ell)=e_0^*(s\,v(\ell))$, so $s\,v(\ell)=j_s(\ell)\,v(s\ell)$.
\begin{itemize}
\item By Step 3, $s_*$ maps the normalized frame at $\ell$ to the normalized frame at $s\ell$ times $D$, so $s_*\Phi^{\mathfrak m_a}(\ell)=\det D\cdot\Phi^{\mathfrak m_a}(s\ell)=-\Phi^{\mathfrak m_a}(s\ell)$.
\item $s_*(v(\ell)^{\otimes2}\otimes\mathrm{vol}^*)=j_s^2\det(s)^{-1}\,v(s\ell)^{\otimes2}\otimes\mathrm{vol}^*$, and $\det s=-1$.
\end{itemize}
Hence $\rho_a(s\ell)=j_s(\ell)^2\rho_a(\ell)$, and therefore $\rho_a^{1/2}(s\ell)=\pm j_s(\ell)\rho_a^{1/2}(\ell)$ with a constant sign. At a point $\ell_*$ of the mirror, $s\,v(\ell_*)=v(\ell_*)$, so $j_s(\ell_*)=1$ and the sign is $+$. In $s^*\omega^a_j$, the factor $\rho_a^{1/2}(s\ell)$ contributes $j_s$, and the contraction with $v(s\ell)=j_s^{-1}s\,v(\ell)$ contributes $j_s^{-1}$. The gradient is equivariant by Step 3, and the projection and contraction are equivariant. So $s^*\omega_j^a=\omega_j^a$, and hence $s^*\omega_j=\omega_j$.
\end{proof}

\begin{lemma}[Filling the hyperelliptic divisor]\label{lem:g3filling}
Let $H=\langle\!\langle s_r\rangle\!\rangle_\Gamma$, the normal closure of the biflections of hyperelliptic roots. The period isomorphism of Theorem~\ref{thm:kondo} induces a surjection $\Mod(\Sigma_3)\twoheadrightarrow\Gamma/H$.
\end{lemma}

\begin{proof}
Let $\mathcal Q=\cM_3\setminus\mathcal{H}yp$ and $\Pi=\pi_1^{\rm orb}(\mathcal Q)$. By Theorem~\ref{thm:kondo}, $\Pi=\pi_1^{\rm orb}([(\mathbb B\setminus(\mathcal H_h\cup\mathcal H_n))/\Gamma])$, which surjects onto $\Gamma$ since $\mathbb B\setminus(\mathcal H_h\cup\mathcal H_n)$ is connected. Since $\mathcal{H}yp$ is a divisor in the smooth stack $\cM_3$, the map $\Pi\to\pi_1^{\rm orb}(\cM_3)=\Mod(\Sigma_3)$ is surjective, with kernel normally generated by the meridians of $\mathcal{H}yp$ at a general point. Here we use that $\mathcal{H}yp$ is irreducible, so all such meridians are conjugate up to orientation. It suffices to show that such a meridian maps into $H$.

\emph{Stack side.} Let $C$ be a general hyperelliptic curve with involution $\iota$. Then $\iota$ acts on $\Def(C)=H^1(C,T_C)$ with eigenvalue $+1$ on the $5$-dimensional tangent space of $\mathcal{H}yp$ and $-1$ on a normal line. Choose a coordinate $s$ on $\Def(C)$ with $\mathcal{H}yp=\{s=0\}$ and $\iota^*s=-s$. For instance, take the family $q(x)=sy$, $y^2=f(x)$ in $\mathbb P(1,1,1,2)$, where $\iota:y\mapsto-y$ identifies the fibres over $s$ and $-s$. Then $\det(\operatorname{Sym}^2H^0(K)\to H^0(2K))$ is a unit times $s$, which shows that $s$ is a reduced equation of $\mathcal{H}yp$. The coarse space near $[C]$ is $\Def(C)/\langle\iota\rangle$, with transverse coordinate $s^2$.

\emph{Ball side.} By Lemma~\ref{lem:g3local}, near the image point $p$ the coarse space is $\mathbb B_p/\langle t_r\rangle$, with transverse coordinate $y^4$.

\emph{Comparison.} By Theorem~\ref{thm:kondo}, the coarse period map is a biholomorphism near $[C]$ carrying $\mathcal{H}yp$ to $\mathcal H_h/\Gamma$. Both coarse spaces are smooth there, and $s^2$, $y^4$ are reduced equations of the divisors. Hence $s^2=\nu\cdot y^4$ with $\nu$ a unit. Shrinking, choose a holomorphic square root $\nu^{1/2}$. Then the multivalued lift of the period map to $\mathbb B_p$ on the punctured $s$-disk is given by $y^2=\pm\nu^{-1/2}s$. Going once around $s=0$ takes $y$ to $-y$, i.e.\ to $t_r^2(y)$. So the primitive meridian maps to $t_r^{\pm2}=s_r\in H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:g3}]
Let $K\triangleleft\Gamma$ be the intersection of the kernels of the actions on the finite orbits of $\omega_1,\dots,\omega_6$ (Lemma~\ref{lem:g3auto}). By Lemma~\ref{lem:g3mirror}, $H\subset K$. For $k\in K$ put $\phi_j(k)=\int_{b_0}^{kb_0}\omega_j$, a homomorphism $K\to\C$, since $\omega_j$ is closed and $K$-invariant and $\mathbb B$ is simply connected. Each conjugate of $s_r$ has order $2$, so $\phi_j$ vanishes on $H$.

\emph{Independence.} For $v=\pm e_a\pm e_b\pm e_c$ with distinct $a,b,c\ge1$, the plane $W_v=\langle e_0,v\rangle_{\Q(i)}$ has form $\operatorname{diag}(1,-3)$. It is anisotropic over $\Q(i)$, since $3$ is inert and Gaussian norms have even $3$-adic valuation. Hence $SU(W_v)\cap K$ contains a torsion-free cocompact lattice $\Lambda_v$, by Godement's compactness criterion. The disk $\mathbb B\cap\mathbb P(W_v\otimes\C)$, which has tangent $v$ at $\ell_0$, maps to a compact curve $C_v=\Lambda_v\backslash\mathbb B_{W_v}$. Suppose $\sum_j(x_j\phi_j+y_j\bar\phi_j)=0$ in $H^1(K;\C)$. Restricting to $\Lambda_v$, the class of the holomorphic form $\sum x_j\omega_j|_{C_v}$ equals minus that of an antiholomorphic form, so both vanish by Hodge theory on $C_v$. Hence $\sum x_j\omega_j(\ell_0)(v)=0$ for all such $v$. These $v$ span $T_{\ell_0}\mathbb B$, so Lemma~\ref{lem:g3closed} gives $x_j=0$; similarly $y_j=0$.

Let $N$ be the preimage of $K/H$ under Lemma~\ref{lem:g3filling}. Then $[\Mod(\Sigma_3):N]=[\Gamma:K]$, and the twelve classes pull back to independent classes in $H^1(N;\C)$. Since $N$ is finitely generated, $\dim_\Q H^1(N;\Q)=\dim_\C H^1(N;\C)\ge12$.
\end{proof}

\begin{remark}
Kazhdan and Borel--Wallach proved that suitable arithmetic lattices in $U(m,1)$ have finite-index subgroups with $b_1>0$. The point of the construction above is the compatibility with all hyperelliptic biflections (Lemma~\ref{lem:g3mirror}), which allows the classes to descend to $\Mod(\Sigma_3)$.
\end{remark}

\subsection*{Acknowledgements}
Generative AI tools were used in developing the theorem.

\end{document}